\documentclass[11pt,twoside,letterpaper]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[paperwidth=612bp,paperheight=792bp,left=76.32bp,
  textwidth=459.36bp,top=76.32bp,textheight=639.36bp,headsep=14pt]{geometry}
\usepackage[hidelinks,pdftitle={Flow lines of the Gaussian free field via mollification}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{mapsto}{21A6}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{hatwide}{02C6}
  \pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{tildewider}{02DC}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{bracerightbt}{23AD}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \newcommand{\FlowDelimiters}[1]{%
    \pdfglyphtounicode{parenleft#1}{0028}%
    \pdfglyphtounicode{parenright#1}{0029}%
    \pdfglyphtounicode{braceleft#1}{007B}%
    \pdfglyphtounicode{braceright#1}{007D}%
    \pdfglyphtounicode{bracketleft#1}{005B}%
    \pdfglyphtounicode{bracketright#1}{005D}%
    \pdfglyphtounicode{angbracketleft#1}{27E8}%
    \pdfglyphtounicode{angbracketright#1}{27E9}}
  \FlowDelimiters{}\FlowDelimiters{big}\FlowDelimiters{Big}
  \FlowDelimiters{bigg}\FlowDelimiters{Bigg}
\fi
\begin{document}

\title[Flow lines of the Gaussian free field via mollification]{Constructing flow lines of the Gaussian free field\\via mollification} 
\author{Yuchen Fan and Zhenfeng Tu}
\address{Courant Institute, New York University, 251 Mercer Street, New York, NY 10012, USA}

\email[Yuchen Fan]{yf2085@nyu.edu}
\email[Zhenfeng Tu]{zt2255@nyu.edu}
\date{December 23, 2026}


\begin{abstract}
Let $h$ be a Gaussian free field (GFF) on the upper half-plane
with suitable Dirichlet boundary conditions. We construct
boundary-emanating flow lines of $h$ by approximating $h$
by its mollifications $h_\varepsilon$. More precisely, we
show that, for each fixed initial direction $\theta\in(0,\pi)$,
the solutions to the ordinary differential equation
\[
    (\eta^\varepsilon)'(t)
    =\exp\left(i\frac{h_\varepsilon(\eta^\varepsilon(t))}{\chi}
    +i\theta\right),\qquad \eta^\varepsilon(0)=0,
\]
converge almost surely to the imaginary geometry flow line
of $h$ of angle $\theta-\pi/2$. The convergence is locally
uniform in capacity time, both for the curves and for their Loewner driving functions. The flow-line
map is almost surely stable at $h$ under smooth interior perturbations.
\end{abstract}
\maketitle
\tableofcontents
\clearpage

\section{Introduction}\label{sec:1}

Given a function $h$, constants $\chi>0$ and $\theta \in[0,2 \pi)$, and an initial point $z$, is there always a canonical way to define the \emph{flow lines} of the complex vector field $e^{i(h / \chi+\theta)}$, i.e., solutions to the ODE

\begin{equation}\label{eq:ode-for-flow-line-1}
    \eta^{\prime}(t)=\exp\left(i\frac{h(\eta(t))}{\chi}+i\theta\right) \quad \text { for } \quad t>0?
\end{equation}
If $h$ is a smooth, real-valued function, the right hand side is well-defined. A natural follow-up question is to ask what happens if $h$ is a distribution-valued function? For example, a Gaussian free field (GFF)?

Nevertheless, when $h$ is a GFF, for suitable boundary data in the upper half-plane, the imaginary geometry framework of Dub\'edat \cite{Dub} and Miller-Sheffield \cite{MS} assigns to $h$ a flow line in the form of a Schramm--Loewner evolution (SLE) curve. Indeed, they described a explicit coupling of the SLE curve $\eta$ with the GFF: Conditional on $\eta[0,t]$, the restriction of $h$ to $\mathbb H\setminus\eta[0,t]$ has the law of a zero-boundary GFF in this domain plus a harmonic function determined by the original boundary data and the geometry of the revealed curve.

However, is there a more intrinsic way to study the flow lines when $h$ is a GFF, from classical ODE point of view? A fundamental result of Miller and Sheffield \cite[Theorem~1.2]{MS}
is that, under this coupling, the curve $\eta$ is almost surely
determined by the field $h$. It is then natural to ask whether
this function admits a direct pathwise construction. Can we recover that particular curve obtained from imaginary geometry by smoothing $h$ and solving the ordinary differential equation \eqref{eq:ode-for-flow-line-1} instead?

We begin with the history of this question and the relationships with imaginary geometry and discrete models. We then specify how we smooth the field in Section~\ref{sec:1.2}, state our results in Section~\ref{sec:1.3}, and explain the proof strategy in Section~\ref{sec:1.4}.

\subsection{History of the Problem}\label{sec:1.1}

\textit{The coupling between SLE and the GFF.}
The connection between SLE and the GFF dates back to the work of Schramm and Sheffield on the harmonic explorer \cite{HE} and the level lines of the discrete and continuum GFF \cite{SSdiscrete,SScontinuum}. In particular, they showed that, under suitable boundary conditions, the zero level line of the continuum GFF can be defined as an $\mathrm{SLE}_4$ curve through a coupling in which the conditional law of the field given an initial segment of the curve is characterized by constant boundary heights on the two sides of the curve. See also \cite{WW,PW,LW,QW} for subsequent developments concerning level lines of the GFF with more general boundary conditions.

For flow lines, one expects the boundary heights to depend additionally on the winding of the curve. Indeed, when $h$ is smooth, it follows immediately from \eqref{eq:ode-for-flow-line-1} that a change of $\beta$ in the tangent angle of a flow line corresponds to a change of $\chi\beta$ in the value of $h$ along the curve. Equivalently, if $\psi:\widetilde D\to D$ is a conformal map and $\eta$ is a flow line of $h$ in $D$, then, up to a time change, $\psi^{-1}\circ\eta$ is a flow line of
\[
    h\circ\psi-\chi\arg\psi'
\]
in $\widetilde D$. This observation suggests that, after conformally mapping the complement of an initial segment of the flow line onto $\mathbb H$ and transforming the field according to the above coordinate change, one should again prescribe constant boundary heights on the two sides of the curve.

This is precisely the idea underlying the imaginary geometry coupling of SLE with the GFF, which originates in the work of Sheffield \cite{Fields,Zip} and Dub\'edat \cite{Dub} and was subsequently developed in a series of works by Miller and Sheffield \cite{MS,MS2,MS3,MS4}. See also Izyurov and Kyt\"ol\"a \cite{IK} for a general approach to constructing such couplings using Hadamard's variational formula.

\par\smallskip
\noindent\textit{Interactions of flow lines.}
One of the main contributions of Miller and Sheffield \cite{MS} is the characterization of the interaction between flow lines of the same GFF. In particular, flow lines emanating from the same boundary point are ordered according to their angles, and flow lines of the same angle emanating from different boundary points merge upon meeting. The former property will play an important role in our proof of geometric confinement. The study of flow-line interactions has also led to important developments in our understanding of SLE duality \cite{Dual,Zdual,MS}, reversibility \cite{Zrev,MS2,MS3}, intersection dimensions \cite{MW}, interior flow lines and space-filling SLE \cite{MS4}, the mating of trees \cite{DMS}, and the geometry of SLE fans and light cones \cite{MScone,Mdim,DKM}.

\par\smallskip
\noindent\textit{Approximation of SLE curves.}
Ever since the introduction of SLE by Schramm \cite{Sch}, an important problem has been to establish the convergence of interfaces arising from discrete models of statistical mechanics to SLE. Among the earliest examples are the convergence of loop-erased random walk and the Peano curve of the uniform spanning tree to $\mathrm{SLE}_2$ and $\mathrm{SLE}_8$, respectively, established by Lawler, Schramm and Werner \cite{LSW}, and the convergence of the harmonic explorer and the level lines of the discrete GFF to $\mathrm{SLE}_4$, established by Schramm and Sheffield \cite{HE,SSdiscrete}.

A common feature of these works is the following proof strategy. One first identifies the limiting law of the Loewner driving function by studying suitable observables associated with the growing discrete interface. One then combines the convergence of the driving functions with additional geometric estimates to establish convergence of the curves themselves. See also \cite{SS,KS} for general criteria for convergence of random curves. Our proof shares much of this philosophy. In particular, a substantial part of our argument is devoted to identifying the limiting Loewner evolution of the mollified trajectories through the conditional law of the field given the revealed trajectory. We then exploit the resulting coupling to obtain geometric estimates for the approximating curves.

There are also close connections between imaginary geometry and discrete models through the Temperley correspondence between spanning trees and dimers \cite{KPW}. Kenyon \cite{Ken} proved that the height fluctuations of the dimer model converge to the GFF. Berestycki, Laslier and Ray \cite{BLR} subsequently related the winding of branches of the uniform spanning tree to the GFF through imaginary geometry. See also Aru, Lupu and Sep\'ulveda \cite{ALS} for convergence results concerning interfaces of the metric graph GFF.

Of particular relevance to the present work is the subsequent result of Schramm and Sheffield \cite{SScontinuum}. They considered piecewise linear approximations of a single continuum GFF $h$ and proved that the corresponding zero level lines converge in probability to the level line of $h$. In particular, their result identifies the limiting curve as a function of the original field.

In the introduction to \emph{Imaginary geometry I}, Miller and Sheffield \cite{MS} proposed an analogous approximation procedure for flow lines. They numerically generated flow lines by projecting the GFF onto the space of piecewise linear functions on a triangulation and solving the corresponding ODE. They conjectured that, as the mesh size tends to zero, these trajectories converge to limiting curves determined by the field. In the present paper, we study this question with the piecewise linear approximation replaced by convolution against a smooth mollifier.

\subsection{Parameters, notations, SLE, and mollifying the GFF}\label{sec:1.2} For $0<\kappa<4$, let $h^{0}$ be the zero-boundary GFF on the upper complex plane $\mathbb{H}$ with covariance $G(z,w)=\log|(z-\bar{w})/(z-w)|$, which will be constructed in Section \ref{sec:2} below. For the flow line ODE and imaginary coupling, we consider the GFF $h$ which has boundary values $-\lambda$ on $\mathbb{R}_{-}$ and $\lambda$ on $\mathbb{R}_{+}$ instead, where we choose
\[
  \gamma=\sqrt{\kappa},\qquad\lambda=\frac{\pi}{\gamma},\qquad\chi=\frac{2}{\gamma}-\frac{\gamma}{2},\qquad a=\frac{\pi\chi}{2}.
\] The field $h$ could be constructed as $h=h^0+m$ where $  m(z)=\lambda(1-2\arg z/\pi)$ is the harmonic extension of the boundary value into $\mathbb{H}$. We extend the field $h^0$ oddly across $\mathbb{R}$, i.e., $$\left(h^0\right)^{\text {odd }}(x+i y)= \begin{cases}h^0(x+i y), & y>0, \\ -h^0(x-i y), & y<0 .\end{cases}$$ and we extend $m(z)$ evenly across $\mathbb{R}$, i.e., $m^{\mathrm{even}}(x+iy)=m(x+i|y|)$ for all $x+iy\in\mathbb{C}$.

Fix a nonnegative radial $C^{\infty}_{c}$ probability density $\rho$ supported in the unit disk and set $\rho_{\varepsilon}(z)= \varepsilon^{-2}\rho(z/\varepsilon)$. Writing $\mathcal{S}_{\varepsilon}$ for the operator mapping $h^0$ to the convolution after odd extension $\rho_{\varepsilon}*\left(h^0\right)^{\text {odd }}$, we define
\[
  h_\varepsilon=\mathcal S_\varepsilon h^0+m_\varepsilon,\qquad m_\varepsilon=\rho_\varepsilon*m^{\mathrm{even}}.
\]
The centered term vanishes on $\mathbb{R}$ and $m_{\varepsilon}(0)=0$ by symmetry. Fix $\theta\in(0,\pi)$ and write
\[
 c_\theta=\chi(\theta-\pi/2),\qquad |c_\theta|<a<\lambda .
\]
We use the same $h_\varepsilon$ for every choice of $\theta$. The mollified equation is
\begin{equation}\label{eq:1.1}
 \dot\eta^\varepsilon(s)
 =\exp\left(i\frac{h_\varepsilon(\eta^\varepsilon(s))}{\chi}+i\theta\right),
 \qquad \eta^\varepsilon(0)=0 .
\end{equation}
In particular $\dot\eta^\varepsilon(0)=e^{i\theta}$. We suppress the fixed angle in
the notation for the curves and their driving functions. Since
$e^{i(u/\chi+\theta)}=i e^{i(u+c_\theta)/\chi}$, the corresponding imaginary
geometry curve $\eta$ is the flow line of $h$ of angle $\theta-\pi/2$, or
equivalently the angle-zero flow line of $h+c_\theta$.

Except in the ODE, we parametrize curves by half-plane capacity $2t$. For each $t\geq 0$, let $  D_t=\mathbb H\setminus\eta[0,t]$ and let $g_t:D_t\to\mathbb H$ be the mapping out function, i.e., the unique conformal map satisfying the hydrodynamic normalization
\[
  g_t(z)=z+\frac{2t}{z}+O(|z|^{-2})
  \qquad\text{as }z\to\infty.
\]
Write $f_t:\mathbb H\to D_t$ for its inverse and $U_t=g_t(\eta(t))$ for the driving function, where
$g_t$ is understood via its continuous extension to
the tip of the curve. The maps $g_t$ satisfy the chordal Loewner equation
\[
  \partial_t g_t(z)=\frac{2}{g_t(z)-U_t},
  \qquad g_0(z)=z.
\]

By \cite[Theorems 1.1 and 1.2]{MS}, $h$ almost surely determines $\eta$, whose law is
$\mathrm{SLE}_\kappa(-c_\theta/\lambda\,;c_\theta/\lambda)$ with force points at $0^-,0^+$. We refer to the measurable map
\[
    Z:h\longmapsto(\eta_h,U_h)
\]
as the \emph{flow-line map}, where $U_h$ denotes the Loewner driving function of $\eta_h$. Both weights exceed $\kappa/2-2$, so $\eta$ stays in $\mathbb H$ after its start. Write $V_t^\pm=g_t(0^\pm)$ for the entrance images from the two sides and set
\[
 D_t^-=U_t-V_t^-,\qquad D_t^+=V_t^+-U_t .
\]
In law, for a standard Brownian motion $B$,
\[
 dU_t=\gamma\,dB_t-\frac{c_\theta}{\lambda}
       \left(\frac1{D_t^-}+\frac1{D_t^+}\right)dt,\qquad
 dV_t^\pm=\frac{2\,dt}{V_t^\pm-U_t}.
\]
Let $\omega_t(w)$ be the harmonic measure of $(V_t^-,V_t^+)$ in $\mathbb H$ seen from $w$.
The field $h+c_\theta$ has chart values $-\lambda,\lambda$ on the two new banks
and $-\lambda+c_\theta,\lambda+c_\theta$ on the old boundary. Thus, conditional on
$\eta[0,t]$, the restriction of $h$ to $D_t$ is Gaussian with Dirichlet Green covariance and mean
\begin{equation}\label{eq:1.2}
  m(g_t(z)-U_t)-c_\theta\omega_t(g_t(z))-\chi\arg g_t'(z).
\end{equation}
Here and throughout, we choose the continuous branch
of $\arg g_t'$ on $D_t$ which tends to zero at infinity, and similarly for $\arg f_t'$ on $\mathbb H$. In particular,
\[
  \arg g_t'(f_t(w))=-\arg f_t'(w),
  \qquad w\in\mathbb H.
\]
By conformal invariance of the zero-boundary GFF,
conditional on $\eta[0,t]$, the transformed field
\[
  h\circ f_t-\chi\arg f_t'
\]
has the law of a zero-boundary GFF on $\mathbb H$
plus the harmonic function $m(\cdot-U_t)-c_\theta\omega_t$. We use the corresponding notation $D_t^\varepsilon$, $g_t^\varepsilon$, $f_t^\varepsilon$ and $U_t^\varepsilon$ for the domain, Loewner map, inverse Loewner map
and driving function associated with the smooth trajectory $\eta^\varepsilon$, respectively.

We will also consider perturbations $h+f$ of the field $h$, where in our later setup, $f$ is either a smooth compactly supported function in $\mathbb H$ or the Poisson extension of a bounded measurable function on $\mathbb R$ vanishing in a neighborhood of the origin. We write $\eta_f$ for the corresponding flow line of angle $\theta-\pi/2$ starting from $0$, defined up to its lifetime, and $U_f$ for its Loewner driving
function. The existence of such a flow line, which is almost surely determined by $h+f$, is explained around \cite[Proposition~3.4]{MS} for the case where $f$ is a Poisson extension. The case where $f$ is compactly supported follows directly from Cameron–Martin equivalence, whereas the law of $h+f$ is mutually absolutely continuous with respect to the law of $h$. Moreover, under the hypotheses of Theorem~\ref{thm:boundary} or Corollary~\ref{thm:continuity}, the flow line $\eta_f$ almost surely stays in $\mathbb H$ after leaving $0$.

\subsection{Main Results}\label{sec:1.3}
The first main result concerns about the geometric stability of approximate trajectory:
\begin{itemize}
     \item \emph{It holds almost surely that, all curves that approximately satisfy the ODE must remain close to the corresponding imaginary geometry flow line.}
\end{itemize}

It is crucial how we define ``approximately". For a simple, regular $C^2$ curve $\xi$ in $\mathbb{H}$ with $\xi(0)=0$, its continuous tangent angle at a point $\xi(s)=z$, $\vartheta_\xi(z)$, is defined to be the unique continuous function such that $\vartheta_\xi(z)=\arg\xi^\prime(s)$ with $\vartheta_\xi(0)\in(0,\pi)$. We impose the following condition on the approximate trajectories. Fix a compact set $K_0\Subset\mathbb H$, a constant $b\ge0$ and $\beta>0$. The requirement at each point $z$ of the arc is
\begin{equation}\label{eq:admissible}
  |\chi(\vartheta_\xi(z)-\theta)-h_\varepsilon(z)|
       \le\varepsilon^\beta+b\mathbf1_{K_0}(z) .
\end{equation}

\begin{theorem}[Geometric confinement]\label{thm:confinement}
Almost surely, for every $\beta>0$, $J<\infty$ and $K_0\Subset\mathbb H$,
\[
 \lim_{\tau\downarrow0}
 \ \sup_{0<\varepsilon\le\tau,\ 0\le b\le\tau}
 \ \sup_{\xi}\ \sup_{z\in\xi}\operatorname{dist}(z,\eta)=0 ,
\]
where $\xi$ ranges over the arcs satisfying \eqref{eq:admissible} and contained
in $\overline B(0,J)$, including the whole portion from zero to the point in question.

More precisely, fix $0<\delta<\pi\chi-|c_\theta|$. Let $G$ map the left component of the complement of
the angle-zero flow line of $h+c_\theta+\delta$ to $\mathbb H$, fixing $0,-1,\infty$. Extend $\operatorname{Im}G$
by zero outside the component. There is $\alpha>0$ depending on the fixed data, $\beta$
and $\delta$ such that, almost surely for all sufficiently small $\varepsilon$ and $b$,
\[
 \sup_{\text{admissible arcs in }\overline B(0,J)}
 \ \sup_{z\text{ on the arc}}\operatorname{Im}G(z)\le \varepsilon^\alpha .
\]
The reflected assertion holds for the right component and $h+c_\theta-\delta$.
\end{theorem}
A curve can stay close to $\eta$ and still traverse a long piece of it backwards, See Figure~\ref{fig:backtracking}(a) for an illustration. To rule out this possibility, we construct auxiliary flow lines which cross $\eta$ from left to right in arbitrarily small neighborhoods of its interior subarcs. Within each such neighborhood, the field defining the auxiliary flow line differs from the field defining $\eta$ by a prescribed constant. Consequently, the tangent directions of their smooth approximations differ by a fixed angle at every intersection, forcing all crossings to have the same sign.

Suppose now that an approximate trajectory follows $\eta$ for some distance and then retraces part of it backwards. By Theorem \ref{thm:confinement}, a suitable auxiliary trajectory must cross both the forward and the backward passages. These two crossings would have opposite signs, contradicting the prescribed difference between the tangent angles. See Figure~\ref{fig:backtracking}(b) for an illustration. Section~\ref{sec:convergence} makes this argument precise.\\

\begin{figure}[htbp]
    \centering
    \includegraphics[width=\textwidth]{Backtracking-Inner.pdf}
    \caption{Illustration of the backtracking argument.
    (a) An approximate trajectory may remain arbitrarily
    close to $\eta$ while following it up to a neighborhood
    of $\eta(t)$ and then returning to a neighborhood of
    $\eta(u)$ for some $u<t$.
    (b) An auxiliary flow line crossing the two passages
    would produce crossings of opposite signs. However,
    the prescribed difference between the tangent angles
    forces every transverse crossing to have positive sign,
    ruling out backtracking.}
    \label{fig:backtracking}
\end{figure}

The second result concerns about the convergence of the approximate trajectories:

\begin{itemize}
    \item \emph{It holds almost surely that, the classical trajectories of the mollified field and their driving functions converge locally uniformly in capacity time to the corresponding imaginary geometry flow line and its driving function, respectively.}
\end{itemize}

Consider the following distance for the pairs $(\xi,V)$ where $\xi$ is the trajectory and $V$ is the driving function:
\[
  d_T\big((\xi,V),(\widetilde\xi,\widetilde V)\big)=\sup_{0\le t\le T}|\xi(t)-\widetilde\xi(t)|+\sup_{0\le t\le T}|V_t-\widetilde V_t|.
\]

\begin{theorem}[Convergence for a fixed initial direction]\label{thm:ordinary}
For each fixed $\theta\in(0,\pi)$ and $\kappa,\rho$ as above,
almost surely the trajectories of \eqref{eq:1.1} are proper simple chords of infinite capacity for all $\varepsilon>0$,
and for every $T<\infty$,
\[
  \lim_{\varepsilon\downarrow0}d_T\left((\eta^\varepsilon,U^\varepsilon),(\eta,U)\right)=0.
\]
In particular the pairs converge in probability on each finite time interval.
\end{theorem}

In particular, this shows that two different mollification kernels give rise to the same limit. The probability-one event may depend on $\theta$.\\

The third result generalizes the boundary conditions:
\begin{itemize}
    \item \emph{The same almost sure convergence holds
    for a class of bounded measurable boundary data which agree with the original boundary data near the origin.}
\end{itemize}

We now vary the boundary condition for the GFF. For bounded measurable $\varphi$ with Poisson
extension $P\varphi$, replace $m$ by $m+P\varphi$ in the field and in the even reflection in \eqref{eq:1.1}. Stop the
smooth curve $\eta_{P\varphi}^\varepsilon$ at its first return to $\mathbb{R}$ or the end of its capacity lifetime, whichever comes first.

\begin{theorem}[General boundary data away from the origin]
\label{thm:boundary}
Suppose $\varphi\in L^{\infty}(\mathbb{R})$ is real-valued
and, for some $d>0$ and $0<\zeta<\pi\chi$, satisfies
almost everywhere
\[
  \varphi=0\text{ on }(-d,d),\qquad
  c_\theta+\varphi(x)\le\pi\chi-\zeta\ (x<0),\qquad
  c_\theta+\varphi(x)\ge-\pi\chi+\zeta\ (x>0).
\]
Almost surely, for every $T<\infty$, the corresponding
smooth trajectories $\eta_{P\varphi}^\varepsilon$ and their
driving functions $U_{P\varphi}^\varepsilon$ are well-defined
on $[0,T]$ for all sufficiently small $\varepsilon>0$, and
\[
  \lim_{\varepsilon\downarrow0}
  d_T\left((\eta_{P\varphi}^\varepsilon,U_{P\varphi}^\varepsilon),
  (\eta_{P\varphi},U_{P\varphi})\right)=0.
\]
\end{theorem}

The assumption that $\varphi$ vanishes in a neighborhood
of the origin cannot be dropped in general.
Indeed, Proposition~\ref{prop:obstruction} provides an
example with piecewise constant boundary data for which
the smooth trajectories fail to converge even in law to the corresponding imaginary geometry flow line.\\

The last result concerns stability under smooth interior perturbations.
\begin{itemize}
    \item \emph{Almost surely, the flow-line map is stable at \(h\) under uniformly small smooth perturbations supported in a fixed compact subset of $\mathbb{H}$.}
\end{itemize}

Write $Z(g)=(\eta_{g},U_{g})$ for a version of the
flow-line map at angle $\theta-\pi/2$ and $Z^{\varepsilon}(g)$ for its smooth counterpart in \eqref{eq:1.1}, using $\mathcal{S}_{\varepsilon}(g-m)+m_{\varepsilon}$. For a compact
$K\subset\mathbb{H}$ let
\[
  \mathcal B_K(r)=\{f\in C_c^\infty(\mathbb H;\mathbb R):\operatorname{supp} f\subset K,\ \|f\|_\infty\le r\}.
\]

\begin{corollary}[Stability under smooth interior perturbations]\label{thm:continuity}
There is a Borel version $Z$ such that almost surely,
simultaneously for all compact $K\subset\mathbb{H}$ and all $T<\infty$,
\begin{align}
  \lim_{r\downarrow0}\sup_{f\in\mathcal B_K(r)}d_T\big(Z(h+f),Z(h)\big)&=0,\label{eq:1.3}\\
  \lim_{r\downarrow0}\sup_{\substack{f\in\mathcal B_K(r)\\0<\varepsilon\le r}}d_T\big(Z^\varepsilon(h+f),Z(h)\big)&=0.\label{eq:1.4}
\end{align}
In both limits the traces also converge uniformly on $[0,\infty]$ in the spherical metric, with value $\infty$ at
the terminal time.
\end{corollary}

\subsection{Proof strategy}\label{sec:1.4}

Our proof proceeds in two main steps. In the first step, we establish
a preliminary convergence in probability result for the mollified
flow lines with initial direction $\theta=\pi/2$. More precisely, we
prove tightness of the Loewner driving measures jointly with the
field, identify every subsequential limit through the imaginary
geometry coupling, and deduce convergence in probability of the
initial segments of the curves in the Hausdorff metric. In the second
step, we use this preliminary convergence result to construct
auxiliary flow lines which allow us to control the geometry of the
mollified trajectories. This leads to the geometric confinement
theorem, Theorem~\ref{thm:confinement}, which applies to every fixed
initial direction $\theta\in(0,\pi)$. Finally, we rule out
backtracking along the limiting flow line and obtain almost sure
convergence of both the capacity-parametrized curves and their
driving functions.

There are several difficulties in carrying out this strategy.
First, the imaginary geometry coupling prescribes the conditional
law of the field given an initial segment of the curve, whereas
the ODE only gives us information about the mollified field along
the trajectory. In particular, it is far from clear how the two
distinct boundary heights in the imaginary geometry coupling
arise from a smooth field which takes a single value at each
point of the trajectory. Second, even after establishing convergence
in probability, we have no quantitative estimate on the rate of
convergence which would allow us to deduce almost sure convergence
directly. Finally, the boundary conditions present an additional
difficulty when the initial direction is different from $\pi/2$.
We explain below how we address these difficulties.

\par\smallskip
\noindent\textit{Recovering the boundary heights from the ODE.}
The first difficulty is perhaps best illustrated by the
following observation. For the classical flow lines, the ODE
gives
\[
    h_\varepsilon(\eta^\varepsilon(s))
    =\chi\left(\vartheta_{\eta^\varepsilon}
    (\eta^\varepsilon(s))-\theta\right).
\]
Thus, after correcting for the winding, the field takes a
single value along the trajectory. How, then, do we recover
the two distinct boundary heights $-\lambda$ and $\lambda$
in the imaginary geometry coupling?

The key is to exploit information about how the trajectory
responds to perturbations of the field. For instance, increasing
the field by a small nonnegative perturbation moves the
trajectory to the left. Through Gaussian integration by parts,
this geometric observation translates into inequalities for
the conditional mean of the field on either side of the
limiting curve. In particular, it allows us to distinguish
the boundary heights on the two sides.

To recover their precise values, we exploit two further
properties of the coupling. The martingale property of the
conditional mean determines the size of the jump between
the two boundary heights, while the geometric constraints
on the intersections of classical flow lines determine
their common additive constant.

\par\smallskip
\noindent\textit{Obtaining quantitative estimates from qualitative
convergence.}
Even if we have established convergence in probability, it
is unclear how to obtain a sufficiently good rate of
convergence to deduce almost sure convergence. Our main
idea is to use convergence in probability to construct
auxiliary flow lines which serve as barriers against
macroscopic excursions of the mollified trajectories.

Suppose, for instance, that we wish to rule out an excursion
to the left of the limiting flow line. We condition on a
flow line of a slightly larger angle and consider the field
in the component to its left. The imaginary geometry coupling
gives us an explicit description of the conditional field
in this component. In particular, the difference in angles
provides a strict inequality between the boundary heights,
which allows us to construct auxiliary trajectories that
the mollified flow line cannot cross.

The crucial observation is that, at each scale, we only
need such a barrier to exist with probability bounded away
from zero. Qualitative convergence in probability of the
auxiliary trajectories is sufficient for this purpose.
A macroscopic excursion, on the other hand, requires the
failure of the barriers at many different scales. By
controlling the dependence between these events, we obtain
a polynomial upper bound on the probability of such an
excursion. This is the main ingredient in the proof of
almost sure geometric confinement.

\par\smallskip
\noindent\textit{Organization of the paper.}
Sections~\ref{sec:2}--\ref{sec:7} establish the preliminary
convergence in probability result. In Sections~\ref{sec:2}
and~\ref{sec:3}, we establish a priori estimates on the
conditional mean and the spatial range of the trajectories,
which allow us to extract subsequential limits of the
driving measures jointly with the field.
Section~\ref{sec:4} exploits monotonicity under perturbations
to establish inequalities for the boundary heights and
to show that the limiting driving measure is supported on
the graph of a continuous function.
Sections~\ref{sec:5} and~\ref{sec:6} determine the size
of the boundary jump and the additive constant,
respectively. Section~\ref{sec:7} completes the identification
of the limiting coupling and deduces convergence in
probability of the initial segments of the trajectories
in the Hausdorff metric.

Sections~\ref{sec:8}--\ref{sec:12} establish geometric
confinement and almost sure convergence.
Sections~\ref{sec:8}--\ref{sec:10} develop the auxiliary
flow-line comparisons and the multiscale estimates needed
to control excursions. Section~\ref{sec:11} addresses the
additional difficulty arising from the difference between
the boundary values on the original real line and those
along the conditioned flow line, and establishes a
quantitative confinement estimate at a fixed mollification
radius. In Section~\ref{sec:12}, we extend this estimate
to a whole interval of mollification radii and apply the
Borel--Cantelli lemma to establish
Theorem~\ref{thm:confinement}. We then rule out backtracking
using the crossing argument illustrated in
Figure~\ref{fig:backtracking} and complete the proof of
Theorem~\ref{thm:ordinary}.

Finally, Section~\ref{sec:boundary-continuity} establishes
the results concerning perturbations of the boundary data
and stability under smooth interior perturbations.
Appendix~\ref{app:slits} collects several auxiliary results
concerning smooth trajectories and conditional laws of
the field.\\

\noindent\textbf{Acknowledgement.} We acknowledge Nina Holden for her original proposal of the problem, helpful discussions, and for funding our access to AI tools. Both authors are supported through the Henry Mitchell MacCracken Fellowship program by New York University as doctoral students.\\

\noindent\textbf{AI Disclosure.} The authors used ChatGPT 6.3 Astra to draft and edit the manuscript. The idea behind Theorem \ref{thm:confinement} comes from the authors' previous study of SLE with 2 force points, where they have proven the backtracking of SLE is highly unlikely, and used ChatGPT 6.3 Astra to develop the complete arguments.

\section{Bounds on the conditional mean and tightness of the driving measures}
\label{sec:compactness}\label{sec:2}

Sections~\ref{sec:2}--\ref{sec:7.1} concern the auxiliary curves used in
the comparisons. For a field $H$ in the angle-zero convention the input
to \eqref{eq:1.1} is $H-c_\theta$, so their tangent is
$\exp(i((H_\varepsilon-c_\theta)/\chi+\theta))=i\exp(iH_\varepsilon/\chi)$.
In these sections write $h=h^0+m$ for the auxiliary $H$ and use
$\eta^\varepsilon,U^\varepsilon$ locally for its trajectory and driver.
This choice makes the two heights at a comparison root symmetric.
The target field in these same units is $h^0+m+c_\theta$.

In this section we establish two a priori estimates for these smooth
flow lines. The first gives a uniform bound on the
conditional mean of the field after the winding correction, and the
second gives a uniform tail bound on the spatial range of the curves.
Together, these estimates will allow us to extract subsequential limits
of the driving measures and the conditional fields and to describe
the conditional law of the field in the limit.

We first introduce some notation. Let
$\mathcal H=\dot H_0^1(\mathbb H)$ be the completion of
$C_c^\infty(\mathbb H)$ with respect to the Dirichlet inner product
\[
  (u,v)_\nabla
  =\frac{1}{2\pi}\int_{\mathbb H}
  \nabla u\cdot\nabla v\,dA,
\]
where $dA$ denotes Lebesgue area measure. For a domain
$D\subseteq\mathbb H$, let $G_D$ denote its Dirichlet Green function,
with the normalization
\[
  G_D\phi(z)
  =\int_D G_D(z,w)\phi(w)\,dA(w),
  \qquad -\Delta G_D\phi=2\pi\phi.
\]
We write $G=G_{\mathbb H}$ and let $W$ be the isonormal Gaussian
process on $\mathcal H$ associated with $h^0$, so that
\[
  W(G\phi)=\langle h^0,\phi\rangle,
  \qquad \phi\in C_c^\infty(\mathbb H).
\]

Throughout this section we will frequently use the planar Beurling
estimate \cite{Law}. Recall that if $K$ is a connected set joining
the two boundary components of the annulus
$B(z,R)\setminus\overline{B(z,r)}$, then a Brownian motion started
in $B(z,r)$ has probability at most $C(r/R)^{1/2}$ of exiting
$B(z,R)$ before hitting $K$. We will also use the elementary
Loewner estimate that a hull of half-plane capacity $2t$ has height
at most $2\sqrt t$.

For $s>0$, write
\[
  h_s^0=\mathcal S_s h^0,\qquad
  m_s=\rho_s*m^{\mathrm{even}},\qquad
  h_s=h_s^0+m_s,
\]
where $\mathcal S_s$ denotes convolution with $\rho_s$ after odd
reflection across the real line, as in Section~\ref{sec:1.2}.
By Lemma~\ref{lem:all-radii}, on a single event of probability one
the smooth trajectories are proper simple chords of infinite capacity
for every positive radius. We may therefore use capacity time throughout.

To study the conditional law of the field, we reveal a small
neighborhood of the smooth trajectory. More precisely, tile
$\overline{\mathbb H}$ by squares of side length $\varepsilon$,
with the real line as a grid line, and let $A_t^\varepsilon$ be
the union of all closed squares at distance at most $3\varepsilon$
from $\eta^\varepsilon[0,t]$. Let $\mathcal G_t^\varepsilon$ be
the $\sigma$-field generated by $A_t^\varepsilon$ and the restriction
of $h$ to its interior. We write
\[
  \widehat h_t^{0,\varepsilon}
  =\mathbb E[h^0\mid\mathcal G_t^\varepsilon],
  \qquad
  \widehat H_t^\varepsilon
  =\mathbb E[h\mid\mathcal G_t^\varepsilon]
  =m+\widehat h_t^{0,\varepsilon},
\]
where the conditional expectations are understood in the sense of
distributions. We will show below that $\widehat H_t^\varepsilon$
admits a harmonic version on $\mathbb H\setminus A_t^\varepsilon$.

Our first estimate is motivated by the conditional law of the field
in the imaginary geometry coupling. Recall that for a chordal
$\mathrm{SLE}_\kappa$ flow line $\eta$, the conditional mean of the
field given $\eta[0,t]$ is
\[
  m(g_t(z)-U_t)-\chi\arg g_t'(z).
\]
In particular, after adding the winding correction $\chi\arg g_t'$,
the conditional mean is bounded in absolute value by $\lambda$.
The following proposition establishes an analogous uniform bound
for the smooth approximations.

\begin{proposition}\label{thm:6}
There exists a deterministic constant $B_*<\infty$ such that
for every $R<\infty$ and $d>0$, with probability tending to one
as $\varepsilon\downarrow0$,
\begin{equation}\label{eq:2.1}
  \left|
    \widehat H_t^\varepsilon(z)
    +\chi\arg(g_t^\varepsilon)'(z)
  \right|
  \le B_*
\end{equation}
simultaneously for all $t\ge0$ such that
$\eta^\varepsilon[0,t]\subseteq\overline{B(0,R)}$
and all $z\in\mathbb H$ satisfying
\[
  \operatorname{dist}\bigl(
    z,\eta^\varepsilon[0,t]\cup\mathbb R
  \bigr)\ge d.
\]
\end{proposition}

Our second estimate controls the spatial range of the smooth
trajectories. While the capacity parametrization gives a deterministic
bound on their height, it provides no comparable bound on their
horizontal displacement. The main difficulty is to rule out long
excursions near the real axis.

\begin{proposition}\label{prop:spatial-tightness}
There exist constants $c,C,c_0>0$ such that for every $T>0$,
$R>0$ and $0<\varepsilon\le c_0\sqrt T$,
\begin{equation}\label{eq:spatial-tightness}
  \mathbb P\left(
    \sup_{0\le t\le T}|\eta^\varepsilon(t)|\ge R
  \right)
  \le C\exp\left(-\frac{cR}{\sqrt T}\right).
\end{equation}
\end{proposition}

By standard distortion estimates for hydrodynamically normalized
conformal maps, the same bound holds, with possibly different
constants, for $\sup_{0\le t\le T}|U_t^\varepsilon|$.
In particular, the driving occupation measures
\[
  \mu^\varepsilon(dt,du)
  =dt\,\delta_{U_t^\varepsilon}(du)
\]
form a tight family on $[0,T]\times\mathbb R$ for every $T<\infty$
as $\varepsilon\downarrow0$.

\subsection{Proof of the uniform bound on the conditional mean}
\label{sec:conditional-mean}

Before starting the proof, let us first try to understand why we
should expect such a bound on $\widehat H_t^\varepsilon(z)$ in the
first place.

Fix a prefix $\xi=\eta^\varepsilon[0,t]$ and write
$g=g_t^\varepsilon$. By the definition of the ODE, we know the
value of $h_\varepsilon$ at every point along $\xi$. Indeed,
parametrizing $\xi$ by arclength, we have
\[
  h_\varepsilon(\xi(s))
  =c_\theta+\chi\left(\arg\dot\xi(s)-\theta\right)
  =\chi\left(\arg\dot\xi(s)-\frac{\pi}{2}\right),
\]
where we take the continuous lift of the tangent angle starting
at $\pi/2$ since the auxiliary input at the root is $-c_\theta$. On the other hand, $g$ maps the two sides of $\xi$ to
two intervals of the real line. As we traverse $\xi$ from the root
to the tip, the image of its left side is traversed from left to
right, and that of its right side from right to left. Consequently,
\[
  \arg\dot\xi(s)+\arg g'(\xi(s))
  =
  \begin{cases}
    0,   &\text{on the left side of }\xi,\\
    \pi, &\text{on the right side of }\xi.
  \end{cases}
\]
Here the identities hold for the real lifts of the arguments.
Indeed, since $\xi$ starts vertically, the limiting values of
$\arg g'$ at the root are $-\pi/2$ and $\pi/2$ on the left and
right sides, respectively, and the identities follow by continuity.

Combining the above two observations, we obtain
\begin{equation}\label{eq:bank-winding}
  h_\varepsilon+\chi\arg g'
  =
  \begin{cases}
    -\pi\chi/2, &\text{on the left side of }\xi,\\
    \phantom{-}\pi\chi/2, &\text{on the right side of }\xi.
  \end{cases}
\end{equation}
Moreover, on $\mathbb R$ we have $\arg g'=0$ and
$|h_\varepsilon|=|m_\varepsilon|\le\lambda$.

Let $Y$ be the first exit point from $\mathbb H\setminus\xi$ of
a Brownian motion started at $z$, independently of the field.
We write $\mathbb E_z^{\mathrm{BM}}$ for expectation with respect
to this Brownian motion with the field fixed. Since
$\pi\chi/2<\lambda$, taking the harmonic extension of the above
boundary values gives
\begin{equation}\label{eq:slit-extension}
  \left|
    \mathbb E_z^{\mathrm{BM}}h_\varepsilon(Y)
    +\chi\arg g'(z)
  \right|\le\lambda.
\end{equation}
Here we have used that $\arg g'$ is bounded and harmonic in
$\mathbb H\setminus\xi$ for each fixed smooth slit $\xi$, which
follows from the local behavior of $g$ near the root and the tip.

Now, if $\widehat H_t^\varepsilon$ were simply the harmonic
extension of the values of $h_\varepsilon$ on the boundary of
$\mathbb H\setminus\xi$, then \eqref{eq:slit-extension} would be
precisely the estimate we are looking for, and we would be done.

However, there are two differences between this harmonic extension
and the conditional mean $\widehat H_t^\varepsilon$. First, in
order to determine the trajectory up to time $t$, we have revealed
the field in an entire $\varepsilon$-neighborhood of $\xi$.
Second, the field whose conditional mean we are interested in is
the original field $h$, whereas the ODE only gives us the values
of its mollification $h_\varepsilon$ along $\xi$.

To make this more precise, recall that the grid neighborhood of
$\xi$ is given by
\[
  \mathcal N_\varepsilon(\xi)
  =\bigcup_{\substack{Q\in\mathcal Q_\varepsilon\\
       \operatorname{dist}(Q,\xi)\le3\varepsilon}}Q,
\]
where $\mathcal Q_s$ denotes the collection of grid squares of
side length $s$ in $\overline{\mathbb H}$. Let $X$ be the first
exit point of the same Brownian motion from
$\mathbb H\setminus\mathcal N_\varepsilon(\xi)$. We will see
below that the domain Markov property of the GFF gives
\begin{equation}\label{eq:grid-mean}
  \widehat H_t^\varepsilon(z)
  =m(z)+\int h^0\,d\omega_{\mathbb H\setminus
       \mathcal N_\varepsilon(\xi)}^z,
\end{equation}
where $\omega_U^z$ denotes harmonic measure in $U$ viewed from
$z$. The integral on the right-hand side can be understood
informally as $\mathbb E_z^{\mathrm{BM}}h^0(X)$. We will give
its precise meaning below.

Comparing \eqref{eq:slit-extension} with \eqref{eq:grid-mean},
we see that the proof boils down to making the following two
replacements. Since both $m$ and $m_\varepsilon$ are uniformly
bounded by $\lambda$, we need only consider the centered part
of the field.

\begin{enumerate}
  \item \textbf{Replace the exit point $Y$ by $X$.}
  We first keep the mollification of the field fixed and replace
  the exit point from the complement of the curve by the exit
  point from the complement of its grid neighborhood. More
  precisely, we need to show that
  \[
    \mathbb E_z^{\mathrm{BM}}
    \left|h_\varepsilon^0(Y)-h_\varepsilon^0(X)\right|
    \le C.
  \]

  \item \textbf{Replace the mollified field $h_\varepsilon^0$
  by the original field $h^0$.}
  We then keep the exit distribution of $X$ fixed and remove
  the mollification. More precisely, we need to show that
  \[
    \left|
      \int (h_\varepsilon^0-h^0)\,
      d\omega_{\mathbb H\setminus\mathcal N_\varepsilon(\xi)}^z
    \right|\le C.
  \]
\end{enumerate}

Notice that we do not need either of these errors to tend to zero
as $\varepsilon\downarrow0$. It suffices to show that both remain
bounded by a deterministic constant with probability tending to
one, simultaneously for all the prefixes $\xi$ and points $z$
under consideration.

\subsubsection*{Harmonic measure of exceptional squares}

There is one difficulty common to both replacements. Although the
Brownian motion is independent of the field, its exit points $X$
and $Y$ depend on the field through the trajectory $\xi$. In
particular, even if we know that the fluctuations of the field
in any given deterministic square are typically of order one,
it is a priori possible that the trajectory preferentially visits
those exceptional squares in which the fluctuations are unusually
large.

How can we get around this difficulty? The idea is that, even if
the trajectory visits many such exceptional squares, what matters
for our estimates is the total harmonic measure of these squares
viewed from $z$. We will show that this harmonic measure is small,
uniformly over all possible choices of the domain. In particular,
we will be free to choose the domain after observing the field.

The following lemma makes this observation precise.
\begin{lemma}[Rare boxes]\label{thm:7}
To each $Q\in\mathcal Q_s$ attach a nonnegative random variable $Z_Q$
such that
\[
 \mathbb P\{Z_Q>v\}\le e^{-cv^2},\qquad v\ge v_0 .
\]
Assume that the variables in any two collections of squares at distance
greater than $ks$ from one another are independent. Fix a compact set
$K\subset\overline{\mathbb H}$ and $d>0$. Except on an event of
probability $O_{K,d}(s)$, we have
\begin{equation}\label{eq:box-average}
 \sum_{Q\in\mathcal Q_s} Z_Q^2\,\omega_U^z(Q\cap K)\le C
\end{equation}
simultaneously for every domain $U\subseteq\mathbb H$ with connected
complement in the sphere and every $z\in U$ at distance at least $d$
from $\partial U$. The constant $C$ depends only on $c,k,v_0$.
\end{lemma}

\begin{proof}
Write $\omega=\omega_U^z$. We use the following consequence of the
Beurling estimate. For $x\in\partial U$ and $0<r<b<d/C_0$,
\begin{equation}\label{eq:box-beurling}
 \omega(B(x,r))\le C(r/b)^{1/2}\omega(B(x,C_0b))
\end{equation}
for an absolute constant $C_0$. Indeed, stop on first reaching
$\partial B(x,b)$ before exiting $U$. From there the probability of
reaching $B(x,r)$ before exit is at most $C\sqrt{r/b}$ by Beurling
after inversion about $x$. The probability of exiting $U$ before leaving
$B(x,C_0b)$ is at least $1/2$ for $C_0$ large, by Beurling in the
other direction. Both estimates use the connectedness of the complement.

Fix a sufficiently large integer $v$. Call a square bad if $Z_Q>v$.
We group squares into larger squares until the bad ones are either
confined to a small part of a good parent or belong to a bad square
at the largest scale. Set
\[
 p_0=e^{-cv^2},\qquad p_{j+1}=p_j^{3/2},\qquad
 s_0=s,\qquad L_j=\lceil p_j^{-1/16}\rceil,\qquad s_{j+1}=L_js_j.
\]
Group $L_j\times L_j$ squares of side $s_j$ into a parent. Call it bad
if it contains two bad children at distance greater than $ks_j$.
The dependence range in units of the current side length is at most $k$.
Thus if each child is bad with probability at most $p_j$, the probability
that the parent is bad is at most
\[
 L_j^4p_j^2\le p_{j+1}.
\]

In a good parent all bad children lie in a disk of radius $C_k s_j$.
If they carry harmonic measure, center a disk of twice this radius at
a boundary point in their union. By \eqref{eq:box-beurling} their total
mass is at most $C_k L_j^{-1/2}$ times the mass of a fixed enlargement
of the parent. The enlargements have bounded overlap at each scale.
Hence the mass of bad original squares whose ancestry reaches a good
parent is at most
\[
 C_k\sum_{j\ge0}L_j^{-1/2}\le C_k'e^{-cv^2/32}.
\]
Here we stop at the largest $J$ with $s_J\le d/C_1$, for a sufficiently
large fixed $C_1$. Counting shared edges changes the bound by at most
a factor of four.

It remains to exclude bad squares of side $s_J$ meeting $K$.
Since $s_{J+1}>d/C_1$, we have $s_J\ge c_1d\,p_J^{1/16}$, so a union
bound costs at most $C_{K,d}p_J^{7/8}$. Moreover,
\[
 \log\frac{d}{C_1s}<\sum_{j=0}^J\log L_j
 \le\tfrac14\log(1/p_J)
\]
for large $v$, since $\sum_{j=0}^J\log(1/p_j)\le3\log(1/p_J)$.
Thus $p_J\le\min\{e^{-cv^2},(C_1s/d)^4\}$. Taking the geometric mean
of these two bounds and summing the failure probabilities over $v$
costs $O_{K,d}(s)$. Off this event, summing the harmonic mass bounds
against $2v+1$ proves \eqref{eq:box-average}.
\end{proof}

\subsubsection*{Moving the exit point}
We first move the exit point while keeping the smoothing radius fixed.
The distance $|X-Y|$ can greatly exceed $\varepsilon$. We therefore
compare the field at $X$ and $Y$ one scale at a time.

\begin{lemma}[Displacement error]\label{lem:exit-displacement}
With probability tending to one as $\varepsilon\downarrow0$,
uniformly over the prefixes and poles specified above,
\begin{equation}\label{eq:exit-displacement}
 \mathbb E_z^{\mathrm{BM}}
 \big|h_\varepsilon^0(X)-h_\varepsilon^0(Y)\big|\le C_\rho .
\end{equation}
\end{lemma}

\begin{proof}
If $X\in\mathbb R$ then $Y=X$. Otherwise $X$ is within
$5\varepsilon$ of $\xi$. The strong Markov property at the first exit
and the Beurling estimate give
\begin{equation}\label{eq:exit-tail}
 \mathbb P_z^{\mathrm{BM}}\{|X-Y|>r\mid X\}
 \le C\min\{1,(\varepsilon/r)^{1/2}\}.
\end{equation}
In particular, for $s\ge\varepsilon$ and $M_s=\min\{1,|X-Y|/s\}$,
integration gives $\mathbb E_z^{\mathrm{BM}}M_s^2\le C(\varepsilon/s)^{1/2}$.

Put $I_s=h_s^0-h_{2s}^0$. For each $Q\in\mathcal Q_s$ define
\[
 Z_Q=\sup_{\operatorname{dist}(w,Q)\le 2s,\,w\in\overline{\mathbb H}}
       \big(|I_s(w)|+s|\nabla I_s(w)|\big).
\]
We check the two hypotheses of Lemma~\ref{thm:7}. The oddly extended
field has covariance kernel
$\log|w-\bar v|-\log|w-v|$. The difference of two concentric radial
averages annihilates harmonic functions. Thus the covariance of two
increments vanishes when their centers in $\overline{\mathbb H}$ are
more than $4s$ apart, since the reflected center is at least as far
away. Gaussianity gives finite-range dependence. After scaling a box
to unit size, all derivatives of the increment through order three have
uniformly bounded variances. Indeed the smoothing removes the local
logarithmic singularities, and the constant part of the distant reflected
logarithm cancels. Sobolev embedding and the Gaussian tail of the
resulting $H^3$ norm give the required tail for $Z_Q$.

Choose a square $Q(w)$ containing each point $w$, breaking ties on edges
in a fixed way. The mean value theorem and the bound on the values give
\[
 |I_s(X)-I_s(Y)|
 \le \big(Z_{Q(X)}+Z_{Q(Y)}\big)M_s .
\]
We can omit the term at a real endpoint, since $I_s$ vanishes
there and for $|X-Y|<s$ the gradient near the other endpoint suffices.
All remaining endpoints lie in a fixed compact set depending only on $R$.

Let $S$ be the first scale $2^j\varepsilon\ge\sqrt\varepsilon$.
For $s=\varepsilon,2\varepsilon,\ldots,S/2$, apply Lemma~\ref{thm:7}
to the two exit distributions, using the component containing $z$
in each case. Their complements are connected in the sphere because
the slit and its grid neighborhood are connected and meet the real line.
The total exceptional probability is $O_{R,d}(\sum_{s<S}s)
=O_{R,d}(\sqrt\varepsilon)$. On the complementary event the two
box weights have bounded Brownian second moments, so Cauchy--Schwarz gives
\[
 \mathbb E_z^{\mathrm{BM}}|I_s(X)-I_s(Y)|
 \le C_\rho(\varepsilon/s)^{1/4}.
\]
The sum over these scales is bounded by a geometric series.

For the remaining term $h_S^0$, on a fixed enlargement of the compact
set above,
\[
 \sup_w\big(|h_S^0(w)|+S|\nabla h_S^0(w)|\big)
 =O_{\mathbb P,R}(1+|\log S|).
\]
Indeed the same rescaled Sobolev estimate now has variances bounded by
$C_R(1+|\log S|)$, and a union bound over $O_R(S^{-2})$ boxes suffices.
Multiplying by $\mathbb E_z^{\mathrm{BM}}M_S\le C(\varepsilon/S)^{1/4}$
gives $o_{\mathbb P}(1)$ uniformly. Telescoping
$h_\varepsilon^0=\sum_{s<S}I_s+h_S^0$ proves the lemma.
\end{proof}

\subsubsection*{Removing the mollification on the grid}
We now keep the exit distribution fixed. The grid lets us define the trace of $h^0$ on every deterministic edge
before the field selects the neighborhood $\mathcal N$.

\begin{lemma}[Mollification error]\label{lem:grid-mollification}
With probability tending to one as $\varepsilon\downarrow0$,
uniformly over the same prefixes and poles,
\begin{equation}\label{eq:grid-mollification}
 \left|\int(h^0-h_\varepsilon^0)\,
              d\omega_{\mathbb H\setminus\mathcal N}^z\right|\le C_\rho .
\end{equation}
\end{lemma}

\begin{proof}
Write $\omega=\omega_{\mathbb H\setminus\mathcal N}^z$.
Both centered fields have zero trace on the real line. We need only
consider exposed grid edges of positive harmonic measure. Vertices have
zero mass.

\par\smallskip
\noindent\textit{Harmonic measure on one edge.}
Parametrize an edge $e$ linearly by $w_e(u)$, $0<u<1$, and write
$d\omega|_e=\omega(e)p_e(u)\,du$. With $r=\min(u,1-u)$ we claim that
\begin{equation}\label{eq:grid-density}
 p_e(u)\le Cr^{-1/3},\qquad |p_e'(u)|\le Cr^{-4/3}.
\end{equation}
Indeed the density is proportional to the inward normal derivative of
the Green function with pole $z$. In units of the grid spacing the pole
is far from the edge. On the middle half of the edge the half-disk
Poisson kernel and Harnack's inequality bound this normal derivative
and its tangential derivative by a constant times the normal derivative
at the midpoint. The latter is bounded by a constant times the edge
mass by the reverse comparison on a middle subinterval.

At an endpoint the sector adjacent to the edge has opening
$\upsilon\in\{\pi/2,\pi,3\pi/2\}$. The power map of exponent $\pi/\upsilon$
transforms the sector into a half-disk. Applying the same estimates there
and transforming back gives powers $r^{\pi/\upsilon-1}$ and
$r^{\pi/\upsilon-2}$, respectively. The comparison constants are uniform
by a Harnack chain of bounded length in the adjacent grid cell.
The largest opening gives \eqref{eq:grid-density}.

\par\smallskip
\noindent\textit{Integrating the field from the endpoints.}
Let $R_e$ denote the pullback of $h^0-h_\varepsilon^0$ to this edge.
For a deterministic edge we define integrals of $h^0$ by approximation
from the interior in Gaussian $L^2$. This is possible because the
logarithmic singularity of the Green kernel is integrable along a
segment. In particular one can pair the trace with an $L^2(0,1)$
density, since the restricted kernel is square integrable. For a fixed
mesh there are only countably many edges and grid shapes.

The covariance kernel $K_e$ of $R_e$ satisfies the uniform estimate
\[
 |K_e(u,v)|\le C_\rho(1+|\log|u-v||).
\]
Indeed, after rescaling, each logarithm in the covariance of the odd
extension is acted on in both variables by the difference between the
identity and radial averaging at radius one. The resulting kernel
vanishes beyond distance two and differs locally from the original
logarithm by a bounded function. The reflected distance is at least
the direct distance. This also gives finite-range dependence for the
edge differences in grid units.

For $0<u\le1/2$ let
\[
 P_e^-(u)=\int_0^u R_e(v)\,dv,\qquad
 P_e^+(u)=\int_{1-u}^1 R_e(v)\,dv .
\]
The covariance bound gives
\begin{equation}\label{eq:edge-primitive}
 \mathbb E|P_e^\pm(u)|^2\le C_\rho u^2(1+|\log u|).
\end{equation}
Integrating by parts on the left half of the edge gives
\[
 \int_0^{1/2} R_e(u)p_e(u)\,du
 =P_e^-(1/2)p_e(1/2)-\int_0^{1/2}P_e^-(u)p_e'(u)\,du .
\]
One first truncates at a positive lower endpoint. The boundary term
there tends to zero in $L^2$ by \eqref{eq:grid-density} and
\eqref{eq:edge-primitive}. The right half has the same formula in the
coordinate $1-u$.

The useful consequence of the corner estimate is that
$u\,p_e'(u)$ is uniformly square integrable on the left half,
since $\int_0^{1/2}u^{-2/3}\,du<\infty$. Thus Cauchy--Schwarz on the
two halves gives
\[
 \left|\int_e(h^0-h_\varepsilon^0)\,d\omega\right|
 \le C\omega(e) Z_e,\qquad
 Z_e^2=\sum_{\pm}\left(
 |P_e^\pm(1/2)|^2+\int_0^{1/2}\frac{|P_e^\pm(u)|^2}{u^2}\,du
 \right).
\]
These bounds apply simultaneously to all poles by continuity of the
harmonic densities in the pole, starting with a countable dense set.

By \eqref{eq:edge-primitive}, $Z_e$ is the norm of a centered Gaussian
element of a Hilbert space with uniformly bounded second moment. Hence
it has a uniform Gaussian tail. For example diagonalizing the covariance
shows that $\mathbb E\exp(cZ_e^2)$ is uniformly bounded for small $c>0$.
Put $Z_e=0$ on real edges and $Z_Q=\sum_{e\subset\partial Q}Z_e$,
summing over the four edges of each square. Lemma~\ref{thm:7} applies
to these weights. Assign each exposed edge to its adjacent square in
$\mathcal N$. Summing the edge estimates and using Cauchy--Schwarz gives
\[
 \left|\int(h^0-h_\varepsilon^0)\,d\omega\right|
 \le C\sum_{Q\subset\mathcal N} Z_Q\,\omega(Q)
 \le C\left(\sum_{Q\subset\mathcal N}Z_Q^2\,\omega(Q)\right)^{1/2}
 \le C_\rho ,
\]
where we used bounded overlap and the fact that $\mathcal N$ lies in
a fixed compact set. This proves the second replacement.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:6}]
It remains to justify the conditional mean formula \eqref{eq:grid-mean}
for the random grid neighborhood and to combine the two estimates.

\par\smallskip
\noindent\textit{The information revealed by the curve.}
For each fixed finite union $N$ of grid squares, the event
$\{\mathcal N=N\}$ is determined by $h|_{N^\circ\cap\mathbb H}$.
Indeed, run the ODE using this restriction until the prescribed stop
or until the running point comes within $2\varepsilon$ of the complement
of $N$ in $\overline{\mathbb H}$. Up to this cutoff all smoothing disks,
including their reflected portions, use only the given restriction.
For kernels meeting the real line, first cut off a deterministic strip
along the line and pass to the Gaussian $L^2$ limit by integrability
of the Green kernel. A countable dense set of centers and continuity
then determine the smooth field.

Accept the run if it reaches the prescribed stop before the cutoff
and its grid neighborhood equals $N$. On $\{\mathcal N=N\}$ the actual
prefix has clearance at least $3\varepsilon$ from the relative complement
of $N$, so it is accepted. Conversely, uniqueness of the ODE identifies
every accepted run with the actual one. The same argument applies at
a first spatial or driving exit and recovers all earlier prefixes from a
later reveal. In particular the reveals form an increasing filtration.

\par\smallskip
\noindent\textit{The conditional law.}
For deterministic $N$, the domain Markov property gives a harmonic
conditional mean off $N$ and an independent zero-boundary GFF there.
To identify the mean, let $\omega_N^z=\omega_{\mathbb H\setminus N}^z$.
The pairing $\int h^0\,d\omega_N^z$ is measurable from the interior
restriction by parallel approximation of the edge traces from inside
$N$. For each fixed pole the same corner analysis as in
\eqref{eq:grid-density}, with constants now allowed to depend on the pole,
justifies truncation near the vertices and removal of the truncation
in Gaussian $L^2$.
For each test $\phi$ supported in $N^\circ\cap\mathbb H$ its covariance
with $\langle h^0,\phi\rangle$ is
\[
 \int G\phi(x)\,d\omega_N^z(x)=G\phi(z),
\]
since $G\phi$ is harmonic off $N$ and vanishes on the real line and
at infinity. This is precisely the Gaussian projection identity, tested
in $z$ against smooth functions off $N$.

For later use, the residual covariance for arbitrary tests is the
Green form of $\mathbb H\setminus N$ extended by zero. Indeed the
orthogonal complement in $\mathcal H$ of the interior observations
consists of functions vanishing almost everywhere on $N^\circ$.
It equals $\dot H_0^1(\mathbb H\setminus N)$ extended by zero, by the
trace theorem on the open edges and removal of the finitely many vertices
by logarithmic cutoffs of arbitrarily small Dirichlet energy, first
truncating unbounded functions.

Since $\{\mathcal N=N\}$ is measurable from the interior restriction,
the same conditional law holds on this event. The possible shapes $N$
are countable, so their harmonic versions give \eqref{eq:grid-mean}
simultaneously for the required prefixes and poles.

\par\smallskip
\noindent\textit{Conclusion.}
Writing $\omega=\omega_{\mathbb H\setminus\mathcal N}^z$, we have
\begin{align*}
 \widehat H_t^\varepsilon(z)-\mathbb E_z^{\mathrm{BM}}h_\varepsilon(Y)
 &=m(z)-\mathbb E_z^{\mathrm{BM}}m_\varepsilon(Y)\\
 &\quad+\mathbb E_z^{\mathrm{BM}}
       [h_\varepsilon^0(X)-h_\varepsilon^0(Y)]\\
 &\quad+\int(h^0-h_\varepsilon^0)\,d\omega .
\end{align*}
The first term is bounded in absolute value by $2\lambda$.
Lemmas~\ref{lem:exit-displacement} and~\ref{lem:grid-mollification}
bound the remaining terms by a deterministic constant $C_\rho$ with
probability tending to one, uniformly in $\xi,z$. Combining with
\eqref{eq:slit-extension} gives \eqref{eq:2.1} with
$B_\ast=3\lambda+C_\rho$.
\end{proof}

\subsection{Proof of the spatial tightness estimate}
\label{sec:spatial-tightness}

\begin{proof}[Proof of Proposition~\ref{prop:spatial-tightness}]
We reduce the estimate to the vertical crossings constructed in
Section~\ref{sec:3.3}. We use the following consequence of that construction.
For a real interval $I$ of length $L$ and $\varepsilon\le c_0 b$, except
on an event of probability at most $C\exp(-cL/b)$, a chord from a root
in $I$ crosses $I\times[0,b]$ from bottom to top between the vertical sides.
The chord uses the same centered field and the mean translated to its root.
The construction uses only stopped paths in bounded boxes.

Suppose $R>8\sqrt T$. Take $b=3\sqrt T$ and apply this estimate to
$[R/4,R/2]$ and $[-R/2,-R/4]$. By the disjointness argument in the proof of
Lemma~\ref{thm:8}, neither crossing can meet the chord from zero. Up to time $T$ that chord has height
at most $2\sqrt T<b$, so it cannot pass either crossing from one vertical
side of its rectangle to the other. On the event that both crossings
exist, every point of the prefix therefore satisfies
\[
 |\eta^\varepsilon(t)|^2\le R^2/4+4T<R^2.
\]
Taking the union bound over the two failures gives
\eqref{eq:spatial-tightness}, after adjusting the constants.
For $R\le8\sqrt T$ enlarge $C$ so that the bound is at least one.
\end{proof}

\section{Tightness and the limiting conditional law}\label{sec:3}

To extract a limit we must first rule out rapid travel near the real axis, where a long curve can
have small capacity. We estimate visits to a boundary layer and remove a cutoff in a Gaussian
pairing. The sign of the resulting pairing at the first semicircle gives tightness of the driving
ranges. We can then take limits of the driving occupation measures and the conditional fields
together.

\subsection{Visits near the real axis}\label{sec:3.1}

\begin{lemma}\label{thm:8}
For every fixed $x\ne0$ and $M,C<\infty$ positive,
\[
  \mathbb P\big\{\eta^\varepsilon\cap([x-M\varepsilon,x+M\varepsilon]+i[0,C\varepsilon])\ne\varnothing\big\}\longrightarrow0.
\]
Here $\eta^{\varepsilon}$ denotes the whole trajectory. In particular on any fixed bounded horizontal range, the
harmonic measure of the part of the slit at height at most $C\varepsilon$ tends to zero in expectation, uniformly
over stopped prefixes and poles of height at least $d>0$. This also holds for harmonic measure
weighted by the absolute value of the centered smoothed field.
\end{lemma}

\begin{proof}
Work first at smoothing scale one. Use the same centered field for all roots $p$, with translated
mean $m(z-p)$. Denote the corresponding paths by $\xi_{p}$. We use only countably many roots at once.
Lemma~\ref{lem:all-radii} applies to all these translated roots simultaneously.
If $p<q$, the smoothed mean from $p$ strictly exceeds that from $q$ in the upper half-plane, by the
strict monotonicity in the horizontal variable off the real axis and the even extension. The paths
are disjoint. Indeed an intersection minimizing the sum of the two times in compact prefixes
would close a Jordan loop with the interval between the roots. At this first meeting the lift on the
right path minus that on the left is strictly negative. The turns other than the meeting corner
sum to $\pi$ plus this difference. The corner contributes at most $\pi$, impossible for a positive loop.
Tangencies follow by inscribed polygons. Each proper interior chord separates the half-plane, so
the other chords lie on the sides dictated by their starting points.

For $S_{x}(C)=[x,x+iC]$, if $p<x$ and $\xi_{p}$ meets $S_{x}(C)$ then every intervening root also has this
property. Close the initial arc to its first meeting by the descending segment and the real interval.
An intervening trajectory starts into this bounded Jordan region, must leave it by properness,
cannot meet the other trajectory and cannot return to the axis. The argument for $p>x$ is the
reflection.

Let $L_{C}(x)$ and $R_{C}(x)$ denote hitting $S_{x}(C)$ by arbitrarily distant integer roots on the left and
right, respectively. By the preceding order observation each such event means that all integer
roots strictly on the indicated side hit. We claim
\[
  \mathbb P(L_C(x)\triangle R_C(x))=0.
\]
These events are stationary under integer translations. Their probabilities are invariant under
translations of $x$ by any fixed real number as well, because the integer lattice of roots can be
replaced by any fixed translate of it by the intervening-root property. The centered field with
integer horizontal translation is mixing. Its test covariances at large separation tend to zero by
the explicit Green kernel, and approximation by finite cylinders gives mixing for the whole field.
Reflection in the vertical through $x$, with field sign reversal and the translated lattice observation,
interchanges the two events in law.

If one exclusive event had positive probability, so would the other. By mixing there would be
$a<b$ with positive probability of both $R_{C}(a)\setminus L_{C}(a)$ and $L_{C}(b)\setminus R_{C}(b)$. On this event choose
$p<a$ far enough left that $\xi_{p}$ hits $S_{b}(C)$ but avoids $S_{a}(C)$, and $q>b$ far enough right with the
reverse property. Append to the two first-hit arcs the descending vertical segments to the axis.
They give disjoint crosscuts with alternating real endpoints $p<a<b<q$. This is impossible.

Fix $x$ and take all positive rational $C$. The minimum heights of intersection with the vertical
ray over $x$, with an empty minimum counted as infinity, are nondecreasing as the roots recede
on either side. The event identity implies the two limiting heights agree almost surely. If their
common value were finite, the same point over $x$ would be approached by trajectories from both
sides. Every fixed intermediate chord separates those two sequences. An interior limit would
therefore lie on every such chord, contradicting disjointness. A real limit is impossible too, since a
neighborhood of a real point different from the intermediate root is clear of that proper chord
and belongs to just one side. Thus both limiting heights are infinite. This works at all rational $x$
simultaneously and also for a fixed sequence of noninteger roots escaping to infinity by interposing
integer roots.

We next upgrade avoidance of the vertical segments to avoidance of a fixed bounded rectangle
in the closed upper half-plane. Otherwise take a sequence of escaping roots whose trajectories
enter the rectangle. Take a final passage from the sides or top of a strictly larger rectangle to the
inner one, inside the larger rectangle. These passages have diameter bounded below. If the widths
of their horizontal projections stay bounded below along a subsequence, some rational vertical
segment is hit infinitely often. Otherwise pass to a subsequence with widths tending to zero and
horizontal locations tending to $x_{\ast}$. Their vertical projections then cover a fixed nondegenerate
interval of positive heights.

The vector fields converge locally smoothly to the centered smoothed field plus a constant mean
$+\lambda$ or $-\lambda$ in the angle formula. The limiting horizontal velocity must vanish on the corresponding
vertical interval at $x_{\ast}$. Indeed a nonzero horizontal component persists with a fixed sign and a
positive lower bound on a smaller rectangle. Crossing its vertical height interval with speed at
most one would require a fixed positive horizontal width.

Such a vertical segment has probability zero. At two distinct rational positive heights in it,
the centered smoothed field at a common horizontal coordinate must take two values from fixed
countable sets. At each fixed coordinate this Gaussian pair has bounded joint density, uniformly
in the coordinate by stationarity. Nondegeneracy follows from linear independence of the two
odd-reflected convolution tests. For example extend the tests oddly to the plane and take Fourier
transforms. The two sine factors for different heights are linearly independent near the origin where
the kernel transform is nonzero. On a compact coordinate interval localize the first derivatives by
an integer bound. For a fixed pair of target values, a mesh of spacing $\delta$ now costs $O(\delta^{-1})O(\delta^{2})$ by
the density bound. Let $\delta\downarrow0$ and take a countable union over all choices. This proves rectangle
avoidance.

Translate by $-x$ and dilate by $1/\varepsilon$. The centered field has its scale-one law after the coordinate
change and smoothing, the root is $-x/\varepsilon$, and the box is fixed. Apply the preceding almost sure
avoidance in a common coupling along any deterministic sequence of scales. This proves the
probability claim.

Finally partition a fixed bounded segment into cells of width $\varepsilon$ and height $C\varepsilon$. For a pole of
height at least $d$, the harmonic measure on any cell is at most $C_{d,C}\varepsilon$ by comparison with hitting
an enclosing half-disk before the axis. This bound holds for every prefix. The supremum of the
absolute centered mollification in each cell has uniformly bounded second moment by scaling and
smoothness. Writing $p_{I}$ for the probability that the entire trajectory meets cell $I$, Cauchy--Schwarz
bounds the expectation of the weighted mass, uniformly even under selection of a pole and prefix,
by
\[
  C_{d,C,\rho}\sum_I\varepsilon\,p_I^{1/2}.
\]
The step functions taking values $p_{I}$ tend to zero at every $x\ne0$ by the box estimate with an
enlarged width, and are bounded by one. Dominated convergence gives the conclusion. The same
proof with unit weight proves the unweighted statement.
\end{proof}

\subsubsection*{A Gaussian estimate}
Here and below we frequently compare two conditional means of the same
real Gaussian observation $X$. Suppose that given two nested histories its laws are Gaussian with
respective means $P_{s},P_{t}$ and variances $v_{s},v_{t}$ with $v_{s}\ge v_{t}$. A probe chosen using the first history is
allowed. Twice conditioning $\exp(\upsilon X)$ gives
\begin{equation}\label{eq:3.1}
  \mathbb E\big[\exp\big(\upsilon(P_t-P_s)-\tfrac12\upsilon^2(v_s-v_t)\big)\mid\mathcal F_s\big]=1.
\end{equation}
One can truncate the original positive variable before conditioning. On $\{v_{s}-v_{t}\le q\}$ the
event $P_{t}-P_{s}\ge u$ therefore has conditional probability, with this restriction included, at most
$\exp(-u^{2}/(2q))$ for $u,q>0$. Use $\upsilon=u/q$ and use $-X$ for the other tail. We will also use the
trivial initial history for the grid reveal at random times.

\subsection{Removing the boundary cutoff}\label{sec:3.2}
Suppress $\varepsilon$ on maps and projections at the smooth scale.
In formulas involving a test which touches the real axis, smoothing the projected field means
taking the conditional expectation of the smoothed centered field. The two definitions agree by
the deterministic strip approximation in Section~\ref{sec:conditional-mean}.

\begin{lemma}\label{thm:9}
Let $\beta_{\varepsilon}(y)=\beta(y/\varepsilon)$ vanish below $3\varepsilon$ and equal one above $4\varepsilon$, smoothly. In the pairing
\[
  \int_{\mathbb H}(\mathcal S_\varepsilon\widehat h_t^0)\frac{-\Delta(\beta_\varepsilon u)}{2\pi}
\]
one can remove $\beta_{\varepsilon}$ with $o(1)$ error in $L^{1}$ on the following localizations. The Laplacian includes the
interior boundary measure of the zero extension. It excludes the old axis.
\begin{enumerate}
\item
Take $u=\Phi(g_{t})$ with $\Phi$ vanishing on the line, uniformly bounded in $C^{2}$ with common
compact support in $\overline{\mathbb{H}}$, and time and past driving range bounded.
\item
Stop on first hitting the unit semicircle. In the unit half-disk $Q$ take $D$ the left component
and $u=\xi G_{D}\phi$, with $\phi$ a fixed nonnegative smooth interior probe and $\xi$ supported near a
compact subinterval of $(0,1)$ away from the arc of the circle. Use this on the event that
$Q\cap\{y>r\}\subset D$ with $r$ small and the probe above this height.
\end{enumerate}
The estimates in case 1 are uniform in deterministic time and admit bounded weights and time
integration. In case 2 the reveal is at the specified stop.
\end{lemma}

\begin{proof}
In both cases $|u|\le Cy$, and the integrated squared gradient in $0<y<6\varepsilon$ is $O(\varepsilon)$. Use
conformal change of area and $\operatorname{Im}g_{t}(z)\le\operatorname{Im}z$ in case 1. For case 2 put $u_{0}=G_{D}\phi$. Take a smooth
cutoff $\zeta$ equal to one below $6\varepsilon$, supported below $8\varepsilon$ and satisfying $|\zeta'|\le C/\varepsilon$. The probe is above
that strip for small $\varepsilon$. Test the Green equation with $\zeta^{2}u_{0}$ and absorb the mixed term to get
\[
  \int_D\zeta^2|\nabla u_0|^2\,dA\le 4\int_D|\zeta'|^2u_0^2\,dA\le C\varepsilon,
\]
since $0\le u_{0}\le G_{\mathbb{H}}\phi\le Cy$ there and the horizontal range is bounded. Multiplication by $\xi$ preserves
the estimate. The bulk contribution of $(1-\beta_{\varepsilon})\Delta u$ is negligible by these bounds, conformal change
for the second derivatives in case 1 and the $O(1+|\log\varepsilon|)$ bound in $L^{2}$ for the supremum of the
smoothed projection over the bounded strip. This last bound follows from conditional Jensen and
a union bound over scale-$\varepsilon$ boxes for the centered field. On each such box the supremum has
bounded moments of every fixed order by scaling.

For the slit measure in case 1, bounded chart density on a bounded real interval gives domination
by a constant times harmonic measure from a high pole. In case 2 use exit measure from the
probe. The mass in each cell of width $\varepsilon$ and height $4\varepsilon$ is $O(\varepsilon)$ by comparison with an enclosing
half-disk. Cauchy--Schwarz bounds the absolute expectation by $C\sum_{I}\varepsilon p^{1/2}_{I}$ for the probabilities of
visits to these cells by the full path. This tends to zero by Lemma~\ref{thm:8}.

For $2\beta'_{\varepsilon}\partial_{y}u+\beta''_{\varepsilon}u$, divide the base into blocks of length $k\varepsilon$. Mark blocks within $M\varepsilon$ of the full
trajectory, $M>10k$. Their expected total length tends to zero by Lemma~\ref{thm:8}. On the marked
strip the expected squared field integral is $o(\varepsilon)$ by the bounded fourth moments in each cell.
More precisely the contribution from cell $I$ is at most $C\varepsilon^{2}\mathbb{P}\{I\text{ is marked}\}^{1/2}$, and one sums by
Cauchy--Schwarz. The gradient energy estimate and Cauchy--Schwarz give $o(1)$ after the cutoff
derivatives. On an unmarked block
\[
  u=yc_I+O(\varepsilon k/M),\qquad\partial_y u=c_I+O(k/M),\qquad |c_I|\le C
\]
for sufficiently small $\varepsilon$ at fixed $M,k$. In case 1 reflect $g_{t}$ and use the height bound for its imaginary
part to obtain $|g'_{t}|\le C$ and $|g''_{t}|\le C/(M\varepsilon)$. In case 2 the potential is zero there or has the same
reflected estimates. Smooth factors add $O(k\varepsilon)$ to the derivative error. Take absolute values of
each deterministic block integral before multiplying by $c_{I}$. The weight $2\beta'_{\varepsilon}+y\beta''_{\varepsilon}$ has bounded
vertical $L^{1}$ norm. Conditional Jensen on the deterministic block test reduces the second moment
to that for the original smoothed centered field. Its absolute covariance in the strip is at most
$C(1+|x-x'|/\varepsilon)^{-2}$, by scaling at distances of order $\varepsilon$ and the explicit Green formula further away.
Consequently the squared integral divided by squared block length has expectation at most
\[
  \frac{C}{(k\varepsilon)^2}\int_0^{k\varepsilon}\int_0^{k\varepsilon}(1+|x-x'|/\varepsilon)^{-2}\,dx\,dx'\le C'/k.
\]
The expected absolute integral per unit block length is $O(k^{-1/2})$. Thus the total remaining cost is
$O(k/M+k^{-1/2})$. Send $\varepsilon$ to zero, then $M$, then $k$ to infinity.

\end{proof}

\subsection{The first semicircle and spatial tightness}\label{sec:3.3}
In case 2 of Lemma~\ref{thm:9}, let $\nu$ be the exit time,
$A_{r}=\{Q\cap\{y>r\}\subset D\}$ and take $\xi\ge0$. Write $u=\xi G_{D}\phi$, extended by zero, $V=\mathcal{S}_{\varepsilon}(\beta_{\varepsilon}u)$.
Define $W(v)=\langle h^{0},-\Delta v/(2\pi)\rangle$ for smooth compactly supported $v$. We claim
\begin{equation}\label{eq:3.2}
  \mathbb E\left[\mathbf 1_{A_r}\left\langle\widehat h_\nu^0,-\frac{\Delta V}{2\pi}\right\rangle\right]\le0.
\end{equation}

Increasing the field by a smooth nonnegative perturbation supported a positive distance above
the axis moves its full chord weakly to the left, when $\varepsilon$ is smaller than that distance. For a strict
comparison first move the perturbed starting root a little to the left, translating its deterministic
mean with the root. Its lift is strictly larger everywhere in the upper half-plane, so the two complete
trajectories are disjoint by the first-meeting argument of Lemma~\ref{thm:8}. A compact perturbation
preserves the real boundary behavior and the far-column escape argument. Continuous dependence
up to every fixed arclength and separation by the original proper chord give the weak order at the
same root.

Up to first exit from $Q$ the perturbed path lies in the closure of the former left component.
Indeed the perturbation does not change the initial arc. At an interior point of the stopped
original arc the local right side belongs to the open right side of the full chord. Entering the right
component before exit would violate the order of the two chords. The open right component is
connected to the positive base, hence is contained in the new right component. Thus the new left
component is contained in $D$. Green monotonicity gives a decrease of $u$. Since $\beta_{\varepsilon}u$ is supported
above $3\varepsilon$, its convolution on $\mathbb{H}$ uses only the positive part of the kernel. Both $V$ and $\mathbf{1}_{A_{r}}$ decrease
under the shift.

Let $e_{p}=\vartheta_{b}(\cdot-p)$ with a nonnegative symmetric smooth approximate identity of radius $b<\varepsilon/8$.
Only centers in a fixed bounded set above $7\varepsilon/4$ matter to $\int Ve_{p}dA$. Set $Z_{p}=\mathbf{1}_{A_{r}}\int Ve_{p}dA$. For
every $\upsilon>0$,
\[
  \mathbb E\big[Z_p\big(\exp\{\upsilon W(e_p)-\upsilon^2\|e_p\|_\nabla^2/2\}-1\big)\big]=\mathbb E[Z_p(h^0+\upsilon e_p)-Z_p(h^0)]\le0.
\]
Divide by $\upsilon$ and let it decrease to zero, at fixed $b,\varepsilon$. The Gaussian shifts have bounded norms
uniformly in the center at fixed $b$. Integrate in $p$. Sending $b$ to zero gives $\mathbb{E}[\mathbf{1}_{A_{r}}W(V)]\le0$, since
the two extra convolutions converge in smooth test seminorms, with deterministic bounds at fixed
$\varepsilon$ from $G_{D}\phi\le G_{\mathbb{H}}\phi$. The test $V$ and the indicator are known at the reveal. Approximation by
simple random tests and conditional expectation prove \eqref{eq:3.2}. No differentiation of a hitting time
is involved.

\subsubsection*{A vertical crossing with positive probability}
We need a box of fixed width in which a smooth chord reaches height one with probability
bounded below uniformly at small radii.
A right exit staying below $r$ implies $A_{r}$. Conversely $A_{r}$ implies that the stopped arc stays below
$r$ and exits to the right. Indeed the cap above height $r$ is connected, and its side of the arc is
determined by the part of the semicircle on its boundary. The capacity tends to zero uniformly on
$A_{r}$ as $r\downarrow0$. All hulls are bounded and their complements converge in kernel sense to $\mathbb{H}$. Reflection
outside the unit disk gives convergence of the hydrodynamic coefficients.

By symmetry of the odd convolution kernel, \eqref{eq:3.2} and Lemma~\ref{thm:9} imply
\[
  \mathbb E\left[\mathbf 1_{A_r}\int\mathcal S_\varepsilon\widehat h_\nu^0\frac{-\Delta(\xi G_D\phi)}{2\pi}\right]\le o(1).
\]
Choose $\xi\ge0$ equal to one near $[.4,.6]$, supported near $[.3,.7]$, and $\phi$ a probability probe in a small
disk about $1/2+id$ for a fixed small $d>0$. Add $m+\chi\arg g'_{\nu}$ in the pairing. Its total contribution
is zero by Green's formula, since the support avoids root and tip and $D$ has no positive base there.
On the slit the smoothed centered projection agrees with the actual centered smoothing, so the
corrected boundary value is $-a+O(\varepsilon)$ by \eqref{eq:bank-winding}. Its measure in the pairing is minus $\xi$ times
the exit measure from $\phi$. The weighted mass is bounded below since Brownian paths staying near
the chosen interval until hitting the axis must first meet the slit. The bulk integral of $m$ equals its
positive weighted boundary integral. More explicitly, if $\omega$ is the exit measure averaged over the
probe and $b$ is the interior density of $-\Delta(\xi G_{D}\phi)/(2\pi)$, the signed measure of the full pairing is
$bdA-\xi d\omega$. For every harmonic addition $H$ used here,
\[
  \int_D bH\,dA=\int_{\partial D}\xi H\,d\omega.
\]
This follows by integrating by parts, since $G_{D}\phi$ is zero on the boundary and its inward normal
derivative divided by $2\pi$ is the exit density. The cutoff avoids the two endpoints of the crosscut
on the event in question. In particular the combined contribution of the bulk $m$ and the negative
of the corrected boundary term is bounded below by a positive constant. Indeed $m$ approaches $\lambda$
uniformly on this part of the slit, and the corrected boundary value approaches $-a$.

The other bulk terms vanish in expectation with the indicator, sending $\varepsilon\downarrow0$ then $r\downarrow0$. Away
from the axis the conditional variance loss of each fixed small radial probe tends to zero on this
event by comparison with the domain above $r+5\varepsilon$. Apply \eqref{eq:3.1} with the trivial initial history on
the event of small variance loss, without conditioning on $A_{r}$. Harmonic averaging gives convergence
of the projected term on compacta and the derivative correction vanishes there.

For uniform integrability put $u_{0}=G_{D}\phi$. The bulk density is $\xi\phi-(2\nabla\xi\cdot\nabla u_{0}+u_{0}\Delta\xi)/(2\pi)$.
Within distance $s$ of the slit or base $u_{0}\le C\sqrt{s}$ by Beurling. Testing with $u_{0}\wedge C\sqrt{s}$ bounds
the integrated squared gradient there by $C'\sqrt{s}$. At distances in $[s/2,s]$, $s>20\varepsilon$, the projected
supremum has $L^{2}$ norm $O(1+|\log s|)$ by Jensen and harmonic averaging at radius $s/20$. Cover
by $O(s^{-2})$ boxes and use the Gaussian tail of the rescaled Sobolev norm through two derivatives,
whose expected square is $O(1+|\log s|)$ by the Green kernel. Below $20\varepsilon$ use the bound at radius
$\varepsilon$. For the angle use separate layers $s/2<\operatorname{Im}g_{\nu}\le s$. Its size is $O(1+|\log s|)$ by the reverse
Loewner equation. In these layers $u_{0}\le Cs$ by comparison with the full slit Green potential in
chart coordinates, with probe images high. The same truncation bounds gradient energy by $Cs$.
These dyadic tails vanish by Cauchy--Schwarz, since both layer parameters are at most twice the
physical strip height near the base.

Thus $\lim_{r\downarrow0}\limsup_{\varepsilon\downarrow0}\mathbb P(A_r)=0$. Fix $r$ so small that
the two reflected low exits together have probability below $1/2$ for all sufficiently
small smoothing radii. By dilation, for some $W_0<\infty$ an ordinary trajectory reaches
height one in $[-W_0,W_0]\times[0,1]$ with probability at least $1/2$ at every sufficiently
small radius. We can enlarge $W_0$ for strict side clearance.

\subsubsection*{From one vertical crossing to exponential tails}
First record the Gaussian inequality used throughout the proof. Take horizontal intervals
$[x_j,x_j+W]$ of width $W\ge1$ with gaps at least six, and set
$U_j=(x_j-1,x_j+W+1)\times(0,2)$.
For arbitrary events $E_{j}$ of these field restrictions there exists a numerical $q_{0}<\infty$ such that
\begin{equation}\label{eq:9.2}
  \mathbb{P}\Big(\bigcap_j E_j\Big)\le\prod_j\mathbb{P}(E_j)^{1/q_0}.
\end{equation}
Choose smooth cutoffs $\xi_{j}$ equal to one on $U_{j}$, supported in $(x_{j}-2,x_{j}+W+2)\times[0,3)$ relative
to the closed half-plane, with uniformly bounded derivatives. The supports are disjoint. For
$u\in\dot{H}^{1}_{0}(\mathbb{H})$,
\[
  \sum_j\|\xi_j u\|_\nabla^2\le C\Big(\|u\|_\nabla^2+\int_{\mathbb{R}\times(0,3)}|u|^2\,dA\Big)\le q_0\|u\|_\nabla^2.
\]
The last estimate follows by integrating from the zero trace on the real line. For tests $\phi_{j}$ in $U_{j}$,
write $G$ for the Green operator and use the Dirichlet norm normalized by $1/(2\pi)$. Then
\[
  \left|\sum_j\langle\phi_j,u\rangle\right|=\left|\sum_j(G\phi_j,\xi_j u)_\nabla\right|\le\Big(\sum_j\|G\phi_j\|_\nabla^2\Big)^{1/2}q_0^{1/2}\|u\|_\nabla.
\]
By duality the joint covariance of finite probe vectors is bounded by $q_{0}$ times its block diagonal.
Gaussian H\"older \cite[Theorem 1(i)]{CDP} proves \eqref{eq:9.2} for finite probes. Conditional expectation on
increasing finite probe families, using a countable determining set, gives the result for the
restrictions.

The same proof works for separated half-annuli about a common real point. Choose cutoffs on
disjoint doubled annuli of radii comparable to $s_j$ with gradients bounded by $C/s_j$.
Angular Poincar\'e on semicircles, using the zero endpoint traces, bounds the sum of
the squared cutoff energies by a constant times the Dirichlet energy. The exponent in
\eqref{eq:9.2} can then depend on the fixed annulus ratios.

For horizontal bands a wider separation improves the exponent.
For events
$D_{j}$ measurable on disjoint horizontal bands $[a_{j},b_{j}]$ in increasing order with $a_{j+1}/b_{j}\ge G>1$,
\begin{equation}\label{eq:9.3}
  \mathbb{P}\Big(\bigcap_j D_j\Big)\le\prod_j\mathbb{P}(D_j)^{1/q(G)},\qquad q(G)=1+2\sum_{l\ge1}G^{-l/2}.
\end{equation}
Indeed the horizontal Fourier covariance at frequency $\xi$ is proportional to $\sinh(|\xi|y)e^{-|\xi|y'}/|\xi|$ for
$y\le y'$. It factors across intermediate heights, so by the Gaussian Markov property the correlation
operator between the past below $b$ and future above $a>b$ has norm at most $\sup_{\xi}[(e^{2|\xi|b}- 1)/(e^{2|\xi|a}-1)]^{1/2}\le\sqrt{b/a}$. Equivalently, project linear probes onto the two boundary traces
frequency by frequency. The block row sum then gives covariance domination by $q(G)$ times the
block diagonal. Apply Gaussian H\"older \cite[Theorem 1]{CDP} to finite probe families and pass to the
generated sigma fields.

\subsubsection*{Blocking a horizontal traversal}
Let $I$ be an interval of length $L$ on the real line. Except on an event of probability
at most $Ce^{-cL/b}$, a translated ordinary chord rooted inside $I$ crosses
$I\times[0,b]$ from bottom to top strictly between the vertical sides.
Here the smoothing radius satisfies $\varepsilon\le c_0 b$. Indeed, place at least
$cL/b$ separated copies of the preceding box, scaled by $b$, when $L/b$ is large.
Use the same centered field in all boxes. Run the chords until first exit, so the tests
depend only on the indicated enlarged columns. Apply \eqref{eq:9.2} to their failures.
Enlarge $C$ for bounded $L/b$. Every such crossing blocks horizontal traversal of the
strip by any disjoint chord. We may use height $2b$ for the block to avoid endpoint issues.

This is the crossing estimate used in Section~\ref{sec:spatial-tightness}.
The argument there now gives
\begin{equation}\label{eq:3.3}
 \mathbb P\{\sup_{t\le T}|\eta^\varepsilon(t)|\ge R\}
 \le C\exp(-cR/\sqrt T),\qquad \varepsilon\le c_0\sqrt T .
\end{equation}
For $0\notin I$ the crossing of height $2b$ likewise bounds the probability
that the chord from zero ever traverses $I\times[0,b]$ horizontally by
$C\exp(-cL/b)$ when $\varepsilon\le c_0b$.

This proves boundedness in probability of the physical ranges. If the hull stays in the disk of radius
$R$, reflection and exterior distortion bound the real support of the inverse map by $[-CR,CR]$,
which also contains the driving values. Thus the driving suprema are bounded in probability on
every finite horizon.

\subsection{A limit of driving measures and fields}\label{sec:3.4}
A bound on the driving range alone gives no
modulus of continuity. For a sequence $\varepsilon\downarrow0$ we therefore keep the random measure whose integral
against $\varphi$ on $[0,T]\times\mathbb{R}$ is $\int^{T}_{0}\varphi(t,U^{\varepsilon}_{t})dt$. On a bounded driving range this is a measure on a
compact rectangle of total mass $T$. Its time marginal is Lebesgue measure, which passes to a weak
limit. Disintegration gives a probability measure $\nu_{t}$ at almost every time.

More precisely, extract jointly with $h$ the weak limits $dt\nu_{t}(dv)$ of $dt\delta_{U^{\varepsilon}_{t}}(dv)$, the primitives
$J^{\varepsilon}_{t}=2\int^{t}_{0}U^{\varepsilon}_{s}ds$ and the monotone real images $g^{\varepsilon}_{t}(\pm1)$ in time $L^{1}$ and at rational times. Include
driving suprema on integer intervals for the representation only, never in the observed filtration. Use
a diagonal extraction over integer horizons and a Skorokhod representation in the corresponding
separable spaces. In this representation ranges are bounded on each horizon. The primitive
converges uniformly to twice the integrated barycenter. Use Helly's theorem for the real images,
which are bounded by real comparison.

The limiting equation has velocity $\int2/(g_{t}(z)-v)\nu_{t}(dv)$. On compact surviving sets convergence
follows by integrating along a limiting trajectory and Gronwall up to exit from a collar. The
integrated errors tend to zero uniformly in time by equicontinuity. The reverse equation stays
above the initial height and gives local convergence of inverse maps and hydrodynamic logarithms
also for varying terminal times. The equations are inverse by uniqueness. This gives kernel
convergence to $D_{t}=f_{t}(\mathbb{H})$. Compacta there are eventually clear of the full grid, and Green forms
on them converge by sandwiching between interior exhaustions connected to a high pole and the
unthickened domain.

Retain the projected fields in strong local $L^{2}(dt,H^{-3}_{\mathrm{loc}})$ and at countably many times. For a test
projection $P_{t}$ the martingale estimate
\[
  \mathbb E\int_0^{T-r}|P_{t+r}-P_t|^2dt\le r\sup_t\mathbb E P_t^2
\]
follows by variance differences. After compact cutoff the individual Fourier second moments are
uniformly bounded by Green integrability. Sum with $H^{-2}$ weights. Piecewise time averages on
mesh $r$ cost $O(r)$ in expected squared norm, and for fixed mesh are tight in the weaker space by
compact embedding. This proves tightness by approximation. Pass to a subsequence converging for
almost every pair of time and sample. By Fubini choose a full-measure set of deterministic times
at which this convergence holds almost surely and at which the limiting projected distribution
is recovered from its past time averages. Use Lebesgue differentiation in each localized Hilbert
space, and likewise take almost sure continuity times of the monotone real observations. Current
observations at these times can be included in the tests of the past in the Gaussian identity. On
surviving compacta the convergence is locally smooth by harmonicity. At such times the corrected
harmonic function
\[
  F_t=(\widehat h_t^0+m)\circ f_t-\chi\arg f_t'
\]
is bounded by a deterministic $B_{\ast}$ by Proposition~\ref{thm:6}, using an exhaustion of the positive-clearance
localizations. We use the same notation for boundary values. Let $\mathcal{F}_{t}$ denote the history of the
driving measures, their primitives, the real observations and the projected distributions through $t$.
Conditional on these observations, excluding the original field and the full-horizon range bounds,
the field on $D_{t}$ is Gaussian with this corrected chart mean and chart covariance $G_{\mathbb{H}}$.

Indeed multiply the finite conditional characteristic function identity by bounded continuous
tests of the past restricted to $[0,t]$, on strict survival of deterministic probes. Use the kernel
comparisons, exhaust survival events and use a countable dense set of probes. Simple approximation
then allows past-measurable interior probes. This makes no assertion inside swallowed regions.

For the survival localization, stop the forward equation for points of a deterministic compact
set by replacing the height in the denominator below $d/2$ by $d/2$. Continuous cutoffs of the
minimum height along these modified trajectories, supported where the minimum exceeds $d$, are
continuous under convergence of the driving measures on bounded ranges. This follows from the
same Gronwall estimate, uniformly in the compact set by finite nets. At a time where such a cutoff
is active all the true trajectories agree with the modified ones. Letting $d$ decrease to zero exhausts
strict survival. The range suprema are used only for pathwise convergence in the representation.

The conditional characteristic function used above, in physical coordinates for a test $\phi$ supported
on the surviving compact set, is
\[
  \exp\left(i\langle\widehat h_t^0+m,\phi\rangle-\tfrac12\iint\phi(z)G_{D_t}(z,w)\phi(w)\,dA(z)\,dA(w)\right).
\]
At the mesh one uses the grid complement in the covariance. The exponential has modulus at most
one. Hence the localized identities pass by bounded convergence. For a countable dense family
of tests, real linear combinations and monotone class approximation give the joint conditional
law. Time zero can initially be taken with trivial history and mean $m$. We call the positive
deterministic times with the above properties good times.

\section{Boundary signs and the limiting driver}\label{sec:4}

We show that the limiting occupation measure is supported on the graph of a continuous
function. A positive perturbation moves the smooth curve to the left. We turn this order into
a sign for the limiting boundary values by computing the variation at fixed capacity. The sign
first forces the driving measure to concentrate at each typical time, then gives a tail bound for
increments. Finally we recover the Brownian motion in the conditional means and describe how
the boundary data evolve when we restart the chain.

\subsection{Variation at fixed capacity}\label{sec:4.1}
Write $r^{\pm}_{t}$ for the limiting real observations at $\pm1$. We use
their monotonicity and make no assumption that they are the images of $\pm1$ for the limiting
equation.

\begin{proposition}\label{thm:10}
Almost surely, for almost every $t$, $\nu_{t}$ is a point mass at $U_{t}=\tfrac12\partial_{t}J_{t}$, and
\begin{equation}\label{eq:4.1}
  F_t(x)\le-a\quad(x<U_t),\qquad F_t(x)\ge a\quad(x>U_t)
\end{equation}
for Lebesgue almost every indicated $x$.
\end{proposition}

For the next calculations fix $\varepsilon$ and omit it in the notation. Perturb $h^{0}$ by $\upsilon e$ for a nonnegative
smooth compactly supported function $e$ at distance greater than $\varepsilon$ from the axis. Write $\delta$ for
differentiation at $\upsilon=0$. The normal displacement of the trajectory to its left is nonnegative. In
arclength, if $N$ is the left unit normal, $b$ the unit vector field and $p$ the scalar normal displacement,
the variational equation gives
\[
  p'=(N\cdot Db\,N)p+(\mathcal S_\varepsilon e)(\eta)/\chi,\qquad p(0)=0.
\]
The tangential part cancels on differentiating the moving normal. A time change adds only
tangential velocity. We work on the full probability event where the fixed-scale curve is proper
with infinite capacity. The same properties hold simultaneously for these compact perturbations
by Lemma~\ref{lem:all-radii}, since the smoothed perturbations vanish on the real line.

There is a nonnegative finite measure $\mu_{t}$ such that, with $w=g_{t}(z)$,
\begin{equation}\label{eq:4.2}
  \delta g_t(z)=-\int\frac{\mu_t(ds)}{(w-U_t)(w-s)},\qquad L_t:=\mu_t(\mathbb R)=-\delta J_t.
\end{equation}
Here $\mu_{t}$ depends linearly on the direction $e$. In particular $\delta g_{t}(1)$ and $\delta g_{t}(-1)$ are both nonpositive,
since the support lies on the two banks between those images.

For a smooth moving slit at fixed positive arclength use a smooth ambient deformation $\varphi_{\upsilon}$,
identical near the root and infinity, carrying the base slit to the varied slit. Such a deformation is
obtained in a tubular neighborhood by extending the variation past the endpoint and cutting off.
We can vary the endpoint in the same chart, using a tangential reparametrization that is fixed
near the root. This makes the deformation smooth in the two parameters. The hydrodynamically
normalized map $\mathcal{W}_{\upsilon}=g^{\upsilon}\circ\varphi_{\upsilon}\circ f$ of $\mathbb{H}$ to itself extends by reflection to a quasiconformal map.
Its Beltrami coefficients have common compact support, depend differentiably in $L^{\infty}$ on the
parameter and vanish at parameter zero. Indeed the coefficient on $\mathbb{H}$ is the pullback by $f$ of the
ambient coefficient.

The derivative of $\mathcal{W}_{\upsilon}$ in the parameter exists locally uniformly up to the line. To see this, solve
for $\bar{\partial}(\mathcal{W}_{\upsilon}-\mathrm{id})$ by the Neumann series for the Beltrami coefficient times the Beurling transform
on an $L^{p}$, $p>2$, using boundedness of that transform. The Cauchy transform of the resulting
compactly supported data gives $\mathcal{W}_{\upsilon}-\mathrm{id}$ by normalization, continuously in the uniform norm on
compact sets. This also differentiates the Laurent coefficients at infinity and the image of the tip.

At a smooth tip the mapping-out map in a square-root coordinate has nonzero boundary
derivative. Consequently the capacity derivative with respect to arclength is strictly positive.
Indeed a further segment of length $l$ in this chart, mapped out and divided by $\sqrt{l}$, tends to a
nondegenerate vertical segment, whose capacity is positive, and capacities converge by kernel
convergence with uniform containment. The same deformation calculation applies to moving the
endpoint along the curve. Thus the implicit function theorem gives differentiability also at fixed
capacity, locally uniformly on compact positive time intervals. For a fixed direction supported as
above, the initial arc is unchanged up to some positive time.

In this parametrization
\[
  \delta g_t(f_t(w))=\delta\mathcal W(w)-\frac{\delta\varphi(f_t(w))}{f_t'(w)}.
\]

At the tip, smooth boundary regularity in the square-root coordinate gives
\[
  f_t(w)=\eta^\varepsilon(t)+c_t(w-U_t)^2+o(|w-U_t|^2),\qquad f_t'(w)=2c_t(w-U_t)+o(|w-U_t|),\qquad c_t\ne0.
\]
In particular the limit of $(w-U_{t})\delta g_{t}(f_{t}(w))$ there is $-\delta\varphi(\eta^{\varepsilon}(t))/(2c_{t})$. This rules out a singular
term at the tip in the following Schwarz integral.

Multiply by $w-U_{t}$. The product extends continuously to the line since $f'_{t}$ has a simple zero at
the tip in the sense of the square-root chart, and the deformation vanishes near the root. The
imaginary part of $\delta g_{t}(f_{t}(x))$ on the left and right banks is respectively $-p/|f'_{t}(x)|$ and $p/|f'_{t}(x)|$,
and is zero on the old real intervals. Thus the product has nonnegative boundary imaginary part.
It decays at infinity since the capacity coefficient is fixed. Schwarz integration gives \eqref{eq:4.2}, with
density the boundary imaginary part of the product divided by $\pi$. The coefficient of $1/z^{2}$ in
$g_{t}(z)$ is $J_{t}$ by the Loewner equation, proving the mass identity. In particular $\partial_{t}L_{t}=-2\delta U_{t}$, by
differentiating the primitive.

These variation formulas can be used under spatial integration against smooth densities. Pulling
such an integral back by $\varphi_{\upsilon}$ differentiates on a fixed domain. The boundary term from the change
of variables vanishes for functions zero on the slit, and the inverse square-root singularity at the
tip is integrable. For each fixed realization and direction the local deformation bounds can be
made uniform on a compact interval of positive times by a finite cover.

\subsection{A signed inequality in the Loewner chart}\label{sec:4.2}
Fix a nonnegative smooth time test $k$
compactly supported inside $(0,T)$, and a nonnegative $\psi\in C^{\infty}_{c}(\mathbb{R}^{2})$, allowing nonzero values on
the axis. Put
\[
  \Phi_t(w)=\psi(w)y(U_t-x),\qquad w=x+iy,\qquad u_t(z)=\Phi_t(g_t(z)),
\]
with zero values on the slit. Let $C_{t}$ be the product of smooth cutoffs of $g_{t}(1)$ and $-g_{t}(-1)$, each
nonincreasing, equal to one up to $R$ and zero beyond $2R$, $R>2$. Thus $\partial_{t}C_{t}\le0$. Where the
weight or its variation is active all previous drivers are bounded by $2R$, since the two real images
move outwards and enclose the driver. Let $B$ be a bounded nonnegative smooth function with
bounded derivatives of finitely many $J_{s},\arctan g_{s}(\pm1)$ at rational times preceding the support of
$k$. Let $q$ be a nonnegative bounded smooth function of finitely many fixed interior field pairings
with bounded first derivatives.

For the physical vertical cutoff $\beta_{\varepsilon}$ of Lemma~\ref{thm:9} set $V_{t}=\mathcal{S}_{\varepsilon}(\beta_{\varepsilon}u_{t})$. We claim
\begin{equation}\label{eq:4.3}
  \mathbb E\int k(t)BC_t q\Big\langle\widehat h_t^0,-\Delta V_t/(2\pi)\Big\rangle\,dt\le o(1).
\end{equation}

Here is the key cancellation. In the next two formulas $w=g_{t}(z)$ and the time derivative is at
fixed $z$. Equation \eqref{eq:4.2} gives
\[
  \delta[y(U_t-x)]=-\tfrac12 y\,\partial_t L_t-y\int\frac{\mu_t(ds)}{|w-s|^2},\qquad\partial_t y=-\frac{2y}{|w-U_t|^2}.
\]
Integrate the first summand by parts in $t$ against $kBC_{t}\psi(w)$. At fixed $z$, $y(U_{t}-x)=-\operatorname{Im}((w- U_{t})^{2})/2$, so the displayed identity also follows by multiplying \eqref{eq:4.2} by $w-U_{t}$. More explicitly,
integration of $-\tfrac12\psi y\partial_{t}L_{t}$ replaces this term by $\tfrac12L_{t}\partial_{t}(\psi y)$ and the derivatives of the weights. In
particular
\[
  \tfrac12 L_t\psi\,\partial_t y=-\frac{L_t y\psi}{|w-U_t|^2}.
\]
The time derivative of $C_{t}$ has nonpositive contribution. The two negative terms now have combined
magnitude
\[
  kBC_t\,y\psi(w)\left(\frac{L_t}{|w-U_t|^2}+\int\frac{\mu_t(ds)}{|w-s|^2}\right).
\]
The terms differentiating $\psi$ in the variation and in time are bounded in absolute value in sum by
\[
  kBC_t\,y|\nabla\psi(w)|\left(\int\frac{\mu_t(ds)}{|w-s|}+\frac{L_t}{|w-U_t|}\right).
\]
Since $|\nabla\psi|^{2}\le C\psi$, absorb these terms at cost $CyL_{t}$ on the localization. The time derivative of $k$
costs the same. Derivatives of $B,C_{t}$ in the field cost at most a constant times $y$ times the sum of
the absolute variations of the observed variables. These bounds concern only the support of $\psi$
and its derivatives. The physical support there is in a fixed compact subset of $\overline{\mathbb{H}}$ by the reverse
Loewner equation. In the integrations by parts one can omit $z$ on the full finite smooth trajectory,
a planar null set. The deformation argument above justifies the resulting formulas after spatial
integration.

Take $e=e_{p}=\vartheta_{\delta}(\cdot-p)$ a nonnegative smooth symmetric approximation to the identity
supported in a disk of radius $\delta<\varepsilon/8$ about $p$ (here $\delta$ in the subscript denotes the radius). Pair
the varied test with $e_{p}$ in area measure. Only centers above $3\varepsilon-\varepsilon-\delta$ in a fixed bounded region
matter. If any variation through $t$ is nonzero, the trajectory through $t$ comes within $\varepsilon+\delta$ of $p$, by
locality of the ODE. Thus on the support of the spatial averaging kernel in this calculation
\[
  y=\operatorname{Im} g_t(z)\le C\min(\operatorname{Im} p,\sqrt\varepsilon).
\]
Indeed $\operatorname{Im}g_{t}(z)\le\operatorname{Im}z$, and the second bound follows by Beurling, stopping in a fixed larger disk,
using the zero boundary values of $\operatorname{Im}g_{t}$ and the same height bound on the outer circle.

Choose $1/2<\alpha<1$. The last minimum is at most $C\varepsilon^{(1-\alpha)/2}(\operatorname{Im}p)^{\alpha}$. Each absolute variation
above, including $L_{t}$, on the localization is bounded by a constant times the negative variation of one
of the bounded monotone functions $\arctan J_{s},\arctan g_{s}(\pm1)$, at $s=t$ or one of the earlier specified
times. For a function $D$ on this list the integrated expectation of $-D_{e_{p}}D$ weighted by $(\operatorname{Im}p)^{\alpha}$
over the relevant centers is uniformly bounded. In fact enlarge the weight to a smooth compact
cutoff times $(\operatorname{Im}p)^{\alpha}$, turned off below $3\varepsilon/2$ and equal to the stated weight on the relevant centers.
Its convolution with $\vartheta_{\delta}$ has bounded Dirichlet norm uniformly, since $2\alpha>1$. By monotonicity and
Fatou applied to positive shift quotients, the integral is bounded by the absolute expectation of $D$
times the Gaussian Cameron--Martin coordinate of this convolution. This follows by applying the
Cameron--Martin density for each $e_{p}$ first and then integrating. For the use below we only need
the difference quotients. If $\xi_{\varepsilon}$ is the enlarged weight, then at fixed $\varepsilon,\delta$
\[
  \lim_{b\downarrow0}\int\xi_\varepsilon(p)\mathbb E\left[\frac{D(h^0)-D(h^0+be_p)}{b}\right]dA(p)=-\mathbb E[DW(\xi_\varepsilon*\vartheta_\delta)].
\]
The integrands on the left are nonnegative. This identity bounds their integral uniformly in the
limit, by Cauchy--Schwarz. Integrating the pointwise derivative bound along a positive shift gives
differences of the bounded monotone functions in place of their absolute derivatives. All the
deterministic constants in the bounds above apply along the shift. This avoids any integrability
assumption on the deformation derivatives.

Let $A_{p}=\int k(t)BC_{t}\int V_{t}e_{p}dAdt$. Here $D_{e}q$ denotes the directional derivative in the field
argument. For example, if $q=Q(\langle h^{0},\phi_{i}\rangle:1\le i\le n)$ then $D_{e}q=\sum_{i}(\partial_{i}Q)\int e\phi_{i}dA$. Apply the
preceding upper bound to the positive directional increments of $A_{p}$ in the difference quotient of
$qA_{p}$. Taking expectations, integrating over $p$ and sending the shift to zero gives
\[
  \int\mathbb E[qA_p W(e_p)]\,dA(p)\le\int\mathbb E[A_p D_{e_p}q]\,dA(p)+O(\varepsilon^{(1-\alpha)/2}).
\]
Indeed use the shifted $q\ge0$ multiplying the increment of $A_{p}$, and the unshifted $A_{p}$ multiplying
the increment of $q$. For fixed $\varepsilon,\delta$ the Gaussian densities can be differentiated under the integral
since the directions have bounded norms on the compact range of centers. Let the approximation
radius tend to zero. The doubly convolved tests converge in all smooth test seminorms with
deterministic bounds at fixed $\varepsilon$ after localization. We obtain
\[
  \mathbb E\int kBC_t qW(V_t)\,dt\le\mathbb E\int kBC_t D_{V_t}q\,dt+o(1).
\]
Here $W(V_{t})$ is samplewise pairing with $h^{0}$ against $-\Delta V_{t}/(2\pi)$.

Conditional on the grid through $t$, $BC_{t},V_{t}$ are known. Conditional Gaussian integration by
parts replaces $W(V_{t})$ by the projected pairing in \eqref{eq:4.3} and adds the term with $D_{P_{t}V_{t}}q$, where $P_{t}$ is
Dirichlet projection on the unrevealed domain. The same height estimate gives $|V_{t}|\le C\sqrt{\varepsilon}$ on
the grid on the localization. Indeed the test vanishes to first order in chart height in the sense
$|\Phi_{t}(w)|\le C\operatorname{Im}w$. Within $6\varepsilon$ of the slit, Beurling gives $\operatorname{Im}g_{t}(z)\le C\sqrt{\varepsilon}$ just as above. Thus
$\Vert V_{t}-P_{t}V_{t}\Vert_{\infty}\le C\sqrt{\varepsilon}$ by harmonic extension, and the fixed cylinder derivatives give \eqref{eq:4.3}.

\subsubsection*{The chart pairing}
Remove $\beta_{\varepsilon}$ in \eqref{eq:4.3} using Lemma~\ref{thm:9}. The assumptions needed are $|u_{t}(z)|\le C\operatorname{Im}z$ and $\int_{0<\operatorname{Im}z<4\varepsilon}|\nabla u_{t}|^{2}dA=O(\varepsilon)$, the latter by conformal change of variables and the height
bound. Off the slit on a real block with clearance $M\varepsilon$, odd reflection of $\operatorname{Im}g_{t}\le\operatorname{Im}z$ gives $|g'_{t}|\le C$
and $|g''_{t}|\le C/(M\varepsilon)$ on the smaller block. These give the linear expansion at the axis used in that
lemma. The bank measure has bounded density in chart length on a fixed compact interval, hence
is dominated by a constant times harmonic measure from a sufficiently high pole in the chart,
whose physical height is at least as large.

Define in the finite chart
\[
  F_t^\varepsilon(w)=(\mathcal S_\varepsilon\widehat h_t^0+m)(f_t(w))-\chi\arg f_t'(w).
\]
The pairing after removing the cutoff equals
\begin{equation}\label{eq:4.4}
  \frac{1}{2\pi}\int_{\mathbb H}(-\Delta\Phi_t)(w)F_t^\varepsilon(w)\,dA(w)-\frac{1}{2\pi}\int_{\mathbb R}\psi(x)(U_t-x)d_t(x)\,dx+o(1),
\end{equation}
where $d_{t}(x)$ is $a\operatorname{sgn}(x-U_{t})$ on the banks and $\lambda\operatorname{sgn}(x-U_{t})$ on the old real line. Indeed transfer the
convolution by symmetry, using odd extension at the axis. The distributional negative Laplacian
of the zero extension of the test contributes the bulk Laplacian and minus the inward normal
derivative on each bank. In the chart the latter is $-\psi(x)(U_{t}-x)dx$ including the minus sign. At
fixed mesh one may equivalently apply Green's formula on the chart with the smoothed projected
field composed with $f_{t}$. The trace on the slit is the actual centered smoothed field by the grid
reveal, and on the axis it is zero.

Add the harmonic function $m\circ f_{t}-\chi\arg f'_{t}$ in both terms, which leaves the difference unchanged.
Its boundary values are taken in the lift fixed at infinity. The tangent identity \eqref{eq:bank-winding} gives
$d_{t}$ up to $m-m_{\varepsilon}$ on the slit. This error is $o(1)$ uniformly by harmonic measure comparison at
the root. The formulas at the two root images and tip follow by excision or the boundary charts,
with at most inverse square-root first derivative singularities for the composed smooth field. The
harmonic addition is bounded for each fixed smooth slit and contributes zero by Poisson extension.

The bulk terms are uniformly integrable and their contribution from $0<y<\eta$ tends to zero in
$L^{1}$ uniformly in the limit $\varepsilon\downarrow0$, then $\eta\downarrow0$. To see this, on the compact chart range with $0<y<1$
the inverse map has
\[
  \operatorname{dist}(f_t(w),\partial D_t)\ge c_T y^2,\qquad |\arg f_t'(w)|\le C_T(1+|\log y|).
\]
Indeed integration of the reverse equation gives $|f'_{t}|\ge y/\sqrt{y^2+4T}$, then use the quarter theorem.
The argument is bounded by the same integral of $2/|w_{s}-U_{t-s}|^{2}$ along the reverse characteristic,
equal to the logarithmic height increase. For $y\ge\varepsilon^{1/4}$ the projected field is harmonic on a disk of
radius $cy^{2}$ around the physical point, away from the grid. Its value is bounded by the supremum
of the corresponding radial averages on a fixed bounded region. The $L^{2}$ norm of this supremum
is $O(1+|\log y|)$ by conditional Jensen and the same bound for the original Gaussian field. For
$y<\varepsilon^{1/4}$ use instead $O(1+|\log\varepsilon|)$ for the projected convolution. For these Gaussian bounds at
radius $r$, cover by $O(r^{-2})$ boxes, use a rescaled Sobolev estimate and the Gaussian norm tail
on each box, then a union bound. The rescaled derivatives through order two have variances
$O(1+|\log r|)$ by the Green kernel, also for the odd convolution at the axis. These estimates prove
the assertion since $\Delta\Phi_{t}$ is uniformly bounded on the localization.

\subsection{Concentration of the driving measure}\label{sec:4.3}
Return to the joint representation, with $B,C_{t}$
now denoting the limiting factors. In \eqref{eq:4.4} the second term is at least $(a/2\pi)\int\psi(x)|U^{\varepsilon}_{t}-x|dx$.
Away from the axis the factors $F^{\varepsilon}_{t}$ in the first term converge locally uniformly for almost every
time to $F_{t}$. In fact
\[
  -\Delta\Phi_t=(U_t^\varepsilon-x)(-y\Delta\psi-2\partial_y\psi)+2y\partial_x\psi.
\]
The dependence on $U^{\varepsilon}_{t}$ is affine. Therefore under time integration it passes to the barycenter
$\bar{U}_{t}=\int v\nu_{t}(dv)$. Indeed the other coefficients converge strongly in time on compact chart subsets
by the surviving-collar convergence and the integrability bounds just proved, using truncation
if necessary. Weak convergence of the occupation measures against continuous tests also gives
convergence against bounded measurable functions of time times continuous functions of the
driver, by $L^{1}(dt)$ approximation on bounded driving ranges. The localization bounds every driver
occurring with nonzero weight. Removing the thin chart strip, and using Green's formula for
bounded harmonic $F_{t}$ by Poisson extension, gives
\[
  \mathbb E\int kBC_t q\int_{\mathbb R}\psi(x)\left((\bar U_t-x)F_t(x)+a\int|v-x|\,\nu_t(dv)\right)dx\,dt\le0.
\]
The factor $2\pi$ has been canceled.

Let $\mathcal{B}_{t}$ be generated by the past primitive and the past real image observations at rational times
strictly before $t$. At almost every deterministic $t$ the left derivative of $J$ gives $\bar{U}_{t}$ and the left limits
of the real images determine $C_{t}$, all almost surely. By time testing and a countable determining
family of $B,\psi,q$ we have the corresponding conditional inequalities at almost every deterministic
$t$. In detail use each cylinder $B$ only after its last time and then use measure approximation. The
class of smooth nonnegative cylinder tests used for $q$ generates the field sigma field, by choosing a
countable dense family of probes. Products with the past cylinders generate the joint sigma field.
All localized variables are integrable, so testing against such products suffices by the monotone
class theorem. First take $q=1$. By the common bound $|F_{t}|\le C$,
\[
  a\mathbb E\left[\int|v-x|\nu_t(dv)\,\middle|\,\mathcal B_t\right]\le C|\bar U_t-x|
\]
on $\{C_{t}>0\}$ for almost every $x$. The conditional statement can be taken using the regular
conditional distribution of $\nu_{t}$, so the two sides are continuous in $x$ there. In fact $\nu_{t}$ is supported
in $[-2R,2R]$ on this localization. For each nonnegative bounded continuous function vanishing
on that interval, its finite-scale occupation integral weighted by $C_{t}$ is zero. Pass to the limit by
strong convergence of the cutoffs in time and weak convergence of occupations. Take a countable
exhaustion of the complement. Taking $x=\bar{U}_{t}$ and exhausting integer $R$ proves concentration. In
particular the entire past of the driving measures through $t$ is known from $J$ up to null sets in
time. The chart $f_{t}$ is now $\mathcal{B}_{t}$-measurable.

\subsubsection*{The sign in the enlarged history}
Fix a time in the full measure set above and write
\[
  \ell(x)=\psi(x)(U_t-x),\qquad Y=\int\ell(x)F_t(x)\,dx,\qquad c=a\int|\ell(x)|\,dx.
\]

Allowing all $q$ gives $\mathbb{E}[Y+c|\mathcal{B}_{t},h]\le0$ on the localization, with bounded quantities there.
We need the sign of $Y+c$ itself. For $r>0$ test the transformed field $h\circ f_{t}-\chi\arg f'_{t}$ against
the integral with weight $\ell(x)dx$ of smooth radial probability probes centered at $x+ir$ of radius
$r/2$. The pairing $X_{r}$ is known given $\mathcal{B}_{t},h$. Given the enlarged history it is Gaussian of mean
$Y_{r}=\int\ell(x)F_{t}(x+ir)dx$ and variance $V_{r}$ known from $\mathcal{B}_{t}$. This follows by simple approximation of
the random smooth tests on surviving compact sets. We can estimate this variance directly. For
$y,v>0$,
\[
  \int_{\mathbb R}G(u+iy,iv)\,du=2\pi\min(y,v).
\]
Indeed the integral of $\tfrac12\log((u^{2}+b^{2})/(u^{2}+d^{2}))$ is $\pi(b-d)$ for $b\ge d\ge0$, by differentiation and
continuity. The horizontal marginal of the absolute test is bounded by $\Vert\ell\Vert_{\infty}$ and its total mass by
$\Vert\ell\Vert_{1}$. More explicitly integrate first over the horizontal center of one probe with its displacement
fixed. Both displaced heights are at most $3r/2$. Thus
\[
  V_r\le3\pi r\,\|\ell\|_\infty\|\ell\|_1.
\]
The two norms are bounded on $\{C_{t}>0\}$. Bounded Poisson convergence gives $Y_{r}\to Y$ in localized
$L^{2}$. Consequently $X_{r}\to Y$ there in $L^{2}$ as well. This proves that $Y$ is measurable with respect to
$(\mathcal{B}_{t},h)$ on the localization. The conditional inequality yields $Y+c\le0$ almost surely. Taking a
countable dense family of nonnegative $\psi$ and increasing $R$ proves Proposition~\ref{thm:10} in the enlarged
history.

\subsection{Continuity of the driver and the driving Brownian motion}\label{sec:4.4}

\subsubsection*{An estimate using only the two endpoints}
At two good deterministic times $s<t$, including zero
with its original data, put $b=t-s$. We claim
\begin{equation}\label{eq:4.5}
  \mathbb P\{|U_t-U_s|\ge x\mid\mathcal F_s\}\le2e^{-cx^2/b},\qquad x\ge C\sqrt b.
\end{equation}
Work in the chart at $s$ and choose $z=U_{s}+x/2+i\upsilon x$. Its preimage is known given $\mathcal{F}_{s}$. Write $w_{v}$
for the image of this point at time $s+v$. For $x\ge C\sqrt{b}$ with $C$ large in terms of $\upsilon$,
\[
  \operatorname{Im} w_v\ge\sqrt{\upsilon^2 x^2-4b}\ge\upsilon x/2,\qquad |w_v-z|\le4b/(\upsilon x),\qquad0\le v\le b.
\]
No control of intermediate driving values is required. At time $s$ the harmonic measure at $z$ of the
left interval is at most $2\upsilon/\pi$. On $\{U_{t}-U_{s}\ge x\}$ the final pole is at horizontal distance at least
$x/4$ to the left of $U_{t}$, so its harmonic measure of the right interval is at most $4\upsilon/\pi$. By \eqref{eq:4.1} the
corrected mean drops by at least $2a-C'\upsilon(a+B_{\ast})$. The derivative correction changes by at most
$8\chi b/(\upsilon x)^{2}$ by the map equation. Choose $\upsilon$ sufficiently small and then $C$ sufficiently large. The
physical mean drops by at least $a$.

Take a radial probability test centered at the physical pole with sufficiently small radius chosen
at $s$. Indeed the disk of radius $\upsilon x/4$ about $z$ in the chart survives to $t$ by the height bound. Take
the physical radius smaller than the distance to the boundary of its preimage. Differentiation gives
\[
  -\partial_v G_{D_v}(z_1,z_2)=K_v(z_1)K_v(z_2),\qquad K_v(z)=2\operatorname{Im}\frac{1}{g_v(z)-U_v}.
\]
This follows by differentiating the logarithms in the half-plane Green kernel. The occupation
equation already has velocity $2/(g_{v}-U_{v})$ almost everywhere. The difference of two Green kernels
on the test disk is smooth and harmonic in each variable. Radial averaging gives a variance loss at
most $16b/(\upsilon x)^{2}$. Equation \eqref{eq:3.1} bounds the right tail in \eqref{eq:4.5}, and reflection bounds the left one.

Integration of \eqref{eq:4.5} gives $\mathbb{E}|U_{t}-U_{s}|^{p}\le C_{p}|t-s|^{p/2}$ for every $p>0$. Kolmogorov's continuity
theorem on a countable dense set of good times gives a continuous version there. At every other
good deterministic time convergence along this dense set in probability gives the same value
almost surely. Fubini identifies the continuous version with the barycenter almost everywhere.
The occupation measures are thus supported on a continuous graph and the original drivers
converge in local $L^{1}(dt)$ in the representation. Indeed integrate $|v-U_{t}|$ against the approximating
occupation measures on the bounded ranges in the representation. The limiting integral is zero by
continuity of the modified driver. For the maximal estimate take dyadic subdivisions from $s$ and
use thresholds $c_{0}2^{-j/4}x$ for adjacent increments at level $j$, where $\sum_{j\ge0}c_{0}2^{-j/4}=1$. Approximate
finite subdivisions by good times and condition back at $s$. The sum of the bounds is at most
$\sum_{j\ge0}2^{j+1}\exp(-c'2^{j/2}x^{2}/b)$ for $x/\sqrt{b}$ large. Enlarging the constant for the other $x$ gives
\begin{equation}\label{eq:4.6}
  \mathbb P\{\sup_{0\le v\le b}|U_{s+v}-U_s|>x\mid\mathcal F_s\}\le Ce^{-cx^2/b}.
\end{equation}
Use decreasing good times and strict thresholds for additional times, and rounding from above for
bounded stops. Paths are locally $1/3$-H\"older almost surely.

\subsubsection*{The Brownian motion in the conditional means}
Put $H_{t}(z)=F_{t}(g_{t}(z))-\chi\arg g'_{t}(z)$ for $z\in D_{t}$.

For $z$ with $\operatorname{Im}z>2\sqrt{T}$ take a radial probability probe with sufficiently small support centered
at $z$. It survives through $T$ for every driver. Its conditional mean equals $H_{t}(z)$. Write
\[
  K_t(z)=2\operatorname{Im}\frac{1}{g_t(z)-U_t}.
\]
The loss of its conditional variance between times $a,b$ is $\int^{b}_{a}K_{t}(z)^{2}dt$, by differentiating the Green
kernel and using harmonic averaging of the difference in both variables. Polarization gives the
product formula at two points, allowing overlapping probes by the same smooth Green difference.
The conditional Gaussian exponential identity gives a martingale on the dense set and a fourth
moment bound $C_{z,T}|b-a|^{2}$ for its increments, by the deterministic upper bound on the variance
loss. This follows from conditioning the exponential twice and optimizing the Gaussian tail. Thus
the means extend continuously on a countable dense set of these high points. The square and
product martingales give the indicated brackets.

Bounded harmonic functions form a compact metrizable family for local uniform convergence
when there is a common bound. At a time approached through retained times, all subsequential
limits of $F_{t}$ agree by the high-point values on an open set and harmonic uniqueness. This supplies
a continuous version in this topology and hence in the boundary weak star topology. Do this for
integer $T$ simultaneously. The local conditional law at additional deterministic times follows by
decreasing retained times, on each strict survival event, using the reverse martingale theorem.
The signs extend to all times by weak star convergence against tests a positive distance from the
current driver. Here we use that bounded harmonic functions on $\mathbb{H}$ are Poisson extensions of
their $L^{\infty}$ boundary data. Local uniform convergence and weak star convergence of those data are
equivalent under a common bound, by compactness and uniqueness.

For any fixed $z$ and $d>0$ localize while $\operatorname{Im}g_{t}(z)\ge d$. Uniformly through $T$ when the image
height is at least $d/2$, a radial probe at $z$ of sufficiently small deterministic radius fits in the
domain, by the derivative equation and the quarter theorem. Partition $[0,T]$ into intervals of
length less than $d^{2}/8$. At a mesh start with height at least $d$, the entire next interval has height
at least $d/2$ by the height equation. Thus on this past event the same conditional martingale
identities hold throughout that interval. Stop on hitting $d$ and paste. This proves the localized
product and square identities, without using a Gaussian law after the probe is swallowed.

Fix $z_{\ast}$ with $\operatorname{Im}z_{\ast}>2\sqrt{T}$. Since $K_{t}(z_{\ast})$ never vanishes, we can read the common noise from
this single point. Put
\[
  M_t=\int_0^t K_v(z_*)^{-1}\,dH_v(z_*).
\]
This continuous local martingale has bracket $t$, hence is Brownian in the retained filtration. For
any other surviving probe, the product identities give $d[H(z),M]_{t}=K_{t}(z)dt$. The difference of
$H_{t}(z)-H_{0}(z)$ and the integral below has zero bracket. Thus
\begin{equation}\label{eq:4.7}
  dH_t(z)=K_t(z)\,dM_t\qquad (z\in D_t)
\end{equation}
up to the point's lifetime. The same calculation gives agreement for different choices of $z_{\ast}$ on
overlapping time intervals, so the construction is consistent as $T$ increases.

\subsection{Transport of boundary values and restarts}\label{sec:4.5}
We have proved continuity of $U$, but the
hull could still swallow real intervals. Define $G^{+}_{u,t}(x)$ for $x\ge U_{u}$ by uniform smooth driving
approximation of the real equation with initial point $x$ and right entrance at zero gap. For a
smooth driver positive gaps cannot hit zero by the bounded driver derivative on compact intervals,
and the limiting entrance follows by contraction. The right images are nondecreasing convex
contractions in $x$ since on survival
\[
  \partial_x G_{u,t}^+(x)=\exp\left(-\int_u^t\frac{2\,ds}{(G_{u,s}^+(x)-U_s)^2}\right)
\]
is nondecreasing. Ordered drivers with ordered starting points give ordered images by comparison.
Translating both by a constant translates the image. Sandwiching therefore bounds the change by
the larger of the driver $\sup$ distance and initial point distance. This gives the continuous extension,
flow property and joint continuity, using also the time bound $2\sqrt{t-u}+\operatorname{osc}_{[u,t]}U$ on increase by
comparison with the maximum driver. Define $V^{+}_{u,t}=G^{+}_{u,t}(U_{u})$ and use reflection on the left. By
Fatou
\[
  \int_u^t\frac{2\,ds}{V_{u,s}^+-U_s}\le V_{u,t}^+-U_u.
\]
Thus both gaps are positive at almost every later time. We do not require equality. A point
touching the driver coalesces with the entrance by order. Points mapped strictly beyond the
entrance survive with positive derivative. On their open ray
\[
  F_t(G_{u,t}^+(x))=F_u(x)\quad\text{almost everywhere}
\]
on the surviving ray. Here is the verification. On any compact interval of starting points for
which there is a strictly positive minimum gap up to $t$, the real equation extends analytically to a
complex collar. The map derivative is positive on the real interval and its lifted argument is zero.
The kernels in \eqref{eq:4.7} in the restarted chart extend by odd reflection and have bounded derivatives
on smaller collars after localization. Integrating the kernels, or applying the mean-value identity
and the It\^o isometry on a countable exhaustion of disks, gives increments extending continuously
with zero boundary values. Taking nontangential limits proves transport. To pass from countably
many endpoint times to all times, keep a smaller interval of strict survival. The maps there
converge with derivatives bounded away from zero. Change variables in the integral against a
smooth compactly supported test and apply weak star continuity at the two times. Exhaust the
interval. This gives a single event of probability one for all surviving intervals, including those
chosen later from the path.

\subsubsection*{Changing the starting time}
At a deterministic time $s$ and time scale $l>0$ put
\[
  \widetilde U_t=\frac{U_{s+lt}-U_s}{\sqrt l},\qquad F(w)=f_s(U_s+\sqrt l\,w),\qquad\widetilde h=h\circ F-\chi\arg F'.
\]
The transformed maps are obtained by inserting $F$ in $g_{s+lt}$, subtracting $U_{s}$ and dividing by $\sqrt{l}$.
The chain rule for the chosen logarithms shows that the corrected mean becomes $F_{s+lt}(U_{s}+\sqrt{l}\cdot)$.

We call the joint law of the transformed field, the continuous driver and the corrected conditional
means on a fixed time interval a restarted experiment. We also keep embeddings from the starting
history when needed. We allow a change of probability by a bounded nonnegative variable
measurable at the start and of expectation one. The bounds on these densities need not be
common. All the estimates in the new coordinates follow from conditional estimates given the
starting history, with the same constants. For instance the scaling in \eqref{eq:4.6} cancels because $x^{2}/b$
is unchanged. The driving paths are therefore tight by the moment criterion. For the harmonic
functions, the high point fourth moment bounds on increments are uniform, since each such probe
has height bounded below throughout the rescaled time interval. The initial values are bounded.
These facts give tightness in continuous time for a countable dense set of high points.

Restrict the drivers to a compact set in the uniform topology and the chart functions to the ball
of radius $B_{\ast}$ with the local uniform topology. The map which keeps the driver and the time and
records the physical means at the high points at that time is continuous and injective. Injectivity
follows by harmonic uniqueness on the connected surviving domain. Its inverse on the image
is uniformly continuous by compactness. Equicontinuity of the high point processes and of the
drivers therefore implies equicontinuity of the corrected functions in the metrizable weak star
topology.

Initial fields are tight in local negative Sobolev spaces by their Gaussian law with bounded
harmonic mean. Test against continuous past functions on surviving supports as in Section~\ref{sec:3.4}
to pass the Gaussian rule to limits, then reconstruct $M$ from high poles. The tails pass by open
thresholds and past testing. Approximate any bounded density in $L^{1}$ by continuous cylinder
densities before a subsequent extraction. Retained earlier normalized embeddings are allowed as
past variables by distortion compactness.

For all selection steps use only the unaugmented filtration generated by the continuous driver,
the corrected harmonic functions with their continuous weak star versions, and any retained
normalized embeddings from the starting past. The extra observations in Section~\ref{sec:3.4} can now be
dropped. The local Gaussian rule and the conditional bounds descend by conditioning, since all
quantities specifying the local Gaussian law are measurable in this smaller history. The Brownian
coordinate is measurable there by the stochastic integral at a fixed high point. Thus deterministic
cutoff observations at positive times are approximable by strictly earlier cylinder observations.
Use the usual augmentation separately for Brownian stopping. At limiting stages stopped versions
follow by rounding from above, using continuity and strict survival localization. The conditional
laws on future paths after stopping satisfy the same estimates by countable testing.

\section{Selecting the boundary heights}\label{sec:5}

We know the signs of the heights but not their magnitudes. We will pass to a local limit in
which each side has a constant height. The difficulty is that an interval visible from the tip now
may be swallowed later. We first control the motion of an interval at the maximal height. We
then show that either this height persists on a whole bank in a rescaled limit, or the times at
which it is approached are too sparse to account for a positive length of boundary. Once both
banks are constant, one interior probe recovers the driving noise. Comparing the drifts at two
probes determines the jump.

\subsection{Why a constant ray cannot recur}\label{sec:deficit}
In a limiting experiment of Section~\ref{sec:4.5} with $U_0=0$, call
$[u,u+h]$ a trial. It produces a deficit at tolerance $0<\eta<1$ if
\begin{equation}\label{eq:5.4}
  \max_{u\le t\le u+h}\int_{U_t+\eta\sqrt h}^{V_{u,t}^+}(B-F_t(v))\,dv\ge\eta\sqrt h ,
\end{equation}
where an empty interval contributes zero.

\begin{lemma}[Persistence of a deficit]\label{lem:deficit}
Assume $F_t\le B$, $F_0=B$ on the positive ray, and that for every sufficiently
small dyadic $h$ the conditional probability of \eqref{eq:5.4} at $u=h$ given
the history through $h$ is at least $\delta>0$. Almost surely for every $t>0$
every left neighborhood of $V^+_{0,t}$ has positive integral of $B-F_t$.
In particular the right ray from $U_t$ cannot again have height $B$.
\end{lemma}

\begin{proof}
We protect a deficit by moving it away from the driver. To estimate the probability
of a subsequent collision, also allow a restart with
\begin{equation}\label{eq:5.1}
 F_0=B\quad\text{on }(y_0,\infty),\qquad y_0\ge0.
\end{equation}
\par\smallskip
\noindent\textit{The marker at the end of the constant interval.}
For $y_{0}<x<x'$ put $w=g_{t}(x)$, $w'=g_{t}(x')$ and $X=w-U_{t}$, $X'=w'-U_{t}$. Until the first
collision of $x$, the boundary has height $B$ on an open ray containing both images, by transport.
Consider the difference of harmonic conjugates
\[
  D_t=\frac1\pi\int_{-\infty}^w(B-F_t(v))\left(\frac1{w-v}-\frac1{w'-v}\right)dv.
\]
The integrand is nonnegative. We claim that
\begin{equation}\label{eq:5.2}
  dD_t=2(X^{-1}-(X')^{-1})\,dM_t-2\chi(X^{-2}-(X')^{-2})\,dt.
\end{equation}
Indeed, take the holomorphic function with imaginary part $F_{t}$ given by the Cauchy integral
of $(F_{t}-B)/\pi$ with kernel $(v-z)^{-1}-v/(1+v^{2})$, plus $iB$. Its difference at $w,w'$ is $D_{t}$. After
composition with $g_{t}$ and subtraction of $\chi\log g'_{t}$, the complex differential at two interior points is
the difference of the kernels $2/(g_{t}-U_{t})$ times $dM_{t}$, by \eqref{eq:4.7} and uniqueness up to a real constant.
For clarity, the stochastic integral has a holomorphic version on each surviving disk. Localize on
a slightly larger disk with image height bounded below, integrate on its circle in $L^{2}$, then use
Cauchy's formula and stochastic Fubini. A countable exhaustion gives the identity throughout the
connected surviving domain. Before collision the same argument works across a collar of $x,x'$ by
reflection and positive clearance. Taking real parts and using $d\log g'_{t}(x)=-2X^{-2}dt$ proves \eqref{eq:5.2}.

For $0<X<X'$ we have $X^{-2}-(X')^{-2}\ge(X^{-1}-(X')^{-1})^{2}$. The drift in \eqref{eq:5.2} is at most $-\chi/2$
times the bracket rate. Thus, including after a restart,
\begin{equation}\label{eq:5.3}
  \mathbb P\left(\sup_t(D_t-D_0)\ge v\mid\mathcal F_0\right)\le e^{-\chi v}\qquad(v>0)
\end{equation}
by the exponential supermartingale inequality. For a restart use the two points in the current
chart, by the chain rule in Section~\ref{sec:4.5}. Localization and continuity on the constant ray allow
past-measurable choices of points.

Integrating just up to $U_{t}$ gives
\[
  \pi D_t\ge(B+a)\log(X'/X).
\]
Consequently every $x>y_{0}$ survives. Indeed on a bounded time interval and a bounded driving
range one can choose $x'$ so large that $X'$ stays above one. A collision of $x$ would contradict \eqref{eq:5.3}.
Exhaust integer bounds and use rational $x$ and order. By monotone convergence in the real
equation and contraction,
\[
  V_t=\lim_{x\downarrow y_0}g_t(x)=y_0+\int_0^t\frac{2\,ds}{Y_s},\qquad Y_t=V_t-U_t.
\]
The convergence is locally uniform, $F_{t}=B$ on $(V_{t},\infty)$, and restarting from $V_{s}$ gives the same
marker. For $y_{0}=0$ it is $V^{+}_{0,t}$.

We claim that for $y_0=0$ the gap is positive at all positive times and,
after any bounded stopping time $s$ with $Y_s=l>0$,
\begin{equation}\label{eq:marker}
 \mathbb P\{\inf_{t\ge s}Y_t\le r\mid\mathcal F_s\}\le C(r/l)^c,\qquad 0<r<l/4 ,
\end{equation}
up to the available horizon. It suffices by scaling to bound the chance of
reaching $r$ by $Cr^c$ on $[1,2]$ for $0\le y_0\le1$, also on $[0,2]$
for $y_0=1$. Indeed dyadic intervals give positivity, and after rescaling by
$l$ the successive thresholds on $[2^j,2^{j+1}]$ are $2^{-j/2}r/l$.

Put $R=2+\log(1/r)$. Outside an event of probability $Ce^{-cR^2}$,
$\sup_{[0,2]}|U|\le R$ by \eqref{eq:4.6}, so $V\le R+4$. Its integral equation
forces $Y$ to reach $(2R+8)^{-1}$ by time $1/2$ if initially smaller.
Restart at this first threshold crossing capped at $1/2$, or immediately
if already above it. In the centered chart take $x=y+r$, $x'=10(R+4)$,
where $y$ is the current gap. The signs \eqref{eq:4.1} give
\[
 \pi D_{\rm start}\le (B+B_\ast)\log(x'/x)+(B-a)\log(x/r)
 \le(B-a)\log(1/r)+O(1+\log R).
\]
If $Y$ reaches $r$, contraction gives $X\le2r$ and $X'\ge1$, so
$\pi D\ge(B+a)\log(1/(2r))$. Apply \eqref{eq:5.3} at the restart
without conditioning on the range event. The gain $2a>0$ gives the claim.

\par\smallskip
\noindent\textit{Protecting the deficit.}
Return to $y_0=0$. Let $E_t$ mean that $F_t=B$ on some left neighborhood
of $V_t$. These events agree simultaneously for all $t>0$. Indeed on $[s,t]$,
$s>0$, the positive minimum gap protects a sufficiently short interval
immediately left of $V_s$, which maps diffeomorphically to such an interval
at $t$. Apply transport. The common event $E$ is thus known at each $h>0$.

Suppose $\mathbb P(E)>0$. By \eqref{eq:4.6} and real comparison choose $K$
so that $\mathbb P(E,Y_h\le K\sqrt h)\ge\mathbb P(E)/2$ uniformly in $h$.
Increasing $K$ if needed, on these histories with conditional probability
at least $\delta/2$ a deficit occurs with $Y_v\le2K\sqrt h$ at its first
occurrence $v$. Here we used the conditional range bound over $[h,2h]$.
Weak star continuity makes $v$ a stopping time. The interval
$J=[U_v+\eta\sqrt h,V^+_{h,v}]$ lies within $2K\sqrt h$ to the left of $V_v$.

In the centered chart at $v$, in units of $\sqrt h$, there is a uniform
positive chance of hitting $-L$ before $\eta/2$ by a time $d<1$, for each
fixed $L>1$. To see this, tilt $M$ by drift $-N$ until $d$. Up to exit the
mean at $z$ has martingale coefficient $K_t(z)=2\operatorname{Im}(1/(g_t(z)-U_t))$
and nonnegative drift $-NK_t(z)$. At $z=\eta/4+i\upsilon\eta$ the initial
mean is at least $a/2$ and at a right exit it is at most $-a/2$ by
\eqref{eq:4.1} and the Poisson formula. Choose $\upsilon$ small and then
$d\ll(\upsilon\eta)^2$, since the image moves by at most $4d/(\upsilon\eta)$
and $|\log g_t'|\le8d/(\upsilon\eta)^2$. The bracket is at most
$16d/(\upsilon\eta)^2$, so the tilted right-exit probability is below $1/4$.
At $i(10L+10)$ the mean and bracket stay bounded while $-K_t$ is bounded
below by a positive constant until exit. Taking $N$ large makes the tilted
probability of no exit below $1/4$. Cauchy--Schwarz gives original conditional
probability at least $e^{-N^2d}/4$.

During this move $J$ survives, and at exit the marker gap is at least
$L\sqrt h$. Choose $L$ so large that \eqref{eq:marker} keeps the gap above
$4K\sqrt h$ thereafter with probability at least $1/2$. By contraction and
transport, at any fixed terminal time $b>3h$ this gives
\[
 \mathbb P\Big(E_b,\ \int_{V_b-2K\sqrt h}^{V_b}(B-F_b)>0\Big)\ge c\mathbb P(E).
\]
Yet the indicator tends to zero by the definition of $E_b$. This contradiction
proves the lemma.
\end{proof}

\subsection{Selecting a constant bank}\label{sec:bank}
In any experiment through time $T_{\ast}$ let $B$ be the essential
supremum of $F_{t}$ on the new right bank $(U_{t},V^{+}_{0,t})$ over samples, positions and times $0<t<T_{\ast}$.
The bound holds at all times by weak star continuity and continuity of the endpoints. The bank
is nonempty for almost every time by the gap integral. The older heights may exceed $B$.

\begin{lemma}\label{lem:bank}
There are deterministic windows of length tending to zero and normalized bounded
densities measurable at their starts for which a rescaled limiting unit experiment has $F_{t}=B$ on
the whole new right bank at every time. Reflection gives the corresponding assertion on the left. A
constant opposite bank stays constant.
\end{lemma}

\begin{proof}
If arbitrarily short deterministic trials can have conditional probability of \eqref{eq:5.4} arbitrarily
small on a set of positive probability for each $\eta>0$, condition on those starting events and let
$\eta\downarrow0$. Off \eqref{eq:5.4} the integrated deficit on the entire rescaled new bank is at most $(1+2B_{\ast})\eta$
throughout the unit interval. This passes to a limit by Section~\ref{sec:4.5}, since interval tests with
bounded endpoints form a compact subset of $L^{1}$. New banks are nested under restarts by the real
flow property, also proving the last assertion of the lemma.

Suppose instead that for some $\eta,\delta,h_{0}>0$ every deterministic trial of length at most $h_{0}$ has
conditional probability at least $\delta$ of producing a deficit. We show that the times at which $F_{t}$ looks
nearly constant to the right of $U_{t}$ are too sparse.

\par\smallskip
\noindent\textit{A return estimate.}
For $l>0$ call $t$ a hit at scale $l$ if
\begin{equation}\label{eq:5.5}
  V_{0,t}^+-U_t\ge D\sqrt l,\qquad \int_{U_t}^{U_t+D\sqrt l}(B-F_t)\,dx\le\nu\sqrt l.
\end{equation}
Fix $L=8$ and let $S_{l}$ be the set of hits in \eqref{eq:5.5}. We claim that there exist $D,\nu,l_{\ast}>0$ such that for
every deterministic $0<l<l_{\ast}$ and every bounded stopping time $u$, on $\{u\in S_{l},u+(L+1)l\le T_{\ast}\}$,
\[
  \mathbb P\big(S_l\cap[u+l,u+Ll]\ne\varnothing\mid\mathcal F_u\big)\le1/4.
\]
The extra time $l$ lets us replace $u$ by a deterministic start without shortening the rescaled
observation interval.

Otherwise take $D\to\infty$, $\nu\downarrow0$ and $l\downarrow0$ along counterexamples. For each, let $A\in\mathcal{F}_{u}$ be a
set of positive probability on which the hypotheses hold and the conditional bound fails. The
probability of $A$ and a return is greater than $\mathbb{P}(A)/4$. Round $u$ strictly upwards to the next point
$v$ of a deterministic grid of mesh less than $l/2$. At $u$ the hit conditions with $D/2,2\nu$ hold strictly
on $A$, since the deficit is nonnegative on the new bank. By continuity choose the mesh so that
failure of these relaxed conditions at $v$ on $A$ costs less than $\mathbb{P}(A)/16$.

On $A\cap\{v=t\}$ we have $t+Ll\le T_{\ast}$ and $[u+l,u+Ll]\subset[t+l/2,t+Ll]$. Since $u<t$ on this
grid atom, $A\cap\{v=t\}$ belongs to the unaugmented history through $t$ up to completion, even if $u$
uses the usual augmentation. Intersect with the relaxed conditions at $t$ and split over the grid
values. For some deterministic $t$ the resulting starting event has positive probability and, given
only this event, the probability of a return in $[t+l/2,t+Ll]$ with the original $D,\nu$ is at least $1/8$.

Condition on this starting event and restart at $t$ in units of $\sqrt{l}$. Take a limit through time $L$ by
Section~\ref{sec:4.5}. The initial right ray has height $B$ by the relaxed conditions. The old right marker
starts at distance at least $D/2$ and moves only to the right, while the rescaled drivers are tight.
Thus in the limit $F_{s}\le B$ on the whole right ray at every time $s$.

With probability at least $1/8$ the whole right ray again has height $B$ at some time in $[1/2,L]$.
Indeed, for each fixed integer $R>0$, a return implies, once $D\ge R$, that in rescaled coordinates
\[
  \min_{1/2\le s\le L}\int_{U_s}^{U_s+R}(B-F_s(x))\,dx\le\nu.
\]
The minimum is continuous under uniform convergence of the drivers and uniform weak star
convergence of the means. Apply the closed set inequality first with a fixed upper bound $\epsilon>0$ in
place of $\nu$, then let $\epsilon\downarrow0$. By nonnegativity the limiting minimum is zero with probability at least
$1/8$. These events decrease with $R$ by nonnegativity. On their intersection the compact sets of
minimizing times are nested, giving a common return time.

The conditional lower bound $\delta$ for \eqref{eq:5.4} passes to the limit at each fixed dyadic trial $[h,2h]$ with
$2h<L$. Its original start $t+lh$ is deterministic, its length $lh$ tends to zero and the conditioning
density is known by its start. The deficit event is closed by continuity of real images and uniform
weak star convergence. Multiply its indicator by a bounded continuous nonnegative function of
the history through $h$ and apply the closed set inequality, then approximate measurable tests.
Lemma~\ref{lem:deficit} contradicts the return. This proves the claim.

\par\smallskip
\noindent\textit{Covering the hit times.}
With $D,\nu,l_{\ast}$ now fixed, choose a deterministic $0<T<T_{\ast}$ such that
with positive probability a positive length set of Lebesgue points $x$ of the terminal new bank
satisfies $B-F_{T}(x)<\nu/(2D)$. Such a $T$ exists by the definition of $B$, Fubini and Lebesgue
differentiation. Put $l_{n}=L^{-n}$. We will show that almost surely the times in $[0,T]$ belonging to
$S_{l_{n}}$ for all sufficiently large $n$ have zero image length under the map
\[
  x(s)=V_{s,T}^+,\qquad x(T)=U_T.
\]
Indeed $x$ is nonincreasing and $1/3$-H\"older, since for $s<t$,
\[
  0\le x(s)-x(t)\le V_{s,t}^+-U_t\le2\sqrt{t-s}+\operatorname{osc}_{[s,t]}U.
\]

Start at any level $n_{0}$ with $l_{n_{0}}<l_{\ast}$ and $(L+1)l_{n_{0}}\le T_{\ast}-T$. Cover $[0,T]$ by finitely many
deterministic intervals of length at most $l_{n_{0}-1}$. At level $n\ge n_{0}$, in each parent $[\sigma,b]$ of length at
most $Ll_{n}$, take the first hit $\tau_{1}$ at scale $l_{n}$ in that parent. Recursively take the first such hit $\tau_{j+1}$ in
$[\tau_{j}+l_{n},b]$, with missing times set to infinity. The children $[\tau_{j},(\tau_{j}+l_{n})\wedge b]$ for finite $\tau_{j}$ cover all
hits in the parent. Their left endpoints are stopping times since the conditions in \eqref{eq:5.5} are closed
and the observables are continuous and adapted. Each right endpoint is known at its start.

Apply the estimate at $\tau_{j}\wedge T$ on $\{\tau_{j}<\infty\}$. Another child requires a return within $[\tau_{j}+l_{n},\tau_{j}+Ll_{n}]$.
The return estimate and the tower property give
\[
  \mathbb P(\tau_j<\infty\mid\mathcal F_\sigma)\le4^{-(j-1)}.
\]
Thus a parent has at most $4/3$ children in conditional expectation. Label parents by their
ancestry, so existence of each parent is known at its start. Summing over labels and iterating gives
$\mathbb{E}N_{n}\le C(4/3)^{n}$ for the number $N_{n}$ of children at level $n$. Since $(4/3)L^{-1/3}<1$, almost surely
$\sum_{n}N_{n}l^{1/3}_{n}<\infty$. Multiplication by the pathwise H\"older constant of $x$ shows that the total image
length tends to zero. Take the countable union over initial levels $n_{0}$.

\par\smallskip
\noindent\textit{Returning to boundary length.}
The continuous map $x(s)$ covers that bank. Discard the countably
many values of its flat intervals. For each remaining $x=x(s)$ every point strictly to the right
of $U_{s}$ survives through $T$. Indeed a collision would collapse an interval to $x(s)$ by order, giving
$x(v)=x(s)$ for all $v<s$ sufficiently close to $s$. Also $V^{+}_{0,s}-U_{s}\ge x(0)-x(s)>0$ by contraction.

All sufficiently short rightward averages of $B-F_{T}$ at $x$ are at most $\nu/D$. The same holds at $U_{s}$
for $B-F_{s}$. Indeed $G^{+}_{s,T}$ contracts lengths and its inverse has decreasing derivative by convexity.
By transport the earlier average is a weighted terminal average with this decreasing weight. Its
bound follows by integrating over the superlevel sets of the weight, which are initial intervals.
The change of variables holds first away from $U_{s}$ and then up to the endpoint by continuity and
monotone convergence. Thus $s$ satisfies \eqref{eq:5.5} for every sufficiently small $l_{n}$. This contradicts the
zero image length just proved.
\end{proof}

\subsection{Reading the jump from the conditional mean}\label{sec:jump}
Apply Lemma~\ref{lem:bank} first on the right and
then on the left. Write $B,-C$ for the two constant new heights and set
\[
  c=(B-C)/2,\qquad\ell_*=(B+C)/(2\pi)>0.
\]
Choose a deterministic $s\in(0,1)$ at which both entrance gaps are positive almost surely. Almost
every $s$ works by the gap integrals and Fubini. Restart at $s$ on spatial scale $\delta$ and time scale $\delta^{2}$.
Take a limit on compact time intervals as $\delta\downarrow0$ by Section~\ref{sec:4.5}, retaining the normalized past
embeddings. On every fixed horizon the two old endpoints recede to opposite infinities in the
new chart, since they are continuous and strictly separated from $U_{s}$ at $s$. Thus on every bounded
boundary interval the two constant banks exhaust the two sides of the rescaled driver. In the
limiting experiment the Poisson formula gives
\begin{equation}\label{eq:5.6}
  H_t(z)=c+\pi\ell_*-2\ell_*\arg(g_t(z)-U_t)-\chi\arg g_t'(z).
\end{equation}

Fix $T$ and take one $z$ with $\operatorname{Im}z>2\sqrt{T}$. Write $Z_{t}=g_{t}(z)-U_{t}$. By \eqref{eq:4.7} the left side of \eqref{eq:5.6} is
a continuous martingale, and $g_{t}(z),\log g'_{t}(z)$ have finite variation. Consequently $\varpi_{t}=\arg Z_{t}$ is a
semimartingale. So is
\[
  U_t=\operatorname{Re}g_t(z)-\operatorname{Im}g_t(z)\cot\varpi_t.
\]
Comparing the local martingale parts in \eqref{eq:5.6} and \eqref{eq:4.7} gives $dU_{t}=\ell^{-1}_{\ast}dM_{t}+dA_{t}$ for a continuous
finite variation process $A$, since $\operatorname{Im}Z^{-1}_{t}\ne0$. Now
\[
  d\log Z_t=-Z_t^{-1}dU_t+(2-1/(2\ell_*^2))Z_t^{-2}dt,\qquad d\log g_t'(z)=-2Z_t^{-2}dt.
\]
The finite variation terms must cancel, so
\[
  2\ell_*\,dA_t+2(1/\ell_*+2\chi-4\ell_*)\operatorname{Re}(Z_t^{-1})\,dt=0.
\]
The process $A=U-M/\ell_{\ast}$ is the same for every probe. Apply the last identity at $z=iy$ and
$z=1+iy$ with $y>2\sqrt{T}$. The two factors $\operatorname{Re}(Z^{-1}_{t})$ differ at time zero and hence on a nonempty
interval. Subtracting gives
\[
  1/\ell_*+2\chi-4\ell_*=0.
\]
The unique positive root is $1/\gamma$, and then $A=0$ throughout.

Hence $U=\gamma M$ and the two heights are $c-\lambda,c+\lambda$. The driver is independent of the retained
past, since $M$ is Brownian in the filtration containing that past at time zero. Its trace is simple by
\cite{RS}. Subtracting $c$ gives the ordinary conditional mean $m(g_t-U_t)-\chi\arg g_t^{\prime}$. At time zero the field after
subtraction of $c$ has the ordinary GFF law with mean $m$, conditionally
on the retained past. At each fixed time, the Gaussian law off the slit
depends only on the prefix, so it still holds on conditioning just on the
prefix and that past. Lemma~\ref{lem:cut} extends this conditional law to
all tests. Applying this at each integer horizon identifies the joint law
of the shifted field and the chord, conditionally on the retained past,
with the canonical coupling of \cite{MS}.

\addtocontents{toc}{\protect\newpage}
\section{Determining the additive constant by crossings}\label{sec:6}

The driver in the selected limit cannot detect a constant added to the field. The tangent of the
smooth trajectory can. To prove $c=0$ we first construct a signed crossing of two canonical lines
whose fields differ by a prescribed constant on a disk. We then realize the selected limits using
two reflected smooth trajectories. Matching their fields in physical coordinates lets us compare
the sign of the limiting crossing with the real tangent lifts at first contact.

\subsection{A crossing test in two conformal charts}\label{sec:6.1}
In the convention of \cite{MS} an angle-$\alpha_0$ line in $h$
is the zero-angle line in $h+\chi\alpha_0$. For the comparison we must specify the real lifts of the angles.

Let $B$ be a disk and let $\psi_{j}:B\to\mathbb{H}$ be conformal embeddings, $j=1,2$. Fix continuous
arguments of $\psi'_{j}$. Let $(h_{j},\xi_{j})$ have the ordinary imaginary geometry coupling in $\mathbb{H}$ from 0 to $\infty$,
with heights $-\lambda,\lambda$. Use the coordinates
\[
  H_j=h_j\circ\psi_j-\chi\arg\psi_j',\qquad\zeta_j=\psi_j^{-1}\circ\xi_j
\]
where the second expression refers only to portions of the trace lying in the chart.

For an open disk $B_{0}\Subset B$, a signed crossing of sign $e=\pm1$ means that there are compact
parameter intervals $I_{1},I_{2}$, each of positive length, whose two subarcs lie in $B_{0}$, for which the map
\[
  (s,t)\longmapsto\zeta_1(s)-\zeta_2(t)
\]
avoids zero on the boundary of $I_{1}\times I_{2}$ and has Brouwer degree $e$ there at zero. Intervals with
rational endpoints suffice, by the positive distances in this definition and continuity. This is an
open event for locally uniform convergence of the arcs and of their charts on the relevant compact
sets. The sign of a transverse intersection of differentiable arcs is $\operatorname{sgn}\det(\dot{\zeta}_{2},\dot{\zeta}_{1})$, as follows by
taking the two columns of the derivative. In particular a degree of the opposite sign is impossible
if all intersections are transverse with the same sign.

We need only $B$ centered at zero, $\psi_{j}(0)=i$, $\psi'_{j}(0)=1$, and derivative arguments zero at zero.
Write $f_{j}=\psi^{-1}_{j}$ near $i$. Choose smooth orientation-preserving diffeomorphisms $D_{j}$ of the closed
upper half-plane onto itself with
\[
  D_j(w)=i+f_j(w)\text{ near }i,\qquad D_2(0)<D_1(0).
\]
They may be taken equal to the identity near infinity and to horizontal translations near zero,
with derivatives within $1/4$ in operator norm of the identity. Indeed, multiply $i+f_{j}(w)-w$ by
a smooth cutoff in the disk of radius $2r$ about $i$ equal to one in the disk of radius $r$. The size
is $O(r^{2})$ and the derivative is $O(r)$. Add opposite small horizontal translations cut off near the
root. The resulting perturbations of the identity are invertible by contraction on the plane, and
preserve the real axis and the upper half-plane. These choices are continuous for nearby charts.
In the normalized compact family used below, $r$ and the translations may be chosen uniformly by
distortion. Lift the action on tangent directions by taking the angular displacement in $(-\pi/2,\pi/2)$.
Near $i$ this gives the conformal derivative argument zero at $i$. Away from this patch, $D_{j}$ serves
only to place two arcs in a common half-plane. We use conformal covariance of fields only within
the patch.

\begin{lemma}\label{lem:two-charts}
Let $0<\alpha<\pi\chi$. Choose a sufficiently small disk $B_{0}$ centered at zero within the
common conformal chart. Match $H_{1}=H_{2}+\alpha$ there, sampling the common restriction with
any law equivalent to both restriction laws and completing the two canonical pairs independently
given that restriction. With positive probability there are finite prefixes of $D_{j}(\xi_{j})$ with a degree
$+1$ crossing inside $i+B_{0}$, and every mutual contact of those prefixes lies in $i+B_{0}$ with positive
clearance from its boundary. The prefixes and witnessing intervals can be taken at rational times.
\end{lemma}

\begin{proof}
We recall the local use of the imaginary geometry coupling. A stopped canonical line up to
exit from an observation region containing a neighborhood of its starting prime end is determined
by the restricted field with its prescribed angle and lift. Indeed, for a smaller region with a
collar along the artificial edges, the stopped line is a local set avoiding the open exterior of the
observation region. Locality makes it conditionally independent of the residual exterior GFF given
the exterior harmonic projection. For a deterministic smooth observation region $O$ in the domain
$D$, the orthogonal complement of the span of $G_{D}\phi$, $\phi\in C^{\infty}_{c}(O)$, is $\dot{H}^{1}_{0}(D\setminus\overline O)$ with zero extension.
This follows from the trace theorem as for the grid. Thus the projection is determined by the
restriction. Field determination then makes the stopped line measurable from this restriction.
Exhaust by smaller regions.

Local absolute continuity transfers the joint law with these stopped lines by the same field
density when the initial data and lifts agree. We use \cite[Theorems 1.1 and 1.2, Proposition 3.4, Lemma 3.6 and the different-domain argument after Proposition 3.8]{MS}. When the common
boundary includes the two sides of a slit near a tip, use the slit chart first, where the comparison
is along an ordinary real interval.

For two domains which are not nested, take a simply connected intermediate patch in the
common conformal region, with a collar about the artificial edges of the smaller observation region.
The patch contains a shared real boundary interval at the root. Compare the stopped line in the
first domain with the line in this patch by the nested-domain argument of \cite[pp. 70--72]{MS}. Compare
the conformal image of the patch with the second domain in the same way. The derivative lifts
agree at the start. The two comparisons identify the stopped maps under the same change of
restriction law.

\par\smallskip
\noindent\textit{Arranging the tips.}
Take $B_{0}\Subset B_{1}$ concentric small disks so that $D^{-1}_{j}(i+z)=\psi_{j}(z)$ on a collar
of $\overline{B_{1}}$ as well as on the disk. Start independent canonical lines. In the common half-plane draw
disjoint smooth guide arcs from $D_{2}(0)<D_{1}(0)$ into separated lower caps of $i+B_{1}$, avoiding
$i+\overline{B_{0}}$. Stop the images of the two lines at the first entries into small closed target disks in those
caps, requiring the stopped paths to lie in disjoint narrow tubes around the guides. This has
positive probability by applying \cite[Theorem 1.1]{TranYuan} to the guides pulled back by $D^{-1}_{j}$, drawing
them through the target disks.

Choose the tubes so the portions in $i+\overline{B_{1}}$ stay in the respective caps with all possible earlier
returns to the circle confined to a thin outer band. To ensure this last condition use a uniform
parametrized approximation to a guide with one transversal entrance, followed by a terminal
part a positive distance from the outer circle. The event required of the stopped paths only uses
information up to their stops. Then both tips are accessible from $i+B_{0}$ in the component of the
cut disk containing $i+B_{0}$. Indeed every excursion returning to the circle lies in a thin outer cap
away from the terminal disk, and the last slit ending in the interior does not separate the center
from its tip. Condition on the two initial segments.

Let $G$ be the hydrodynamic map removing both transformed initial segments from the common
half-plane. Their tips correspond to $x_{2}<x_{1}$ on the real line by the boundary order of disjoint
slits rooted in that order. Write $g_{j}-U_{j}$ for the centered maps of the individual initial segments
in their original half-planes. Define on $\mathbb{H}$
\[
  A_j=(g_j-U_j)\circ D_j^{-1}\circ G^{-1}.
\]
Each is a smooth orientation-preserving embedding into $\mathbb{H}$. On the $G$-image of the indicated disk
component it is conformal. At $x_{j}$ it extends conformally across a real interval by reflection in the
slit charts, with $A_{j}(x_{j})=0$, $A'_{j}(x_{j})>0$. Here the domains coincide locally after the conformal
change $D^{-1}_{j}$ and the boundary correspondence identifies both sides of the last slit near the tip.

\par\smallskip
\noindent\textit{The integer of the lift.}
Use the derivative action obtained by composing the hydrodynamic lifts
and the small angular displacement of $D^{-1}_{j}$. Its action on an upward vector approaches angle
$\pi/2$ at infinity. We claim that on the conformal neighborhood of $x_{j}$ the corresponding derivative
argument tends to zero as a real number. For $t>0$ and $0<u\le1$ take the direction of
\[
  A_j(x_j+it)-A_j(x_j+i(1-u)t).
\]
At $u=0$ take the direction of the derivative acting on $i$. This is a continuous family on the strip by
injectivity in the interior and the real value at $x_{j}$. Uniformly in $u$ the directions tend to $i$ as $t\to\infty$.
For $u\le1/2$ use the derivative expansion at infinity. For $u>1/2$ use $A_{j}(x_{j}+iv)=x_{j}+iv+O(1)$
on the entire ray, by continuity at its endpoint and normalization at infinity. As $t\downarrow0$ the directions
also tend uniformly to $i$ by the positive derivative at $x_{j}$. Lift the family from infinity. At $u=1$
the angle always belongs to $(0,\pi)$, so at the bottom edge its limit is $\pi/2$. Uniform convergence
and connectedness in $u$ force the same lift at $u=0$. This latter lift agrees by continuity from
infinity with the composed derivative action. This proves the claim.

Consequently the two individual conditional fields in $G$ coordinates on this component are
ordinary fresh canonical fields pulled back by $A_{j}$ with the derivative correction using the branch
zero at $x_{j}$. Explicitly the corresponding field is
\[
  H_j\circ(G^{-1}-i)-\chi\arg(G^{-1})'.
\]
This follows from the chain rule for the lifts just verified and the conditional field rule for each
initial slit. In particular there is no relative integer shift. All maps near the tips can be interpreted
in prime ends. The normalized maps are measurable functions of the slits by kernel approximation.

\par\smallskip
\noindent\textit{A reference pair.}
Use a GFF $h_{\ast}$ in $\mathbb{H}$ with piecewise constant boundary data equal to $-\lambda-\chi\theta_{j}$ on
a small interval immediately to the left of $x_{j}$ and $\lambda-\chi\theta_{j}$ on one immediately to its right. Take
$\theta_{1}=\alpha/\chi$, $\theta_{2}=0$ and use disjoint intervals. Complete the boundary data piecewise constantly.
Write $L_{j}$ for its two angle-$\theta_{j}$ lines, stopped if necessary before encountering any other parts of
the real boundary. We show that they have positive probability to cross in $G(i+B_{0})$ before such
stopping, keeping to neighborhoods of the two roots and interior corridors in the $G$-image of the
disk component. Apart from their roots, both continuations will stay inside this open image until
the witnesses are complete.

First draw $L_{1}$ into a small disk inside $G(i+B_{0})$ and through it to its far side, then stop. Require
it to stay in a thin tube around a simple guide arc from $x_{1}$, avoiding the real boundary away
from its start. This has positive probability by ordinary SLE support and the local comparison at
$x_{1}$. In particular we may choose a relatively open subarc of its left bank strictly inside $G(i+B_{0})$
away from its endpoints. Conditional on this first segment, map its complement in $\mathbb{H}$ by the
hydrodynamic map. The image of $x_{2}$ is a point $x'_{2}$ to the left of that bank. In this chart the
boundary data for the second line, including its angle, are $-\lambda,\lambda$ at $x'_{2}$ and
\[
  -\lambda-(\theta_1-\theta_2)\chi
\]
on the selected bank interval. These are the usual conditional boundary values from \cite[Theorem 1.1 and Remark 7.13]{MS}. The second line can be explored with these data up to its first encounter
with the first segment. In particular, all assertions strictly before that encounter can first be made
with positive clearance from the first segment.

For the conditional assertion use a countable collection of deterministic smooth neighborhoods
of the second root, with collars avoiding all other real marks. The local determination statement
holds simultaneously for the second line stopped in each such neighborhood. Disintegrate over the
first stopped line, retaining neighborhoods whose closures and collars avoid that slit. On each of
them the conditional field law is equivalent to the original restriction law since the starting data
agree. The patch comparison identifies the same stopped function of the field with the one in the
slit domain. Exhaust the second line up to contact. This proves the conditional assertion for the
random first segment.

We justify that a hit of the selected interval has positive probability, since the crossing rule by
itself is conditional upon meeting. Put $\beta=\theta_{1}-\theta_{2}\in(0,\pi)$. Draw a thin Jordan corridor in this
last half-plane from $x'_{2}$ to the selected real interval on its right, staying in the mapped observation
region. Cutting the first simple segment up to its interior tip leaves that region connected with
the selected side accessible. The corridor agrees with the half-plane along a short interval about
the start and along a subinterval of the selected bank. Choose its intervening interior portion
to avoid other boundary marks. Let a conformal map from $\mathbb{H}$ onto the corridor take 0 to $x'_{2}$
and $1,\infty$ to two points in the latter boundary interval, with $[1,\infty]$ mapped strictly inside the
selected bank. The derivative argument can be taken zero both near 0 and on $(1,\infty)$. Indeed the
intervening boundary runs from the left contact to the right contact by a simple arc above the
real axis, tangent to the positive real direction at both ends. Its net turning is zero by closing
along the real segment and using the turning theorem. One may take the artificial edges smooth,
with smooth tangencies.

In the source half-plane use the ordinary heights $-\lambda,\lambda$ at 0 and replace the right height on
$(1,\infty)$ by $-\lambda-\beta\chi$. The force weight at 1 is
\[
  \rho=-2-\beta\chi/\lambda\in(\kappa/2-4,-2).
\]
The resulting line reaches $(1,\infty)$ at finite time, with its first positive-time boundary contact strictly
in that interval. Indeed the gap divided by $\gamma$ up to collision is a Bessel process of dimension
$1+2(\rho+2)/\kappa<2$. Continuity and the location of the contact are the boundary-hitting statement
in \cite[Lemma 4.3 and the proof of Lemma 7.21]{MS}, with zero additional weight at an intervening force
point at $1/2$. In that proof the first weight 0 satisfies $0\ge\kappa/2-2$, and the sum of the two weights
is $\rho$. Transport this path to the corridor. It stays a positive distance from the artificial edges and
reaches the target away from its endpoints, on a subevent of positive probability with deterministic
clearances, by countable exhaustion. On a slightly smaller observation region including the start
and the target portion, the conditional field of the second line and this transported reference
field have equivalent laws. The boundary data agree along both real portions, and all artificial
edges have positive clearance. Apply the local comparison there, stopping first before approaching
the target at distance $1/n$ and then using the same restricted-field density for all $n$. Continuity
gives the asserted hit in the selected portion. In the unslit domain the hit is interior, so the lines
continue there. By \cite[Proposition 7.12]{MS} they cross upon meeting, with line 1 passing from right
to left relative to line 2. The ordering is the one for $x_{2}<x_{1}$ and $\theta_{2}<\theta_{1}<\theta_{2}+\pi$.

This gives degree $+1$ on an interior parameter rectangle. To see this, straighten a short subarc of
line 2 about the crossing by an orientation-preserving topological chart with that subarc directed
upward. Choose a segment of line 1 entering from the right and exiting to the left inside the chart,
with the endpoints of the straightened subarc outside this segment. The local intersection number
is $+1$, by homotopy in the chart, whether or not there are further touching points. Equivalently
this is the degree of the difference map above. The crossing and its witnessing arcs can be taken
inside $G(i+B_{0})$. Orientation is preserved by $G^{-1}$.

\par\smallskip
\noindent\textit{Transfer to the canonical laws.}
The only mutual contacts up to the chosen witnesses may be
required to lie in a relatively compact open subset of $G(i+B_{0})$. Indeed the first line was stopped
past the chosen bank interval. The second hits the selected portion on its first encounter with that
stopped segment. A sufficiently short further continuation of the second stays near the hit, while
the first witnessing interval can be taken around the hit on the already drawn first arc. All earlier
transformed initial segments were disjoint. Both additional lines stay off those initial segments
through the witnesses since they stay above the real axis in $G$ coordinates after their starts. The
witnessing prefixes may be cut at rational times by continuity and the strict clearances.

On this event localize to two observation neighborhoods in the $G$-image of the disk component
containing $G(i+\overline{B_{0}})$ and the respective paths through their witnesses. Each has clearance from all
boundary portions other than a small interval about its own start, by compactness after adjoining
a neighborhood of that starting prime end. Use a countable exhaustion within the open image for
portions away from the starting intervals. On the two neighborhoods take the respective fields
$h_{\ast}+\chi\theta_{j}$. Their laws there are absolutely continuous with respect to the corresponding individual
conditional field laws described above. Indeed $A_{j}$ is conformal here with the prescribed lift near
the start. Push the reference field into the individual chart on a slightly larger neighborhood
and apply \cite[Proposition 3.4 and the discussion after Proposition 3.8]{MS}. The two GFF laws have
matching boundary data near that start and the differing boundaries have positive clearance.

To compare restrictions one can decompose both fields on a common larger neighborhood into a
zero-boundary field and an independent harmonic part. The difference of the two harmonic parts
vanishes on the matching boundary interval and extends there by harmonic reflection, so cutting
off that difference on the smaller neighborhood gives a shift in the Dirichlet space.

Condition the reference sample on the successful event, and complete each individual canonical
field off its observation region by its conditional law. Local determination preserves the witnesses.
Each resulting marginal, including the initial segment, is absolutely continuous relative to its
original canonical law. The countable choices of localization can be made given the initial segments
using the first successful choice of positive conditional probability. Undoing the common correction
gives $H_{1}-H_{2}=\alpha$ on $B_{0}$.

Finally the restriction laws of $H_{1},H_{2}+\alpha$ are equivalent by interior absolute continuity. The
event requiring a degree witness and no contacts outside the specified inner disk through the two
finite prefixes is open in the two continuous path spaces. Indeed by compactness the difference
map is separated from zero on the parameter pairs with either image outside the open inner
disk. Take a countable union of open product rectangles, fixing rational endpoints with strict
margins. For the joining just constructed, one such rectangle has positive mass. Disintegrate over
its common restriction. On a set of restrictions of positive measure both conditional marginal
probabilities of the corresponding neighborhoods are positive. By absolute continuity of each
marginal, the same is true for the canonical conditional probabilities almost everywhere on that
set. Their product is positive on a set of positive measure for any equivalent common law. This
proves the assertion for independent conditional completion.
\end{proof}

\subsection{Realizing the selected law with smooth curves}\label{sec:6.2}
We must realize the limit of Section~\ref{sec:jump}
using solutions of the smooth ODE. We first approximate the densities used to select the two
time intervals. We then normalize the resulting charts and couple the two pasts by reflection.
Throughout this comparison, driver convergence means local $L^{1}$ convergence in time. One-sided
averages recover the continuous limiting driver.

We spell out the order of the limits. Here $s$ denotes the time in the twice selected law used
in Section~\ref{sec:jump}. Write $[u_{j},u_{j}+h_{j}]$ for the first selected windows and $[v_{k},v_{k}+l_{k}]$ for the second
windows in the limiting first experiment. At the original finite scale the composite inverse chart is
\[
  F(w)=(g_\tau^\varepsilon)^{-1}(U_\tau^\varepsilon+\sqrt{h_j l_k}\,\delta w),\qquad \tau=u_j+h_j(v_k+l_ks).
\]

For fixed earlier selection parameters, take a further subsequence with convergence of the
original drivers at almost every deterministic time in the joint representation, by local time $L^{1}$
convergence. We have the same almost-everywhere convergence of the projections on surviving
compacta. All final restart times in physical capacity can be taken from this full-measure set.
Indeed the first and second windows in their respective limiting experiments form countable lists.
For each pair of windows the physical restart is a deterministic affine function of $s$ with strictly
positive slope. Intersect the inverse images of the good time sets over these countable choices
before picking $s$.

Both selections use only the past. To implement them at the smooth scale, approximate
the second density in $L^{1}$ of the first selected limit by bounded nonnegative continuous cylinder
functions of its history through $v_{k}$. For each fixed approximation pull it back to the original
experiment at fixed $j$ and multiply by the first density. Normalize the product and approximate it
in $L^{1}$ by such cylinders in the original history through $u_{j}+h_{j}v_{k}$. The first approximation is held
fixed when taking the limit in $j$. This order requires no common bound on the densities.

By continuity of the limiting histories the cylinders may use good times strictly before the
cutoff. At a zero cutoff keep the initial data, which are deterministic at the original root. This
avoids evaluating a smooth driver at a prescribed exceptional time. The corresponding grid
observations are measurable by time $\tau$, so the conditional Gaussian rule at $\tau$ is unchanged. We
always transform the unsmoothed field, writing $X=h\circ F-\chi\arg F'$.

At each selection retain the composed inverse embedding normalized by subtracting its value
at $i$ and dividing by its complex derivative there. These form a compact family by distortion.
The next normalized composition depends continuously on this normalized embedding and the
intervening inverse map on the open half-plane for fixed parameters, since normalization cancels
any earlier complex affine factor. Thus one can carry the normalized embedding through both
extractions as an initial past variable, then retain its composition at the final zoom as a past
variable in Section~\ref{sec:jump}. Write $r=|F'(i)|$.

Write
\[
  q=F(i),\qquad \omega=\arg F'(i),\qquad S(w)=q+re^{i\omega}w,\qquad f=S^{-1}\circ F.
\]
The argument in $\omega$ is its full prescribed lift. The maps $f$ are univalent on $\mathbb{H}$, $f(i)=0$, $f'(i)=1$.
The normalized family is compact for local uniform convergence, with univalent limits by the
distortion theorem. A fixed disk $B=B(0,1/8)$ and a collar around it lie in every $f(\mathbb{H})$ by the
quarter theorem. The inverses $\psi=f^{-1}$ converge there along converging subsequences, with
derivative arguments chosen zero at zero. This normalization requires no control on the rotation
of a physical tip at different scales. In the physical disk coordinates we have exactly
\begin{equation}\label{eq:6.1}
  h\circ S-\chi\omega=X\circ\psi-\chi\arg\psi'.
\end{equation}
An identical formula holds at fixed smoothing scale for the underlying distributions before
convolution. Since $S$ is a similarity and the kernel is radial, on any smaller disk the ODE in these
coordinates uses the field on the left of \eqref{eq:6.1} convolved at scale $\varepsilon/r$, after changing the speed by a
positive constant. The smoothing in a general conformal chart would not have this property.

\subsubsection*{The two marginal laws}
At time $\tau$ take two grid histories related by reflection, with the second
field data equal to the negative reflected first data. The grid and the ODE are equivariant under
this operation. The second law uses the corresponding reflected density. In ordinary coordinates
the reflected field is $-h(-\bar{z})$ and the reflected continuation maps are conjugated by $z\mapsto-\bar{z}$. Thus
the second history is an exact finite-scale grid history with its own marginal law. We have not yet
chosen either unexplored field. In particular the two derivative moduli $r$ are \emph{exactly equal}, even
before taking any limit. Lift the logarithms from the hydrodynamic normalization, so the two
derivative arguments are opposite. Index the above maps by $j=1,2$, now using $j$ as a copy index,
and set
\[
  X_j=h_j\circ F_j-\chi\arg F_j',\qquad Y_j=h_j\circ S_j-\chi\omega_j=X_j\circ\psi_j-\chi\arg\psi_j'.
\]
The quantity $Y_{j}$ is the actual underlying unsmoothed field in similarity coordinates. In the
original marginal experiments the unexplored fields have their ordinary conditional laws. Their
continuations in the $F_{j}$ charts are denoted by $\Gamma_{j}$.

In the iterated limit, first through the original smoothing subsequence and the density approximations, then through both successive selections to the twice selected experiment, then $\delta\downarrow0$,
retain both normalized embeddings. After extraction, given these embeddings each separate
marginal has law
\begin{equation}\label{eq:6.2}
  (X_j,\Gamma_j)=(h_j^*+c_j,\xi_j^*),\qquad c_1=c,\qquad c_2=-c,
\end{equation}
where the pair with stars has the ordinary canonical law. This follows from Section~\ref{sec:jump} and
reflection. The two embeddings together are determined by the first one, so the assertion of
marginal independence from both embeddings follows from independence from the first. No joint
independence of the two actual future fields will be assumed.

At fixed parameters the unexplored domain $\Omega_{j}$ in the $F_{j}$ coordinates contains every fixed
compact subset of $\mathbb{H}$ eventually in a converging representation. The images of those compact
sets have clearance from the old slit and the grid neighborhood is within $5\varepsilon$ of that slit. They
are in the exterior component by compact paths avoiding the old slit. The conditional means
converge with all derivatives on those compact sets by distributional convergence and harmonicity.
The conditional covariance there converges to $G_{\mathbb{H}}$ by comparison with a compact exhaustion.
Transformed tests converge smoothly with support in a fixed compact set on each such realization.

For fixed earlier choices the chart drivers converge in local $L^{1}$ by translation and rescaling of
increments and convergence of the driving value at the chosen final center. Regard the pairs
in \eqref{eq:6.2} as field and driver pairs in this assertion. Trace statements about these pairs will only
concern the limiting simple chords. These facts apply also to the transformed conditional field
at the final restart in the iterated limit, since at fixed $\delta$ the final chart is continuous on interior
compact sets. In the last limit the means converge locally smoothly to $m+c_{j}$ by Section~\ref{sec:jump}.

We take one diagonal sequence in the product of these separable local spaces. At step $n$ choose
$\delta$ for the last limit, then the second selection and its continuous density approximation, then the
first selection and its density approximation, and finally the original smoothing index. With the
preceding choices fixed, require each approximation to be within $1/n$ of its limit in the bounded
Lipschitz metric. Include the first $n$ compact containments and local mean convergences in this
choice. We can also require $\varepsilon/r<1/n$ outside an event of probability less than $1/n$, since the
radius has a strictly positive limit at fixed earlier choices. The triangle inequality gives the desired
joint convergence. The joint limiting law of the embeddings is fixed before making the disk choices
below.

\subsection{Matching the two fields on a disk}\label{sec:6.3}

\begin{proposition}\label{prop:constant}
For the reflected experiments with limiting marginals \eqref{eq:6.2}, one must have
$c=0$.
\end{proposition}

Suppose $c_{1}<c_{2}$. A difference $p$ between the smooth fields gives a difference $p/\chi$ between their
lifted tangent angles. The corresponding canonical fields differ by $p-c_{1}+c_{2}$. We can thus choose
$p<0$ with $0<p-c_{1}+c_{2}<\pi\chi$. Lemma~\ref{lem:two-charts} forces a crossing with positive probability in the limit,
while the order of the smooth tangents forbids a first contact. We justify both assertions below.

\subsubsection*{Matching on a fixed disk}
We couple the limiting fields first. The point is to realize that coupling
with smooth trajectories at the original radii. We will make the finite and limiting fields of each
copy agree exactly on a smaller disk at a cost tending to zero in total variation for the unmodified
marginal experiment.

Fix $B_{0}\Subset B_{1}\Subset B$ concentric, and choose $p$ as above. Given the limiting embeddings, couple the
limiting fields of \eqref{eq:6.2} by sampling the first restriction on $B_{0}$, subtracting $p$ for the second, and
completing independently as in Lemma~\ref{lem:two-charts}. The two restriction laws after the shift are equivalent
by interior absolute continuity. The first marginal is unchanged and the second is absolutely
continuous with respect to its original limiting law. Our target in similarity coordinates is
\begin{equation}\label{eq:6.3}
  Y_1-Y_2=p\quad\text{on }B_0.
\end{equation}

\par\smallskip
\noindent\textit{Coupling one marginal across scales.}
Represent the two pasts along the diagonal sequence so
that the normalized embeddings, conditional means and compact containments converge almost
surely as above. This uses only past variables, with the remaining history sampled by disintegration.
Suppress the copy index and write $n$ for the finite experiment, with $\infty$ denoting its limit. We
describe a coupling for the original marginal, conditional on these pasts. Temporarily leave the
two copies unrelated.

In the half-plane chart let $\Omega_{n}$ be the unexplored domain, $\Omega_{\infty}=\mathbb{H}$, and $E_{n}=\psi_{n}(B_{1})$. Eventually
$\overline E_{n}\subset\Omega_{n}$. Write $P_{D}$ for orthogonal projection onto $\dot{H}^{1}_{0}(D)$ inside $\dot{H}^{1}_{0}(\mathbb{H})$, using zero extension.
The centered conditional field is the sum of two independent parts. Use the \emph{same} zero-boundary
GFF on $B_{1}$ for the first part, transporting it to $E_{n}$ and extending by zero. For the other part
project a single independent Dirichlet isonormal process onto $P_{\Omega_{n}}-P_{E_{n}}$. More explicitly its value
at a test $\phi$ is the isonormal process applied to $(P_{\Omega_{n}}-P_{E_{n}})G_{\mathbb{H}}\phi$. Orthogonality gives exactly the
required covariance at each index, including $\infty$.

These projections converge strongly. Compact exhaustion gives $P_{\Omega_{n}}\to I$. The spaces for $E_{n}$ are
sandwiched between those for the limiting chart images of slightly smaller and larger concentric
disks. The inner spaces exhaust $\dot{H}^{1}_{0}(E_{\infty})$ and the outer spaces decrease to it by the trace theorem
for the smooth boundary. Thus $P_{E_{n}}\to P_{E_{\infty}}$. The projected fields converge on each test in mean
square. The disk components do too by smooth convergence of the coordinate changes on a collar.
Together with the converging means this gives convergence in probability in the local distribution
topology, by the local Gaussian tightness bounds of Section~\ref{sec:4.5}.

\par\smallskip
\noindent\textit{Correcting the harmonic remainder.}
In similarity coordinates on $B_{1}$ we now have $Y_{n}=X^{0}+a_{n}$,
where $X^{0}$ is the common disk GFF and the harmonic remainders, including the means and
derivative corrections, are jointly independent of $X^{0}$ given the pasts. Harmonicity upgrades their
convergence to local smooth convergence in probability. Choose $\zeta\in C^{\infty}_{c}(B_{1})$ equal to one near
$\overline{B_{0}}$. In the finite field replace $X^{0}$ by
\[
  X^0+\zeta(a_\infty-a_n).
\]
The correction tends to zero in Dirichlet norm in probability. Conditional on the remainders and
the exterior noise it is a deterministic Cameron--Martin shift. The total variation cost for the finite
marginal is bounded by the expectation of $\min(1,C\Vert\zeta(a_{\infty}-a_{n})\Vert_{\nabla})$, hence tends to zero. This
estimate includes the past and any trajectory reconstructed from the field. The shift is supported
in the unexplored region and cannot change the past. In applying this estimate we retain only the
finite experiment and its histories, discarding the limiting field. On containment failures use the
original conditional law. Their probability tends to zero.

The corrected fields converge to their limiting field and agree with it on $B_{0}$ for all sufficiently
large indices. Run the actual smooth continuations. In the original marginal coupling their drivers
converge in probability in local $L^{1}$ to the canonical driver of the limiting field after subtraction of
$c_{j}$. Indeed the finite field-driver marginal still has the limit \eqref{eq:6.2} by the total variation estimate.
In every joint subsequential limit the limiting and finite-sequence fields coincide, so the drivers
coincide by field determination \cite[Theorem 1.2]{MS}.

\par\smallskip
\noindent\textit{Joining the two sequences.}
Let $P$ record both sequences of pasts and the limiting embeddings,
and write $\Pi$ for its law. In copy $j$ write $x_{j}$ for the limiting half-plane field and $\omega_{j}$ for the entire
sequence of corrected finite fields and drivers. Given $P$, the law $\mu^{P}_{j}$ of $x_{j}$ is that of $h^{\ast}_{j}+c_{j}$, since we
sampled the Gaussian noises independently of the pasts. Disintegrate the one-copy construction as
\[
  \mathbb{P}_j(dP,dx_j,d\omega_j)=\Pi(dP)\,\mu_j^P(dx_j)\,K_j(P,x_j;d\omega_j).
\]
These regular conditional laws exist on the standard Borel spaces of histories, fields and drivers.

Given $P$, use only the limiting embeddings to sample the matched pair of limiting fields described
above. Write $\Lambda^{P}$ for its law. The first restriction is unchanged, the shifted second restriction has
an equivalent law, and each field is completed using its original conditional law. Thus $\Lambda^{P}_{1}=\mu^{P}_{1}$
and $\Lambda^{P}_{2}\ll\mu^{P}_{2}$ for $\Pi$-almost every $P$. We may therefore use the same kernels $K_{j}$ to sample the
two sequences conditionally independently, giving the joint law
\[
  \widetilde{\mathbb{P}}=\Pi(dP)\,\Lambda^P(dx_1,dx_2)\prod_{j=1}^2K_j(P,x_j;d\omega_j).
\]

This preserves the joint law of the pasts. The marginal of $(P,x_{j},\omega_{j})$ has density $r_{j}(P,x_{j})$
relative to $\mathbb{P}_{j}$, where $r_{j}$ is the density of $\Pi(dP)\Lambda^{P}_{j}(dx_{j})$ relative to $\Pi(dP)\mu^{P}_{j}(dx_{j})$. Crucially, this
single integrable density works for the whole sequence. For any event $A_{n}$ of this marginal and
$R>0$,
\[
  \widetilde{\mathbb{P}}(A_n)\le R\,\mathbb{P}_j(A_n)+\mathbb{E}_j[r_j\mathbf{1}_{\{r_j>R\}}].
\]
If $\mathbb{P}_{j}(A_{n})\to0$, let $n\to\infty$ and then $R\to\infty$. Thus the driver convergence in probability and the
agreement with the limiting field on $B_{0}$ carry over for each copy. By a union bound both driver
convergences hold jointly, and \eqref{eq:6.3} holds at finite scales with probability tending to one. This
requires no absolute continuity of the matched pair relative to independent fields. Subtracting $c_{j}$
from each limiting field gives the independent conditional completions of Lemma~\ref{lem:two-charts} with
\begin{equation}\label{eq:6.4}
  H_1-H_2=p-c_1+c_2,\qquad H_j=h_j^*\circ\psi_j-\chi\arg\psi_j'.
\end{equation}

\subsubsection*{Tracking an oriented part of a limiting slit}
Convergence of drivers in local time $L^{1}$ to a continuous
driver generating a simple chord implies kernel convergence, even without a common range bound.
The forward and reverse equations on positive-clearance sets use only the $L^{1}$ error by the Lipschitz
bound in the driver there. Inside $\mathbb{H}$ the prefixes converge as closed sets on compacta in the
following sense. Interior limit points belong to the limit slit by survival, and each interior slit
point is approached, since a missing disk meeting the surviving domain would enlarge the kernel.
This holds at fixed or converging terminal times.

It follows that every oriented compact interior subarc strictly before the final time admits a
forward passage in a thin tube in the following sense. To see this take a slightly longer subarc and
a closed topological rectangle around the desired terminal portion of the prefix, containing the tip
in its interior, with its incoming face across the slit before the desired subarc. Its closure lies in $\mathbb{H}$
and its other faces miss the prefix. An approximating arc reaching a point near the tip has to
enter through that face.

In a planar straightening of the longer arc by the Jordan--Sch\"onflies theorem the longitudinal
coordinate increases along the limiting subarc. The approximating paths in the rectangle have
transverse deviations tending uniformly to zero, by compactness. Use the first arrival at the
terminal longitudinal coordinate after entering from the incoming face, and the last departure
from the initial coordinate before this arrival. This use of a compact neighborhood of the terminal
portion avoids any need for control at the real line or near infinity. Apply it separately to the
witnessing intervals, retaining slightly more time, as needed.

The passage conclusion preserves the sign of a witnessed nonzero intersection degree for two
arcs. Indeed in each straightening chart first contract the small transverse deviations and then
interpolate the longitudinal coordinate linearly between its endpoints. During the homotopy
the arc stays in a vanishing neighborhood of the prescribed subarc and its ends stay near the
prescribed ends. If each pair of ends avoids the other entire arc in the limit, the degree on the
parameter rectangle is unchanged. The same assertion holds under convergence of additional
conformal coordinate changes on a neighborhood of each subarc. Even when the ambient arc is
given in a half-plane and the additional chart only on part of it, use the passage inside that part.
Finally, this is an assertion about passages inside the approximating prefix sets. It does not imply
uniform convergence of the tips themselves, a distinction illustrated in \cite[Example 2.1]{SS}.

\subsubsection*{First intersection with specified lifts}

\begin{proof}[Proof of Proposition~\ref{prop:constant}]
Suppose $c\ne0$. Number the two copies so that $c_{1}=-|c|$ and $c_{2}=|c|$,
interchanging them before the conditional completion if necessary. Choose
\[
  0<\alpha<\min(\pi\chi,2|c|),\qquad p=\alpha-2|c|<0,\qquad p\notin\pi\chi\mathbb{Z}.
\]
Use the maps $D_{j}$ of Section~\ref{sec:6.1}, depending continuously on the normalized embeddings, and fix a
sufficiently small common $B_{0}$ using uniform distortion. In the limiting conditional joining \eqref{eq:6.4}
the canonical restriction shift is precisely $\alpha$. By Lemma~\ref{lem:two-charts} there is positive probability of two
finite prefixes in the common half-plane with a degree witness and with all mutual contacts strictly
inside $i+B_{0}$.

Use an almost surely converging representation of the joint drivers and embeddings along a
further subsequence. Include the indicators of successful disk matching and the relative smoothing
radii, which tend to one and zero respectively. Fix a realization of the limiting event. Extend the
prefixes by a short time to put both witnessing intervals in their interiors, retaining the positive
clearance of every contact from the complement of $i+B_{0}$. The forward passages just proved,
followed by $D_{j}$, have nonzero degree. They force at least one contact in $i+B_{0}$ at the smooth
scale.

Let $T$ exceed both prefix times. Choose a half-disk centered at zero containing the two limiting
prefixes with room to spare. Increase its radius beyond $4\sqrt{T}$ plus the common support radius
of the changes $D_{j}-\mathrm{id}$. Choose a small height $d>0$ below $i+\overline B_{0}$. Where the horizontal line
at height $d$ meets this half-disk, both limiting prefixes are confined on this line to small disjoint
horizontal intervals about their respective roots. This holds for all small $d$ since each chord stays
off the line of height zero after the start. Choose $d$ also to be a regular value for all the countably
many smooth approximating arcs and different from their endpoint heights.

On the large semicircle above height $d$ no approximating prefix can arrive for large indices, by
interior convergence. In the closed upper part of the disk above the line, every mutual contact is in
$i+B_{0}$ with a common positive clearance from its boundary. Otherwise a converging subsequence
would give a forbidden limiting contact. The two root intervals also contain all intersections with
the base line in the disk for large indices, after a small enlargement. None of this bounds the
length of an excursion below the line.

We verify the tangent lifts of these smooth approximations. For a simple smooth arc the tangent
lift at an endpoint equals the angle of the chord to that endpoint continued as the earlier point
moves from the root to the endpoint, with the chord angle at the root continued from the initial
tangent. Indeed the unit chord direction extends continuously to the diagonal of the parameter
triangle by the tangent and hence has a lift. In the original half-plane the chord from the root has
principal argument in $(0,\pi)$. For a restart let $F$ be its inverse chart as above with root image
$F(0)$. For any $w\in\mathbb{H}$ lift the argument of $F(w)-z$ as $z$ runs along the old arc from its root to
$F(0)$. The resulting real value is
\[
  \arg w+\arg\frac{F(w)-F(0)}{w},
\]
where the first angle is principal and the quotient lift comes from the positive normalization at
infinity. Indeed both lifts are continuous in $w$ and agree for $w=iY$ as $Y\to\infty$, since the old arc
is compact.

Now continue the earlier point along the new arc. The divided difference $(F(w)-F(v))/(w-v)$
has a continuous logarithm on $\mathbb{H}^{2}$ including the diagonal, by univalence. Its argument agrees
with the quotient lift at $v=0$ by continuation from infinity and ends at $\arg F'(w)$. For the
normalization one may take $w=iY$ and move $v$ along the vertical segment from 0 to $iY$. On its
lower half the quotient tends uniformly to the positive leading coefficient by the boundedness of
the hydrodynamic remainder on the vertical ray. On its upper half use the derivative expansion
at infinity. Thus the new tangent lift in the restart half-plane is the original lift minus $\arg F'(w)$,
with its initial chord argument principal. Near the restart tip a square-root coordinate straightens
the smooth slit and the forward direction becomes vertical. In detail, in the square-root coordinate
the two banks form a smooth regular arc through the origin. Boundary regularity for this chart
and the positive derivative of the resulting straightening map give the inward normal as the initial
direction of the continuation. This also justifies using the chord lift at this initial end.

Applying $D_{j}$ preserves the initial vertical lift. Its angular displacement near the common disk is
$\arg f'_{j}(w)=\arg F'_{j}(w)-\omega_{j}$ as a real number by the normalization at $i$ and small derivative error.
At a meeting $i+z$ the resulting lifted angle is therefore
\[
  \Theta_j=\theta+\big((Y_j*\rho_{\varepsilon/r})(z)-c_\theta\big)/\chi
  =\pi/2+(Y_j*\rho_{\varepsilon/r})(z)/\chi.
\]
Here the convolution is in similarity coordinates by \eqref{eq:6.1}. The two values of $r$ agree exactly and
the smoothing disks fit in $B_{0}$. Hence $\Theta_{1}-\Theta_{2}=p/\chi<0$ at every contact in this closed upper
part, with transverse directions.

Minimize the sum of the two times over contacts in that closed upper part and call the contact
$P$. For each path take its last ascent from the line to $P$. These ascents are disjoint except at $P$
by minimality, they stay inside the disk by the semicircle exclusion and their base points have
the required order. We check that the lifts $\Theta_{j}$ at $P$ are obtained by beginning with the principal
ascending directions on the line.

Continue $\arg(P-z)$ along the part of a path before its last ascent. Below the line the argument
is principal. Each earlier excursion above the line can be closed by a horizontal segment. An inner
excursion has endpoints in its own root interval. The other final ascent starts outside the resulting
Jordan loop, and its interior misses the excursion by minimality. Its endpoint $P$ cannot be on that
earlier excursion by simplicity of the first arc. Hence $P$ is outside the loop, whose index about
$P$ is zero. An exterior excursion is confined to just one side of the disk. Indeed outside the disk
the changes $D_{j}$ are the identity, and to cross from one side to the other it would have to exceed
the height bound $2\sqrt{T}$. Its horizontal closing segment also stays on that side. This loop too has
zero index about $P$. There are finitely many crossings of the regular line by each compact smooth
prefix. The chord argument is therefore principal at the start of the last ascent, and the triangle
of chords gives the asserted agreement of the terminal tangent lifts.

Close the ascents by the base interval, traversing the right arc forward and the left arc backward.
If the initial ascending angles are $\theta_{1},\theta_{2}\in(0,\pi)$, the two base turns and the arc turns add to
\[
  \theta_1+(\Theta_1-\theta_1)-(\Theta_2-\theta_2)+\pi-\theta_2=\pi+\Theta_1-\Theta_2=\pi+p/\chi.
\]
The meeting turn is at most $\pi$. Since $p<0$ this contradicts the total turn $2\pi$ of the positive
Jordan loop. We conclude $c=0$.
\end{proof}

\section{Interior identification and comparison arcs}\label{sec:7}

We identify the possible joint limits of the field and the driving measures. We then
construct two geometric tools, signed crossing tests and smooth passages through
prescribed neighborhoods of canonical prefixes.

\subsection{Rigidity of the auxiliary limit}\label{sec:7.1}
Return to an arbitrary limiting law from Section~\ref{sec:3.4}. By
Section~\ref{sec:jump} its selected right value is $B=\lambda+c$. The selected value was defined as the essential
supremum on the original new right bank. Proposition~\ref{prop:constant} gives $c=0$, so this supremum is $\lambda$. Apply
the same argument with reflection and sign reversal to the opposite side. Every label outside the
two entrance images comes from a surviving point of the original real line, by continuity, convexity
on the right and its reflection on the left. The transported old values are the original constants.
Thus $|F_{t}|\le\lambda$ almost everywhere at every time. It remains to rule out smaller magnitudes. This
does not require selecting minima.

Write $W_{t}=\gamma M_{t}$ in this subsection and put
\[
  b_t(v)=F_t(v)-\lambda\operatorname{sgn}(v-U_t),\qquad D_t=U_t-W_t,\qquad Q_t=-\lambda^{-1}\int(v-U_t)b_t(v)\,dv.
\]
The discrepancy is supported between the entrance images. Comparing the first two exterior
coefficients in \eqref{eq:4.7} gives
\[
  2\lambda D_t=\int b_t,\qquad U_t^2-\kappa t-\lambda^{-1}\int vb_t(v)\,dv=2\int_0^t U_s\,dW_s.
\]
Indeed the correction in the analytic expansion is $\pi^{-1}\int b_{t}(v)/(v-g_{t}(z))dv$, whose coefficients at
orders one and two are $-\int b_{t}/\pi$ and $-\int vb_{t}/\pi$. For the remaining terms expand $-2\log(g_{t}(z)- U_{t})/\gamma-\chi\log g'_{t}(z)$, using $g_{t}(z)=z+2t/z+O(|z|^{-2})$. To justify comparing coefficients, stop at
bounded time and driving range. The discrepancy then has bounded support by real comparison.
For the imaginary part $R$ of an increment with real coefficients $A/z+B/z^{2}+O(|z|^{-3})$,
\[
  -yR(iy)\to A,\qquad -2y^2\big(R((1+i)y)-R(iy)/2\big)\to B.
\]
Applied to the kernel in \eqref{eq:4.7} the same combinations tend uniformly to 2 and $2U_{t}$ since $2/(g_{t}(z)- U_{t})=2/z+2U_{t}/z^{2}+O(|z|^{-3})$. The It\^o isometry gives the two identities, first at rational
times and then by continuity. No integration against $dU$ is needed. Substituting and using
$W^{2}_{t}-\kappa t=2\int^{t}_{0}W_{s}dW_{s}$ gives
\[
  Q_t-D_t^2=2\int_0^t D_s\,dW_s.
\]
The discrepancy is positive or zero on the left and negative or zero on the right, with magnitude
at most $2\lambda$. If its two absolute masses are $m_{-},m_{+}$, the bound on the density implies that the
mass at distance greater than $r$ on each side is at least $(m_{\pm}-2\lambda r)_{+}$. Integrating this lower bound
over $r\ge0$ gives
\[
  Q_t\ge\frac{m_-^2+m_+^2}{4\lambda^2}\ge\frac{(m_--m_+)^2}{4\lambda^2}=D_t^2.
\]
Thus the right side is a nonnegative continuous local martingale starting at zero. It must vanish
identically by Fatou's lemma applied to a localizing sequence. Its bracket is $4\kappa\int^{t}_{0}D^{2}_{s}ds$, which
forces $D\equiv0$ by continuity, and $Q=0$ forces $b=0$. The coupling follows from the Gaussian law
on surviving sets, Lemma~\ref{lem:cut} and \cite{MS}.

Thus every subsequential joint limit of the field and the driving measures is supported
on the graph of the canonical driving measure. In particular, if we include the canonical
curve of the original field in the extraction, it has its fixed joint law with that field
and the two limiting drivers agree almost everywhere in time.

\subsection{Crossing tests along the limiting slit}\label{sec:7.2}
For this subsection let $h$ denote the field in angle-zero coordinates,
with heights $-\lambda+b,\lambda+b$ for any fixed $|b|<a$. We use
$b=c_\theta$ for the target of Section~\ref{sec:1.2} and $b=0$ for
the auxiliary lines. The test lines themselves have ordinary heights.
To detect a return along the slit, we need crossings
in every open time interval of a single realization. We construct the tests on an extension of the
original field space.

Fix once and for all $0<\beta<\pi$ and the second root $q=-1$. Use countably many disks $D$ with
rational centers and radii compactly contained in $\mathbb{H}$. Given $h$, for each disk draw infinitely many
conditionally independent fields $h_{2}$ with the ordinary boundary data translated to $q$, conditioned
on
\[
  h_2|_D=h|_D-\beta\chi.
\]
This is a regular conditional completion, defined almost surely since the restriction laws are
equivalent by interior absolute continuity. In fact the unconditioned second marginal after this
procedure is equivalent to its ordinary law, since the only likelihood ratio concerns the restriction
to $D$. Draw the corresponding canonical lines from $q$ by their measurable maps. For each field we
use the reflection convention of Section~\ref{sec:1.2} with root $q$.

\begin{lemma}\label{lem:crossing}
Almost surely every nonempty open time interval of the canonical curve from zero
contains a subarc with a crossing of degree $+1$ with one of these test lines inside its matching disk.
The first arc in the degree convention of Section~\ref{sec:6.1} is the curve from zero.
\end{lemma}

\begin{proof}
Take a fixed nonempty open interval $I$ with rational endpoints with closure in $(0,T)$ for
a fixed rational $T$. Let $P$ denote the original canonical prefix through time $T$. For each disk
let $p_{D}(P,h|_{D})$ be the conditional probability of the stated crossing inside $D$ with first interval
contained in $I$, for one completed tester. It suffices to rule out a positive-probability event
\[
  A=\bigcap_D\{p_D(P,h|_D)=0\}.
\]
The crossing event can be written as a countable union of open product rectangles in the two
path spaces, by the degree definition. All conditional probabilities below may therefore be taken
measurably.

We first note a conditional zero-one property. Let $N_{n}(P)$ be the open $1/n$ neighborhood of the
compact prefix intersected with $\mathbb{H}$. Then
\begin{equation}\label{eq:7.1}
  Z_n=\mathbb{P}(A\mid P,h|_{N_n(P)})\longrightarrow\mathbb{P}(A\mid P)\quad\text{almost surely}.
\end{equation}
Indeed, condition on $P$ and set $D=\mathbb H\setminus P$. By
Lemma~\ref{lem:cut}, after subtracting the conditional mean the field has
the zero-extended Green covariance of $D$. In the Dirichlet Gaussian
space of $D$ a probe $\phi\in C_c^\infty(N_n(P))$ has observation vector
$G_D(\phi|_D)$ even if its support meets $P$. For each $f\in C_c^\infty(D)$,
once $n$ is large enough that $\operatorname{supp} f$ misses $N_n(P)$,
\[
  (f,G_D(\phi|_D))_\nabla=\int_D f\phi\,dA=0 .
\]
Thus every fixed finite family of such Gaussian coordinates is independent
of the shrinking observations for all sufficiently large $n$. By density
the germ is independent of the entire conditional field and hence trivial.
The reverse martingale
theorem proves \eqref{eq:7.1}, conditionally and then jointly. Random open sets here may be observed
via countably many compactly supported probes with support in the open set. In particular if
$D\subset N_{n}(P)$, then $p_{D}(P,h|_{D})>0$ forces $Z_{n}=0$ almost surely on this event.

Assume $\mathbb{P}(A)>0$. Restrict to a positive-probability set of prefixes with $\mathbb{P}(A|P)>0$ contained
with clearance in a fixed relatively open observation region $O$ about zero in the closed half-plane,
bounded and staying away from a fixed real neighborhood of $q$. Such a region can be chosen by
exhaustion, since $P$ avoids $q$.

Now use a reference GFF $h_{\ast}$ with the original boundary values except in that neighborhood
of $q$, where immediately to the left and right of $q$ the respective values are $-\lambda+\beta\chi$ and $\lambda+\beta\chi$.
The first line retains its prescribed heights at zero. The angle-$-\beta$ line at $q$ has ordinary starting data. Stop the first
at time $T$ or upon leaving $O$. The restricted joint laws of its prefix and field on $O$ are locally
equivalent to the original ones by the local determination and transfer argument of Lemma~\ref{lem:two-charts}.
One can use a slightly larger observation region around $\overline O$ with the same matching boundary data.
On the selected prefixes all large $n$ have $N_{n}(P)\subset O$. Hence the assertion that $Z_{n}$ eventually stays
positive transfers to the reference law on this positive-probability set of prefixes. Here $Z_{n}$ and
$\mathbb{P}(A|P)$ are the functions from the original law evaluated at the reference data.

Conditional on each such first prefix, with positive probability the second reference line hits its
left bank inside the subarc indexed by $I$ and crosses there, before hitting any real boundary away
from its start. Indeed map out $P$ and use exactly the corridor construction in the reference-pair
part of Lemma~\ref{lem:two-charts}. The image of $q$ is to the left of this bank. The second line sees $-\lambda-\beta\chi$ on
that bank and its ordinary starting data at the image of $q$. The same force weight and local
comparison give a hit in the selected open interval. The crossing rule gives a degree $+1$ witness in
arbitrarily small neighborhoods of the crossing, with the first subarc inside $I$. We may retain only
the second prefix through such a witness. Up to that witness it has clearance from all differing
real boundary portions for the field $h_{\ast}-\beta\chi$ relative to the canonical field at $q$. This uses that the
meeting is interior to $\mathbb{H}$ and occurs before another real contact. Countable localizations give the
corresponding absolute continuity of the second restricted field and stopped line.

On the reference crossing event almost surely each such rational disk $D\Subset O$ containing a
witness has $p_{D}(P,h_{\ast}|_{D})>0$. To verify this, localize the second arc up to a rational time after
the witness in a bounded neighborhood away from the differing real boundary, including $D$ in
the observation. The second marginal of its restriction and stopped line is absolutely continuous
relative to the canonical second law, by local transfer. The first marginal of $(P,h_{\ast}|_{D})$ on the
indicated localization is absolutely continuous relative to the first law with the prescribed shift $b$. For each product
rectangle of the crossing event, the second arc cannot lie in its open factor where the canonical
conditional probability of that factor given $(h_{\ast}-\beta\chi)|_{D}$ is zero, by second marginal absolute
continuity alone. Thus whenever both arcs realize this rectangle the corresponding canonical
conditional probability is positive. Countably many rectangles and localizations prove the claim.
This step does not require conditional independence under the reference law.

For each sufficiently large $n$ the crossing has such a witness in some rational disk $D\Subset N_{n}(P)\cap O$.
It follows that $Z_{n}=0$ there, by the implication after \eqref{eq:7.1} transferred with the first marginal.
This contradicts eventual positivity on the selected prefixes. We have shown $\mathbb{P}(A)=0$. Repeated
independent completions for each disk and a countable intersection over intervals prove the
lemma.
\end{proof}

\subsection{Following a prescribed arc}\label{sec:7.3}

Return to the ordinary auxiliary fields of Section~\ref{sec:7.1}.
We first obtain convergence of the prefix sets.
For an ordinary pair and each $T<\infty$, write $K_t^\varepsilon=\eta^\varepsilon[0,t]$ and
$K_t=\eta[0,t]$. We claim that for every $\zeta>0$,
\begin{equation}\label{eq:prefix}
 \mathbb P\big\{\sup_{t\le T}d_{\rm H}(K_t^\varepsilon,K_t)>\zeta\big\}\longrightarrow0,
\end{equation}
where $d_{\rm H}$ denotes Euclidean Hausdorff distance. The endpoint of
$K_t^\varepsilon$ could still be close to an earlier point of $K_t$.

Indeed take the joint representation above, with the range bounds of Section~\ref{sec:3.4}.
The drivers converge in time $L^1$ on $[0,T]$ by Section~\ref{sec:4.4}. Thus the interior
conclusions of Section~\ref{sec:6.3} hold at all converging sequences of times.
It remains to exclude accumulation on the real axis away from zero. Fix a closed
interval there and enlarge it slightly at both ends, still avoiding zero. Almost surely
the limiting prefix through $T$ misses the closed rectangle over the enlarged interval
of height $2b$ for all sufficiently small $b>0$. For fixed $b$ on this event the smooth
prefix eventually misses the top and the portion above height $b$ by interior convergence.
A visit below $b$ over the original interval would then traverse one of the two flanks
below $b$. If their lengths are at least $L$, its probability is bounded by $Ce^{-cL/b}$
by Section~\ref{sec:3.3}. Send $b$ to zero and use a finite cover on bounded ranges.
Together with tightness this excludes all such limit points in probability.
Equivalently one can take a further subsequence with almost sure exclusion on a countable
exhaustion, choosing the heights and then the indices for summable errors. Compactness
and continuity of $K_t$ now give \eqref{eq:prefix} by the subsequence criterion.

For an interior subarc use the oriented passages of Section~\ref{sec:6.3}.
For a prefix from the root, \eqref{eq:prefix} also lets us stop the smooth
arc at first entry to a small terminal neighborhood, keeping it in a prescribed
collar of the prefix. In a Sch\"onflies straightening of a slightly longer arc
contract the transverse coordinate and interpolate the longitudinal one to
a monotone traversal. The homotopy stays in the collar and keeps the endpoint
in the terminal neighborhood, even if the smooth arc doubles back. Thus it
preserves winding after closing there, also under fixed coordinate changes.

All these statements transfer to a fixed absolutely continuous change of law.
For a family with a common bound $C\mathbb P(E)^{1/2}$ on the new probabilities
of ordinary events $E$, the bound for failure at any fixed tolerance transfers
uniformly. When following random prefixes use \eqref{eq:prefix} on a bounded time
interval and exhaust strict clearances by deterministic positive margins.

\par\smallskip
\noindent\textit{Order of two visits.}
For the comparison in Section~\ref{sec:comparison} we need one further
consequence of \eqref{eq:prefix}. Let $A,B$ be disjoint compact sets.
Let $E$ be the event that the canonical prefix through $T$ visits both sets,
with every visit to $A$ preceding every visit to $B$. Then
\begin{equation}\label{eq:order-aux}
 \mathbb P\big(E\cap\{\eta^\varepsilon(s)\in B,\ \eta^\varepsilon(t)\in A
   \text{ for some }0\le s<t\le T\}\big)\longrightarrow0 .
\end{equation}
Indeed, from any sequence of radii extract a subsequence along which
\eqref{eq:prefix} holds almost surely on integer horizons for the auxiliary
curve and all the testers of Lemma~\ref{lem:crossing}, using absolute
continuity for their marginals. A reversed pair of visits along a further
subsequence would limit to points of the canonical prefix in $B$ and $A$.
Choose a crossing witness strictly between the last canonical visit to $A$
and the first to $B$. Straightening the slit gives a reversed passage
through the witnessing subarc, while the tester has a forward passage.
The homotopy of Section~\ref{sec:6.3} preserves the degree, which is $-1$
since the first passage is reversed. The exact match on the disk gives
tangent difference $\beta$ at every contact for small radii, so every
contact has degree $+1$, a contradiction. The same argument applies if
the canonical prefix visits only one of the sets, by \eqref{eq:prefix}
and compactness. As above we may use a finite family of sets and times
and transfer the estimates under a change of law.

\section{An auxiliary flow line stopped before landing}\label{sec:8}

The proof of Theorem~\ref{thm:confinement} next requires an estimate for excursions on one side of an
angle-zero line of $h+c_\theta+\delta$ for the field of Section~\ref{sec:1.2}. Near the new boundary the conditional mean in the half-plane chart is close to
$-\lambda-\delta$. We will bound the probability of rising from height one to distance $M$ in this field. The
starting interval may itself depend on the field.

Here we construct an auxiliary line that usually encloses the starting interval. The same
supermartingale will control both the probability of a large force-point gap and the additional cost
of approaching a second interval. We then identify the conditional field away from the stopped
trace. Section~\ref{sec:9} will use these estimates to compare several possible ascents of the same field.

\subsection{Two force points and a supermartingale}\label{sec:8.1}
Fix $0<\delta<\pi\chi$ and choose
\[
  0<u<\min\{\delta/\lambda,\kappa/2,2-\kappa/2\},\qquad p=1+2u/\kappa\in(1,2),\qquad g=\delta-\lambda u>0.
\]
Write $B^{+}(x,r)=B(x,r)\cap\mathbb{H}$ and $H=h^{0}-\lambda-\delta$. In this section $U$ denotes the driver of the
auxiliary line.

Fix a sufficiently large constant $D>4$, chosen in the enclosure argument below. Let $\Gamma$ start
at $-D$ with force points $-D/2,D$ of respective weights $N,-N-2-u$, where $N\ge1$. Up to the
continuation threshold $\zeta$ let $U$ be its driver and $V^{1},V^{2}$ the two images. The curve is simple up
to its first positive-time real contact, which is in $(D,\infty)$ at $\zeta$, by \cite[Lemma 4.3 and proof of Lemma 7.21]{MS}. We use half-plane capacity $2t$. Set
\[
  X=V^1-U,\quad Y=V^2-U,\quad W=Y-X,\quad Z=Y+\tfrac{N}{2}W,\quad Q=W/Y.
\]
Before $\zeta$, $0<X<Y$, $W$ decreases, and
\begin{align}
  dU&=\gamma\,dB+\left(\frac{2+u}{Y}-\frac{NW}{XY}\right)dt,\qquad dW=-\frac{2W}{XY}\,dt,\label{eq:8.1}\\
  dZ&=-\gamma\,dB-\frac{u}{Y}\,dt,\qquad d(Z^p)=-p\gamma Z^{p-1}\,dB+puZ^{p-2}(1-Z/Y)\,dt.\label{eq:8.2}
\end{align}
In particular $Z^{p}$ is a nonnegative supermartingale after killing at $\zeta$. Write $T_{a}=\inf\{t<\zeta:Z_{t}=a\}$,
with value infinity on failure. At a stopping time $v<\zeta$ with $Z_{v}<a$, the conditional probability
of reaching $a$ subsequently is at most $(Z_{v}/a)^{p}$, by localization and Fatou.

\subsubsection*{Localizing the initial hull}
We use $\ell=\log M$, $N=\ell$, $K=M/\ell^{3}$. Throughout, a term $e^{-c\ell^{2}}$ may
have a different constant at each occurrence. For any $a>Z_{0}$, except on an event of probability
$Ce^{-c\ell^{2}}$,
\begin{equation}\label{eq:8.3}
  \Gamma[0,T_a\wedge\zeta]\subset B(0,Ca\ell^2).
\end{equation}
Indeed, the time spent before $T_{a}\wedge\zeta$ exceeds $a^{2}\ell^{2}$ with probability at most $Ce^{-c\ell^{2}}$. On each full
time block of length $a^{2}$ before stopping, a Brownian increment greater than $a/\gamma$ would force $Z$
below zero. On this deterministic horizon $\sup|\gamma B|\le a\ell^{2}$ except with the same error. By \eqref{eq:8.2},
\[
  u\int_0^t Y_v^{-1}\,dv=Z_0-\gamma B_t-Z_t.
\]
This bounds $V^{2}_{t}=D+2\int^{t}_{0}Y^{-1}_{v}dv$, and $U=V^{2}-Y$ is bounded in absolute value by $Ca\ell^{2}$. The
Loewner height and horizontal range bounds prove \eqref{eq:8.3}. We include terminal points by continuity.

\subsection{The cost of approaching a second interval}\label{sec:8.2}
Translate the construction by $z$ and take
$M=m$. Write $S_{z}=S_{z}(m)=\{T_{K}<\zeta\}$ and, on $S_{z}$, let $P_{z}=\Gamma[0,T_{K}]$. By \eqref{eq:8.2},
\begin{equation}\label{eq:8.4}
  \mathbb{P}(S_z)\le C(\log m)^C m^{-p}.
\end{equation}
The next estimate lets us use this power of $m$ even when we also need to control the field near a
second point $x$. For background on boundary estimates for SLE with force points see Zhan \cite{Z}.

\begin{proposition}\label{prop:approach}
For some $\beta>1$, for all large $m$ and $1\le d=|x-z|\le m^{2}$,
\begin{equation}\label{eq:8.5}
  \mathbb{P}(S_z,\ \operatorname{dist}(x,P_z)\le r)\le C(\log m)^C m^{-p}(r/d_*)^\beta,\qquad d_*=\min(d,m/2),\quad 1\le r\le d.
\end{equation}
For an ordinary chordal $\mathrm{SLE}_\kappa$ trace $\xi$ from zero the same $\beta$ gives
\begin{equation}\label{eq:ordinary-hit}
 \mathbb P\{\operatorname{dist}(x,\xi)\le r\}\le C(r/|x|)^\beta,\qquad x\in\mathbb R\setminus\{0\}.
\end{equation}
\end{proposition}

\begin{proof}
We keep the cost of reaching $K$ in the calculation throughout. Indeed, if a test succeeds at
a stopping time $\sigma\le T_{K}$ before landing, the conditional chance of reaching $K$ is at most $(Z_{\sigma}/K)^{p}$.
Thus we will weight each test by $Z^{p}$.

\par\smallskip
\noindent\textit{Restart away from the target.}
Set $z=0$, $\ell=\log m$ and $L=d_{\ast}/\ell^{3}$. We may assume $d_{\ast}\ge\ell^{6}$ and
$8r<d_{\ast}$ by \eqref{eq:8.4}. On $S_{0}$ the line must reach $Z=L$. Up to that time the hull lies in $B(0,Cd_{\ast}/\ell)$
by \eqref{eq:8.3}, except with probability $Ce^{-c\ell^{2}}$, negligible in \eqref{eq:8.5}. Condition on such a prefix and
restart the clock there, keeping the original maps $g_{t}$. Until the final summation, expectations are
conditional on this prefix. At restart $Y=L-O(N)$, $Q\le C/L$ and $U=o(d)$, the last fact by the
exterior real images bounding the driver. Exterior distortion gives $|g_{t}(x)-U|\asymp d$ and $g'_{t}(x)\asymp1$
there.

\par\smallskip
\noindent\textit{A product rule.}
For a nonnegative test $F$, the drift of $Z^{p}F$ is at most $Z^{p}$ times the drift of $F$
computed with
\begin{equation}\label{eq:8.6}
  dU=\gamma\,dB+\frac{b}{Y}\,dt,\qquad b=2+u-\frac{NQ}{1-Q}-\frac{\kappa p}{1+NQ/2}.
\end{equation}
Indeed the last term in $b/Y$ comes from the cross variation with $Z^{p}$, and the remaining drift of
$Z^{p}$ is nonpositive. All expectations below are under the original law.

Stop at $T_{K}$ or when $NQ=c_{0}$, whichever comes first, with $c_{0}>0$ small. Until then $b= 2-\kappa-u+O(c_{0})$. Under \eqref{eq:8.6} the drift of $Q^{2}$ in time $dt/Y^{2}$ is
\[
  Q^2\left(3\kappa-4+2b-\frac{4}{1-Q}\right)\le Q^2(\kappa-4-2u+O(c_0))\le 0.
\]
Thus $Z^{p}Q^{2}$ is a supermartingale up to the stop. At a stop $\sigma$ with $NQ=c_{0}$ we have
$(Z_{\sigma}/K)^{p}=(N/c_{0})^{2}Z^{p}_{\sigma}Q^{2}_{\sigma}/K^{p}$. Thus the probability of such a stop followed by success is at most
$C(L/K)^{p}(N/L)^{2}$.

\par\smallskip
\noindent\textit{A common test for both sides.}
Let $A=|g_{t}(x)-U|$. On the right put $J=g_{t}(x)-V^{2}$ and on the
left put $J=g_{t}(x/2)-g_{t}(x)$. In both cases $0<J<A$. Set
\[
  s=\int_{\mathrm{restart}}^t\frac{dv}{A_v^2},\qquad \Delta=\frac{J}{g_t'(x)},\qquad H=\frac{J}{A}.
\]
Initially $\Delta\asymp d$. Reflection across the old ray from $D$ to the right or from $x/2$ to the left and
Koebe's quarter theorem give $\Delta\le4\operatorname{dist}(x,\Gamma[0,t])$. Indeed the reflected inverse is univalent on
the disk of radius $J$ about $g_{t}(x)$. The real Loewner equations give
\[
  d\log\Delta=-\frac{2H}{1-H}\,ds.
\]
Take $q=1+2/\kappa$ and $1<\beta<\min\{q,1+\kappa/2,8/\kappa-1\}$. For small $\eta>0$ consider
\[
  F=e^{\eta s}\Delta^{-\beta}H^q.
\]
The factor $\Delta^{-\beta}$ detects approach to $x$. The factor $H^{q}$ discounts times when the driver is far
from the image of the target relative to $J$. This discount is harmless because $\Delta$ then decreases
slowly. More precisely, a visit within $r$ forces $F$ to reach $cr^{-\beta}$ for some fixed $c>0$. Indeed while
$\Delta\le8r$, failure to reach this level would give $H\le(8^{\beta}c)^{1/q}e^{-\eta s/q}$. Choosing $c$ small makes the
total decrease of $\log\Delta$ there less than $\log2$. We may assume $\Delta>8r$ initially, since otherwise \eqref{eq:8.4}
suffices.

\par\smallskip
\noindent\textit{Bounding the test.}
On the right put $R=Y/A=1-H$. In the clock $s$ we have
\[
  d\log J=-2\,ds/R,\quad d\log g_t'(x)=-2\,ds,\quad d\log A=-\gamma\,dB_s+(2-b/R-\kappa/2)\,ds
\]
for the calculation in \eqref{eq:8.6}, where $dB_{s}=dB_{t}/A$. Thus the drift of $F$ divided by $Fds$ is
\[
  \eta-2\beta-2q+\tfrac{\kappa}{2}q(q+1)+\frac{2\beta-q(2-b)}{R}.
\]
The numerator in the last term is negative since $q(\kappa+u)>2\beta$. At $R=1$ the expression is
$\eta-q(1+u)+O(c_{0})<0$. Hence $Z^{p}F$ is a supermartingale.

On the left $A+Y$ is increasing and starts at distance comparable to $d$. With $R=A/(A+Y)$
we have, under \eqref{eq:8.6},
\[
  d\log R=\gamma\,dB_s+\left(2-\kappa/2+(b-2)\frac{R}{1-R}\right)ds.
\]
Since $q>\beta$,
\[
  F\le e^{\eta s}(g_t'(x)/A)^\beta\le Cd^{-\beta}e^{-(2\beta-\eta)s}\phi(R),
\]
where $\phi$ is smooth, equal to $R^{-\beta}$ near zero and constant near one, with $\phi(R)\asymp R^{-\beta}$. The
drift of $e^{-(2\beta-\eta)s}\phi(R)$ is at most $Ce^{-(2\beta-\eta)s}ds$. Indeed near zero its relative drift tends to
$\eta+\beta[-4+\kappa(1+\beta)/2]<0$, and away from zero the derivatives vanish near the singular endpoint.
The product rule and $\mathbb{E}[Z^{p}]\le L^{p}$ at stopped times therefore give, on either side, for every stop $\sigma$
before or at our cutoff,
\[
  \mathbb{E}[Z_\sigma^pF_\sigma]\le CL^pd^{-\beta}.
\]
On the left we integrated the error against $e^{-(2\beta-\eta)s}ds$ and used $R\asymp1$ at restart. These estimates
follow first with bounded clocks and gaps bounded away from zero, then by Fatou on finite stops
before landing.

At the first hit of $cr^{-\beta}$ by $F$ before or at the cutoff, multiply by $(Z_{\sigma}/K)^{p}$ to bound the
probability of subsequent success. This gives $C(L/K)^{p}(r/d)^{\beta}$. Including the exceptional stop and
the probability of reaching $L$ first, the desired probability is at most
\[
  Ce^{-c\ell^2}+C(Z_0/L)^p(L/K)^p\Big[(N/L)^2+(r/d)^\beta\Big],
\]
where $Z_{0}$ is the original initial value. Since $\beta<2$, $N/L=\ell^{4}/d_{\ast}$ and $r\ge1$, this proves \eqref{eq:8.5}.

For \eqref{eq:ordinary-hit} take $x>0$ by reflection. Keep the same $\beta$
and choose a new exponent $q_0\in(\beta,8/\kappa-1)$, which is possible
by the choice of $\beta$ above. Use the right-hand test with $H^{q_0}$
in place of $H^q$ from time zero, with passive mark $x/2$ in place of
the second force point, $Y=g_t(x/2)-U_t$, $b=0$ and no weight $Z^p$.
Since $2\beta-2q_0<0$, the drift is maximized at $R=1$, where it is
$\eta+q_0[-4+\kappa(q_0+1)/2]<0$ for small $\eta$. Since $\Delta_0=x/2$,
optional stopping at $cr^{-\beta}$ gives the bound for $r<x/16$, which suffices.
\end{proof}

\subsection{The conditional field and the enclosing arc}\label{sec:8.3}
Let $m_{N}$ be harmonic with successive real
boundary values
\[
  -\lambda,\quad\lambda,\quad (1+N)\lambda,\quad -\lambda(1+u)
\]
on the intervals cut out by $-D,-D/2,D$. Couple $\Gamma$ to $h^{0}+m_{N}$ by \cite[Theorem 1.1]{MS}. We now
condition on the stopped line itself.

\begin{lemma}\label{lem:restriction}
Let $P$ be a stopped prefix before $\zeta$, with $\Omega=\mathbb{H}\setminus P$. Suppose $d>2D$ and $\operatorname{dist}(d,P)\ge r$,
where $0<r\le d/4$. On $B^{+}(d,r/2)$ the conditional field $H$ has the law
\[
  h_\Omega^0-\lambda-\delta+\mu_P,\qquad |\mu_P(z)|\le C(1+N)\frac{\operatorname{Im} z}{r}.
\]
Here $h^{0}_{\Omega}$ is a zero-boundary GFF in $\Omega$. For every event $E$ of the centered field restricted to
$B^{+}(d,r/4)$,
\begin{equation}\label{eq:8.7}
  \mathbb{P}(h_\Omega^0\in E)\le C\,\mathbb{P}(h^0\in E)
\end{equation}
with an absolute constant, independent of $P$ and the event. These assertions hold for almost every
stopped prefix on the stated localization.
\end{lemma}

\begin{proof}
Write $g$ for its mapping-out function. The conditional mean of $h^{0}$ is
\[
  \mu_P=m_{N,P}\circ g-m_N-\chi\arg g',
\]
where $m_{N,P}$ is the bounded chart mean, with the transported old heights and the two new bank
values. The first difference is harmonic, bounded by $C(1+N)$, and zero on the real diameter
of $B^{+}(d,r)$. Odd reflection gives the asserted estimate for this difference. The map $g$ extends
univalently across this diameter by reflection. The derivative lift is zero there since this interval
is connected to positive infinity along the unswallowed real ray. The pre-Schwarzian bound
$|g''/g'|\le C/r$ on $B(d,r/2)$ and vertical integration give the remaining estimate.

For \eqref{eq:8.7} use the domain Markov decomposition $h^{0}=h^{0}_{\Omega}+\psi$ inside $\Omega$ for the now deterministic
domain. The harmonic part $\psi$ is independent. Its covariance is $G_{\mathbb{H}}-G_{\Omega}$. After translation and
scaling take $d=0,r=1$ in this covariance argument. The point variances of $\psi$ are bounded on
$B^{+}(0,3/4)$ since the Green difference is bounded on the diagonal there by $G_{\mathbb{H}}-G_{B^{+}(0,1)}$. This
last difference extends smoothly through the base away from the corners, by reflection or the
half-disk Green formula. Both variables of the covariance extend oddly there, so $\psi$ has a harmonic
odd extension on the smaller disk. Interior derivative estimates give a bounded expected Dirichlet
energy for $\xi\psi$, with $\xi$ a fixed cutoff equal to one on $B(0,1/4)$ and supported in $B(0,1/2)$. In the
original coordinates, by scale invariance,
\[
  v=\xi\psi\in\dot H_0^1(\Omega),\qquad \mathbb{E}\|v\|_\nabla^2\le C,\qquad \mathbb{E}v=0.
\]
Use the normalization $\Vert v\Vert^{2}_{\nabla}=(2\pi)^{-1}\int|\nabla v|^{2}$. The restriction of $h^{0}_{\Omega}+v$ has the full half-plane
law. Its mixture density on the entire $\Omega$-field space with respect to $h^{0}_{\Omega}$ is
\[
  \mathbb{E}_v\exp\{W_\Omega(v)-\tfrac12\|v\|_\nabla^2\}\ \ge\ \exp\{-\tfrac12\mathbb{E}_v\|v\|_\nabla^2\}\ \ge\ e^{-C/2}.
\]
Here $W_{\Omega}$ is the isonormal coordinate of the centered field. Jensen applies because $\mathbb{E}_{v}W_{\Omega}(v)=0$
in Gaussian $L^{2}$, by independence and the energy bound. Integrate over $E$ to obtain \eqref{eq:8.7}.
\end{proof}

The same conclusion holds for a real target $x<-2D$ with $r\le|x|/4$. The derivative argument
vanishes there by continuation from negative infinity along the unswallowed real ray. The rest of
the proof is identical. We will use the domination in \eqref{eq:8.7} for a whole family of tests at once, so
that the constant is paid only once.

\subsubsection*{Enclosing the starting interval}
The auxiliary event has to control all possible starting points of
the smooth trajectory. For this we need a geometric consequence of failure to reach the prescribed
gap. Here $N=\log M$ and $K=M/(\log M)^{3}$.

We show that except with probability $Ce^{-cN^{2}}$ the completed auxiliary arc and its real closing
segment enclose $I=[-1,1]+i$, with positive clearance of $I$ from the arc. At times before $\zeta$ let $w_{t}$
be the harmonic measure of the slit from $i$. Stop at the first $w_{t}=w_{\ast}$, a small constant. Before
this stop $i$ stays at distance at least a fixed constant from the slit, by Beurling. A hit of $I$ forces
this stop, since any connected arc from $-D$ to $I$ has harmonic measure bounded below from $i$. For
instance, Brownian motion from $i$ has a fixed positive chance to form a circuit in $\mathbb{H}$ around a thin
rectangular neighborhood of $I$ in $\mathbb{H}$, and must then meet such an arc. If $i$ lies outside the final
loop, Brownian motion from $i$ exiting $\mathbb{H}$ on $[-D,D]$ must cross the arc. In that case $w_{t}$ exceeds $w_{\ast}$
before $\zeta$, by monotone convergence and zero hitting probability of a specified endpoint. Harmonic
measure is continuous before collision, for example by the Loewner real endpoint formula.

We justify the bound on the lifted angle at this stop. On the slit domain compare
\[
  f_t(z)=\frac{g_t(z)-g_t(i)}{g_t(z)-\overline{g_t(i)}},\qquad f_0(z)=\frac{z-i}{z+i}.
\]
At an old real point $x$ the arguments on the circle measured from infinity differ modulo $2\pi$ by at
most $2\pi w_{t}$. Indeed the exit probabilities on corresponding rays differ only on paths that hit the
slit. On the slit the absolute difference of the maps is at most two. The harmonic extension bound
for $|f_{t}-f_{0}|$ and Harnack on a fixed disk about $i$ yield $|f'_{t}(i)-f'_{0}(i)|\le Cw_{t}$ by Cauchy's estimate.
Since $f'_{t}(i)/f'_{0}(i)=g'_{t}(i)/\operatorname{Im}g_{t}(i)$, continuity from time zero bounds the real lift of $\arg g'_{t}(i)$ by a
constant for $w_{t}\le w_{\ast}$.

At time zero the mean at $i$ is at least $(1+N)\lambda-C(1+N)/D$. At the stop the chart mean is
at most $(1+N)\lambda-N\lambda w_{\ast}$ because the two banks have heights $\pm\lambda$. Choose $w_{\ast}$ first, then $D$ large.
The physical conditional mean thus drops by at least $cN$ for large $N$. Test a fixed small radial
probability probe about $i$ in the common clearance disk. Until the stop its conditional mean is
the value at $i$, and the loss of conditional variance is bounded by the original probe variance.
Conditioning the exponential of this Gaussian observation gives the bound $Ce^{-cN^{2}}$ for the stop.
More explicitly, for the mean increment $\Delta$ and variance loss $v$, the conditional Gaussian identity
gives expectation one for $\exp(-t\Delta-t^{2}v/2)$ at localized stopping times. Optimize over $t>0$, first
cutting off strictly before $\zeta$ and then exhausting the event of a stop before $\zeta$.

\par
\noindent\textit{Stopping before landing.}
On $\{T_{K}=\infty\}$, \eqref{eq:8.3} puts the entire arc in $B(0,M/2)$ except with
probability $Ce^{-c\ell^{2}}$. On this containment and enclosure event, retain a prefix ending strictly before
landing, so near the landing point that one can close the prefix inside a small neighborhood of
that point and then along the axis. More precisely, choose a small disk about the landing point to
the right of $I$, below height $1/2$ in $\mathbb{H}$. Run the prefix into a concentric disk of half its radius.

The disk can be chosen so that its first visit comes during a terminal portion confined to a
slightly larger neighborhood disjoint from $I$ and below height $1/2$, by simplicity and compactness.
All these requirements can be imposed with strict margins, using rational disks centered on the
real line and a rational prefix time. Any sufficiently close simple approximation starting at $-D$
and otherwise in $\mathbb{H}$ has a first visit to this disk. Cut there and close radially to the real center,
then along the real axis. This is a Jordan loop. Its index at $I$ is $-1$ by the homotopy
in Section~\ref{sec:7.3}. Indeed the first visit is possible only near the terminal part
of the prescribed arc, and the two ways of closing there are homotopic away from $I$.
The radial segment stays below height $1/2$.

\section{Passage estimates in conformal coordinates}\label{sec:9}

A single comparison must work for all possible starting points and for a small
error in the tangent. We give the three estimates used in Section~\ref{sec:10}
together. The key is to keep the center and radius of each convolution fixed
in physical coordinates.

\subsection{Three passage tests}\label{sec:tests}
Retain $u,p,g$ from Section~\ref{sec:8.1} and $H_{0}=-\lambda-\delta$.
Let $f$ be univalent on $\mathbb{H}$ with $f(i)=0$, $f'(i)=1$, let $X$ be a zero-boundary GFF, and use
physical radius $e$. On the region of interior smoothing disks set
\[
  k_z(w)=\rho_e(f(z)-f(w))|f'(w)|^2,\qquad L(z)=H_0+\langle X,k_z\rangle.
\]
The kernel is nonnegative of mass one. Here $L$ is in the angle-zero convention,
so the input at direction $\theta$ is $L-c_\theta$. For an oriented simple regular $C^{2}$ arc $\alpha$ with continuous
real tangent lift $\vartheta_\alpha$, measure the error in field units by requiring
\begin{equation}\label{eq:9.4}
  \sup_{s\in[0,1]}|\chi(\vartheta_\alpha(\alpha(s))-\theta)-(L(\alpha(s))-c_\theta)|<a.
\end{equation}
Equivalently, the expression inside the absolute value is
$\chi(\vartheta_\alpha(\alpha(s))-\pi/2)-L(\alpha(s))$. Use any regular parametrization on $[0,1]$. Let $A^{a}_{0}(m)$ be existence of such an arc from $[-1,1]+i$,
with $\vartheta_\alpha(\alpha(0))\in(0,\pi)$, staying strictly above height one after its start through its first hit of $\partial B(0,m)$.
The principal lift is required of the actual arc. Write $A^{a}_{x}(m)$ for the translated test about $x$. At
height $s$ about $x$ we use $z\mapsto x+sz$ and normalize the physical map by subtracting $F(x+is)$ and
dividing by $sF'(x+is)$. Radiality gives the same formula with radius $\varepsilon/(s|F'(x+is)|)$, and the
chart tangent lift is unchanged by the positive rescaling of chart coordinates.

Let $C^{a}(t,w)$ denote existence of a traversal in either direction of $[0,w]\times[t,1]$ between the
vertical sides, with \eqref{eq:9.4} interpreted using distance modulo $2\pi\chi$. There is no starting lift condition
for this test. Both events are open in the continuous function $L$ on the compact test region. For
each fixed geometrically admissible arc and lift the strict inequality defines an open set, and we
take their union. Thus the events are measurable on the field restrictions to the smoothing collars.

Let $M$ be a large power of two and put $P=(\log M)^{4}$. In units of the launch height define
\[
  \mathcal{F}_x^a(T)=\bigcap_{\substack{16P\le r\le T\\ r\ \mathrm{dyadic}}}\ \bigcup_{\substack{z\in x+\mathbb{Z}\\ |z-x|\le r}} A_z^a(r/P),\qquad 1\le T\le M.
\]
Here the launch at each distance may be witnessed by a different arc. This lets
us retain just the inner tests when conditioning on an outer comparison.

\begin{proposition}[Uniform passage estimates]\label{prop:passages}
For some $a_0>0$, $a_\ast=a_0/2$ and $\alpha_\ast>1$ we have
\begin{align}
 \limsup_{e\downarrow0}\sup_f\mathbb P(A_0^{a_0}(m))
 &\le C(1+\log m)^C m^{-p},\label{eq:9.6}\\
 \sup_{0<t<1}\limsup_{e\downarrow0}\sup_f\mathbb P(C^{a_0}(t,w))
 &\le C e^{-cw},\label{eq:9.7}\\
 \limsup_{e\downarrow0}\sup_f\mathbb P(\mathcal F_x^{a_\ast}(M))
 &\le C(\log M)^C M^{-\alpha_\ast}.\label{eq:localized}
\end{align}
Here $m,M$ are sufficiently large, $w\ge1$, and charts are normalized at
the test center. For any fixed finite list of ratios the estimates hold with
enlarged constants at all sufficiently small normalized radii.
\end{proposition}

\subsection{One comparison in physical coordinates}\label{sec:contact}
Take any sequence of normalized $f_j$ and $e_j\downarrow0$. By compactness
pass to $f_j\to f$ locally uniformly. For both \eqref{eq:9.6} and \eqref{eq:9.7}
we use an auxiliary line of $X+m_\ast$ from a real point $q$ with ordinary
boundary values near $q$. We need smooth passages along its prefixes before
landing, with a prescribed tangent at \emph{every} possible contact in a fixed
compact $K\Subset\mathbb H$. The chart need not extend through $q$.

\subsubsection*{Making a straight patch}
We first choose $F_k\to f$ locally uniformly, mapping onto bounded Jordan
domains in horizontal upper half-planes and agreeing with those half-planes
near $F_k(q)$, with $F_k'(q)>0$. In disk coordinates taking $i$ to zero, use radial
contractions, writing $l_k$ for the induced self-maps of $\mathbb H$
with contraction ratios increasing to one. The domains $f(l_k(\mathbb H))$
have analytic boundaries. From $f(l_k(q))$ attach a thin exterior tube ending
vertically with a flat base on a horizontal line strictly below the domain.
Use a smooth simple centerline above this line except at its endpoint, transverse
at the start, and overlap a small cap there.

As the width tends to zero the normalized maps (value and derivative argument
at $i$ fixed) converge to $f\circ l_k$ by kernel convergence. The preimage of
the base midpoint tends to $q$. Indeed on unchanged closed boundary subarcs
away from the attachment the inverse disk maps converge by reflection. Their
moduli in a common thin interior collar exceed $1/2$, since the images of the
closed half-radius disk stay away. Bracket the attachment by such subarcs and
use cyclic order. Precompose by an automorphism fixing $i$ tending to the
identity to put this preimage at $q$, then choose widths diagonally.

\subsubsection*{A common field on interior disks}
For the image domains of $f_j,F_k,f$ use one isonormal process $W$ on planar
vector fields with inner product $(2\pi)^{-1}\int u\cdot v$. In domain $A$ set
$(X_A,\phi)=W(\nabla G_A\phi)$, extending gradients by zero. The Dirichlet
identity gives the correct law. Pairings with $-\Delta\phi$ agree on common
open sets, so the physical differences are harmonic there.

For a fixed compact interior test the gradients converge strongly. Indeed the
inverse maps give convergence of the Green kernels including their regular
parts at the diagonal, hence convergence of the squared norms $\int\phi G_A\phi$.
Any weak limit agrees in the limiting domain with its Green gradient, accounting
for the entire norm. Translated radial probes on a common compact collar now
give locally smooth convergence of the harmonic differences in probability
by integration and interior estimates. Chart pullbacks converge in probability
as distributions too, since the transformed tests converge smoothly with common
compact support. Use tightness from the common pullback law and countably many
separating tests.

Write $X_j^{\rm ph},\widetilde X_k^{\rm ph}$ for the physical fields and
$X_j,\widetilde X_k,X$ for the three chart fields. By Lusin approximation
the same convergence in probability holds for any fixed measurable function
of the pullbacks, in particular the auxiliary lines on rational pre-landing
prefixes and the indicator of $S_0(m)$ when using Section~\ref{sec:8.2}.
Pass to subsequences giving almost sure convergence.

\subsubsection*{The contact formula}
For each fixed $k$ use the physical input
\[
 \widetilde X_k^{\rm ph}+(m_\ast+\chi\arg F_k')\circ F_k^{-1},
 \qquad\arg F_k'(q)=0.
\]
Along each retained prefix choose a neighborhood with a collar meeting the
boundary only in the straight patch. Complete its restriction by the ordinary
conditional kernel in the supporting half-plane. Local absolute continuity
and determination as in Section~\ref{sec:6.1} identify the stopped canonical
line on the smaller neighborhood. Section~\ref{sec:7.3} therefore gives smooth
passages at radii $e_j$. Use a countable family of collars and a further
subsequence for almost sure approximation at every fixed $k$.

Pull each smooth arc back by $F_k^{-1}$. On a collar of $K$ follow this by
$B_{k,j}=f_j^{-1}\circ F_k$. Extend the latter change to a diffeomorphism by
adding a smooth cutoff times $B_{k,j}-\mathrm{id}$ to the identity. The cutoff
is one on that collar and supported on a larger interior compact. The perturbation
tends to zero in $C^1$, so preimages of $K$ lie in the collar and the root is unchanged.
Write $L_j$ for $L$ formed with $f_j,X_j,e_j$. At $z=B_{k,j}(\xi)\in K$,
$w=f_j(z)$, the continued tangent lift satisfies
\begin{equation}\label{eq:contact}
 \chi(\vartheta_\ast-\pi/2)-L_j(z)
 =m_\ast(\xi)-H_0+(\widetilde X_k^{\rm ph}-X_j^{\rm ph})(w)
   +\chi\arg B_{k,j}'(\xi).
\end{equation}
Indeed pulling back cancels the harmonic derivative argument by radial averaging.
Both convolutions have physical center $w$ and radius $e_j$, so their difference
is the harmonic value. The final argument is the small branch since the
diffeomorphism is close to the identity and fixes a neighborhood of the root.
Thus the right side equals $m_\ast(z)-H_0+o(1)$ uniformly on $K$. First take
$k$ large for the desired geometry and error, then $j$ large at that fixed $k$
for the smooth passage.

\subsection{Vertical and horizontal passages}\label{sec:passages}
\subsubsection*{Which excursions have principal lift?}
Consider a simple smooth arc starting with principal ascending lift and
staying strictly above its initial height. At a higher regular level $l$,
close each completed excursion above $l$ along its horizontal base.
By simplicity the resulting pockets are disjoint or nested. A new excursion
starting outside all earlier base intervals has principal lift. Indeed follow
the argument of the chord to a point just after its start, as in
Section~\ref{sec:6.3}. Between excursions this argument is principal and
each earlier closed pocket has index zero about the point. The argument
also applies to an unfinished final ascent. An excursion starting inside a base interval
remains in that pocket until return. Following a vertical ray up to the
outermost enclosing arc thus gives a principal ascent reaching at least
the same height at the same abscissa. There are finitely many crossings
on a compact arc at a regular level.

\begin{proof}[Proof of \eqref{eq:9.6} and \eqref{eq:9.7}]
For the vertical test take the auxiliary field of Section~\ref{sec:8.3}, using
the very same centered field as in $L$. We need the stronger joint bound
\begin{equation}\label{eq:9.5}
 \limsup_{e\downarrow0}\sup_f\mathbb P(A_0^{a_0}(m)\cap S_0(m)^c)\le C_Dm^{-D}
 \qquad(D>0).
\end{equation}
Apply Section~\ref{sec:contact} to a sequence realizing the upper limit.
On $S_{0}(m)^{c}(X)$, outside an event of probability at most $C_{D}m^{-D}$, the enclosure of Section~\ref{sec:8.3} has
a pre-landing witness. Its close simple approximations can be closed below height $1/2$ and along
the axis into a clockwise loop in $B(0,3m/4)$ containing the starting interval in its interior. Put
On $K=\{|z|\le m,\operatorname{Im}z\ge1\}$ we have $m_N-H_0\ge g$ by the
minimum principle. By \eqref{eq:contact}, taking $a_0\le g/4$ ensures at
every possible contact with any arc $\alpha$ satisfying \eqref{eq:9.4} that
\begin{equation}\label{eq:9.8}
  \chi(\vartheta_*-\vartheta_\alpha)\ge g/2.
\end{equation}

Given an attempted ascent, raise its base to a regular level just above one. Its first crossing
there is still principal and the remaining arc stays strictly above that level, by strict initial ascent
and compactness away from the start. The new base point remains inside the loop. Take the
outermost comparison excursion above the level spanning this point.

To justify this choice, close each comparison excursion above the level along its base. There
are finitely many at a regular level, and simplicity makes their pockets disjoint or nested. Above
the level their indices sum to the index of the original loop, since the remaining portions close
below the level. Just above the new start this index is $-1$, so a spanning pocket exists. At a point
just inside its outermost boundary arc, clear of the smaller pockets, only that outermost pocket
contributes. The whole loop has index either zero or $-1$ there, so the pocket is clockwise and
its arc runs from left to right. Its starting point cannot lie in any earlier base interval, since the
earlier pocket would contain it. Thus its ascending lift is principal.

The candidate starts inside its pocket and must meet it before exiting $B(0,m)$. At the first
contact, close the candidate and reversed comparison prefix along the base. The positively oriented
loop has total turn excluding the meeting corner equal to $\pi+\vartheta_\alpha-\vartheta_{\ast}$. The meeting corner adds at
most $\pi$, also at tangency by polygonal approximation. This contradicts \eqref{eq:9.8}. The comparison
and its error bound were fixed before choosing the attempted ascent.

Thus the upper limit of the joint indicators is bounded almost surely by the exceptional enclosure
indicator. Reverse Fatou proves \eqref{eq:9.5} for the arbitrary sequence, hence uniformly in $f$. Adding
\eqref{eq:8.4} gives \eqref{eq:9.6}.

\par\smallskip
\noindent\textit{A descending comparison.}
For $a\in\mathbb{R}$ let $m_{a}$ have successive real boundary data
\[
  -\lambda\quad(x<0),\qquad \lambda\quad(0<x<1),\qquad a\quad(x>1)
\]
and be bounded harmonic in $\mathbb{H}$. Let $X$ be the zero-boundary GFF in the chart. Use the angle-zero
flow line of $X+m_{a}$ from zero stopped upon its first return to the real line. Its single right force
at 1 has weight $\varrho=a/\lambda-1$. The interval we use is
\begin{equation}\label{eq:9.1}
  I=(-\lambda-\pi\chi,\ \lambda-\pi\chi)\quad\Longleftrightarrow\quad\kappa/2-4<\varrho<\kappa/2-2.
\end{equation}
In this range the curve first hits the real line at a point of $(1,\infty)$ almost surely. This is the
interior-of-the-opposite-side case of \cite[Lemma 4.3 and its proof, with reflection]{MS}, with continuity
up to the hit as in \cite[Section 7]{MS}. Equivalently, $z\mapsto-\log(1-z)$ takes the landing ray to the
upper side of the strip of height $\pi$. The upper boundary height in that chart is $a+\pi\chi\in(-\lambda,\lambda)$.
The lower boundary has ordinary starting data. Only prefixes strictly before the hit are used for
approximation.

Take $0<b<\min(\delta,\pi\chi-\delta)$ and $a=H_0+\varsigma b$ for
$\varsigma=\pm1$. Put $d_b=\min(b,\pi\chi-b)$ and reduce $a_0$ to at most
$d_b/8$. Near the landing point $|m_a-a|<d_b/8$. By countable exhaustion
some fixed rational rectangle over $(1,\infty)$ with this property contains
a terminal subarc starting above a fixed positive height with positive probability.
Translate and dilate the rectangle, root and force point together so that the
subarc starts above height two. Enlarge the column if needed to a common
width $W$ for both signs. The success probability $p_\ast>0$ is independent
of the bottom $t$.

For fixed $t$ retain a prefix down to below $t/2$ before landing.
Section~\ref{sec:contact} gives a descending passage from above one to below $t$
strictly inside the column. By \eqref{eq:contact}, at any contact the angle
difference $\chi(\vartheta_\ast-\vartheta_\alpha)$ modulo $2\pi\chi$ is within
$d_b/8+o(1)+a_0<d_b$ of $\varsigma b$. Hence the determinant of the traversal
and comparison tangents has sign $\varsigma$. By deformation to straight
segments the algebraic intersection of a left-to-right traversal with a
descending passage is $-1$, and for the reverse traversal it is $+1$.
The positive sign therefore blocks the first direction and the negative sign
blocks the second.

For either direction the subsequence argument bounds the single-column
traversal probability by $1-p_\ast/2$ at sufficiently small radius.
Only the traversal event needs to be local. Its smoothing supports lie in
the enlarged column of Section~\ref{sec:3.3} by distortion at fixed $t$.
Place separated columns across the rectangle and apply \eqref{eq:9.2}
to these events. Sum over the two directions to obtain \eqref{eq:9.7}.
\end{proof}

\subsection{Localizing the starting interval of an ascent}\label{sec:localized}
\begin{proof}[Proof of \eqref{eq:localized}]
A conditional mean $\mu$ bounded by $\Delta$ on the kernel supports gives
\begin{equation}\label{eq:9.9}
 A_x^a(m;X+\mu)\subseteq A_x^{a+\Delta}(m;X).
\end{equation}
This follows from positivity and mass one, simultaneously for all tests.
Each conditioning spends a little tolerance and gains $p-1$ in the exponent
until we pass one. Put
\[
  b_0=0,\qquad b_{j+1}=p-1+\min\{b_j,1\}.
\]
Let $J$ be the first index with $b_{J}>1$, and put $\Delta=a_{0}/(2J)$ and $a_{j}=a_{0}-j\Delta$. We prove by
induction that
\begin{equation}\label{eq:9.10}
  \mathbb{P}(\mathcal{F}_x^{a_j}(T))\le C_j(\log M)^{C_j}T^{-b_j},\qquad 1\le T\le M.
\end{equation}
The case $j=0$ is immediate. In the induction step write $b=b_{j}\le1$. Below, $\lesssim$ allows powers of
$\log M$. We may assume $T>(\log M)^{12}$.

Take the largest dyadic $r\le T$ and set $m=r/P$. For each possible center $z$ of this outer test,
replace the passage by $S_{z}(m)$ using \eqref{eq:9.5}. The total error is $O_{D}(Tm^{-D})$, negligible for large $D$
since $m\ge T^{2/3}/2$. On $S_{z}$ reveal the stopped line $P_{z}$. Write $d=|x-z|$. Bounded $d$ costs at most
$C(\log m)^{C}m^{-p}$ per center by \eqref{eq:8.4}. For larger $d$ let
\[
  R=\min\{d/4,\operatorname{dist}(x,P_z)\},\qquad R_1=\max(1,R).
\]
The key consequence of Proposition~\ref{prop:approach} is the inverse moment bound
\begin{equation}\label{eq:9.11}
  \mathbb{E}[\mathbf{1}_{S_z}R_1^{-b}]\lesssim m^{-p}d^{-b},
\end{equation}
with the integrand understood as zero off $S_{z}$. Indeed $d\le Pm\le m^{2}$, so replacing $d_{\ast}$ by $d$ in \eqref{eq:8.5}
costs at most $(2P)^{\beta}$. Each dyadic range $l\le R_{1}<2l$ contributes at most a logarithmic factor
times $m^{-p}d^{-b}(l/d)^{\beta-b}$, using \eqref{eq:8.4} at the cap. The sum is geometric since $\beta>1\ge b$.

It remains to see why the inner tests cost $R^{-b}_{1}$ given $P_{z}$. For $R<1$ this is trivial. Otherwise
keep only tests through $T'=c_{\Delta}R/(1+\log m)$. Their smoothing supports lie in $B^{+}(x,3T')$. By
Lemma~\ref{lem:restriction} and its left-hand variant, on $B^{+}(x,R/4)$ the conditional field is $Y+\mu$, where the law of
$Y$ is dominated by a constant times the original centered law and $|\mu(w)|\le C(1+\log m)\operatorname{Im}w/R$.
Choose $c_{\Delta}$ so that $3T'\le R/4$ and $|\mu|\le\Delta$ on the supports. Thus \eqref{eq:9.9} and domination applied
once to the whole family give
\[
  \mathbb{P}(\mathcal{F}_x^{a_{j+1}}(T')\mid P_z)\le C\,\mathbb{P}_{\mathrm{fresh}}(\mathcal{F}_x^{a_j}(T'))\lesssim R_1^{-b}.
\]
Here $T'$ is fixed after conditioning and the fresh field has the original law. For $T'<1$ use the
trivial bound with the logarithmic loss. At fixed $M$ there are only finitely many dyadic test
families, and recentering the normalized charts on these boxes costs bounded distortion. All radius
thresholds can therefore be chosen in advance.

Averaging by \eqref{eq:9.11} and summing over centers gives
\[
  \mathbb{P}(\mathcal{F}_x^{a_{j+1}}(T))\lesssim T^{-p}\sum_{d=0}^{\lfloor T\rfloor}(1+d)^{-b}\lesssim T^{-(p-1+b)}.
\]
This proves \eqref{eq:9.10}. Take $T=M$ and $j=J$.
\end{proof}

\section{From one passage to successive record heights}\label{sec:10}

An excursion can cross the same level many times. We record only its first visits to increasing
heights. At each step we will either locate the next ascent near the last record or exhibit a long
horizontal crossing below a height ceiling. We first bound the cost of the horizontal alternative,
including paths that dip back to the bottom. We then group overlapping tests by depth of
subdivision and sum over the possible record locations in Proposition~\ref{prop:records}.

\subsection{Horizontal travel below a record height}\label{sec:10.1}
Consider the prefix from the original principal
ascent up to a specified time. Assume its horizontal projection covers the interval being tested
and every visit above that interval has height at most $T$. At each stage of the recursion we impose
this upper bound only over the current interval.

Here $h_{n}$ denotes any positive bottom height and $T\ge h_{n}$. The witnessing arc is simple and
regular with a continuous real lift in $(0,\pi)$ at its initial ascent from $h_{n}$. It stays strictly above
$h_{n}$ thereafter. We use \eqref{eq:9.4} with tolerance $a_{\ast}$ on the portions in the tested columns and their
enlarged observation boxes. We assume throughout that the normalized radii on the boxes are
below the thresholds for the fixed ratios in use.

\subsubsection*{A local alternative}
Fix $W$ large, and then an integer $K$ much larger than $W$. Fix $0<\xi<1-1/p$.
Take a column of width $6WT$ and set
\[
  l=T/(2K),\qquad D_0=K^\xi,\qquad T'=T/D_0.
\]
Use the tests of Proposition~\ref{prop:passages} at tolerance $a_{\ast}$ and mark the column if either of the following occurs.
\begin{enumerate}
\item
There is a horizontal traversal in either direction of one of its six consecutive subcolumns
of width $WT$, within $[l,T]$.
\item
Some principal ascent from height $l$ in the column reaches distance $K^{1-\xi}l$ from the center
of its starting interval. Use a grid of intervals of radius $l$ covering the column.
\end{enumerate}
There are $O(WK)$ possible starting intervals. By \eqref{eq:9.6} and \eqref{eq:9.7} the sum of the probability bounds
is
\begin{equation}\label{eq:10.1}
  6Ce^{-cW}+CW(\log K)^C K^{1-p(1-\xi)}.
\end{equation}
It can be made as small as desired.

If the column is unmarked, every visit to its middle third by this prefix has height below $T'$.
Otherwise the lift argument of Section~\ref{sec:passages} finds a principal excursion above $l$ with a high point at the
same abscissa. If its start is outside the column, reaching this abscissa above $l$ traverses a full
subcolumn and triggers the first mark. If its start is inside, it reaches height at least $T'=2K^{1-\xi}l$
and triggers the second. This reasoning uses the height restriction over the entire column, even
for visits earlier than the traversal under study. If $l\le h_{n}$ the projection condition alone forces the
first mark, by taking a subpath between two sides. Thus the procedure stops before arbitrarily
small heights.

In the middle third of an unmarked column place $b_{0}=\lfloor D_{0}/10\rfloor\ge4$ deterministic children of
width $6WT'$ at height $T'$, separated by gaps at least $10T'$. The projection condition holds for
every child. The marks are observable in the columns enlarged by $T$ on either side and between
heights $l/2$ and $2T$. This follows from the passage radius $K^{1-\xi}l=T'/2$ and the small smoothing
collars.

\subsection{The cost of successive subdivisions}\label{sec:10.2}
Start with $J$ such columns at height $T$, separated
by at least $10T$, whose intervals are covered by the projection of a prefix satisfying the height
restriction. Branch all unmarked columns, and stop at the first generation $k$ at which at least half
the active columns are marked. At this stage there are at least
\[
  J(b_0/2)^k
\]
active columns. Let $H(T,J,k)$ denote the event that this test stops at $k$, on the specified
deterministic forest. The event is measurable between heights $T/(4KD^{k}_{0})$ and $2T$. At the final
generation all potential columns are horizontally separated. For a fixed branching pattern with $n_{k}$
active final columns, the probability that half of them are marked is bounded by $2^{n_{k}}\eta^{n_{k}/(2q_{0})}$ if
\eqref{eq:10.1} is at most $\eta$. Earlier generations need no probability estimate. The total number of nodes
up to generation $k$ is at most $2n_{k}$ by the growth factor $b_{0}/2$. Encoding mark bits in breadth-first
order bounds the number of possible patterns by $2^{2n_{k}+1}$ for fixed $n_{k}$. Taking $\eta$ small enough,
summing gives
\begin{equation}\label{eq:10.2}
  \mathbb{P}(H(T,J,k))\le C\exp(-cJ2^k).
\end{equation}
We use only generations down to the first with $l\le h_{n}$, inclusive. Its $l$ is bounded below by a
fixed multiple of $h_{n}$ whenever the initial $T\ge h_{n}$. Thus all estimates use fixed ratios at admissible
observation heights.

\subsection{Record heights and the sum over itineraries}\label{sec:10.3}
Let $E(h_{n},Y,A)$ be the event that a
simple regular arc as in Section~\ref{sec:tests} starts with principal ascending lift at height $h_{n}$, stays strictly
above it through the first hit of height $Y$ and remains in a prescribed horizontal interval of length
$2A$. Require \eqref{eq:9.4} with tolerance $a_{\ast}$ along the arc. We use $Y>4h_{n}$.

\begin{proposition}\label{prop:records}
There is a fixed $B>1$ such that, with $N_{\ast}=\lfloor\log_{B}(Y/(4h_{n}))\rfloor$,
\[
  \mathbb{P}(E(h_n,Y,A))\le C(1+A/Y)\,2^{-N_*}.
\]
It suffices to control the normalized smoothing radii on the observation boxes of the proof. These
have chart heights between $ch_{n}$ and $CY$ and abscissae within $CY$ of the prescribed interval. The
required smallness and the constants depend only on the fixed data. For horizontal travel with a
given height ceiling we use \eqref{eq:10.2} separately, requiring \eqref{eq:9.4} only in the indicated columns and
their collars.
\end{proposition}

\begin{proof}
Choose $L$ a large fixed power of two and $B=LM$, where $M$ is a sufficiently large power of
two. Use
\[
  s_0\in[2h_n,4h_n],\qquad s_j=B^j s_0,\qquad N=\lfloor\log_B(Y/s_0)\rfloor.
\]
We take $s_{0}$ uniform in this interval independently of the field to ensure regular levels. For any one
witnessing arc, almost every choice makes all $s_{j}$ and the countably many test levels below regular
by the one-dimensional Sard theorem. This is enough even for existence of an arc. For each field
admitting any witness, the union of the discrete certificate events below holds for almost every
choice, as is seen by fixing one witness for that field. Integrate this inclusion over the auxiliary
choice. Level and grid events can be read as universally measurable events by projection from the
arc description with the strict tolerance in \eqref{eq:9.4}.

Let $x_{j}$ be the first-hit abscissa of $s_{j}$, and $y_{j}$ its nearest multiple of $s_{j}$. Set
\[
  m_j=\lfloor|y_{j+1}-y_j|/s_{j+1}\rfloor.
\]
We sum over the rounded successive locations $y_{j}$. In units of $s_{j}$ about $y_{j}$, consider $\mathcal{F}^{a_{\ast}}_{0}(M)$ of
Section~\ref{sec:tests}. A step is good if this event holds and $m_{j}\le P$. All other steps are bad.

\par\smallskip
\noindent\textit{What a bad step forces.}
If $m_{j}>P$, the prefix ending at the first hit of $s_{j+1}$ has height at most
$T=s_{j+1}$ and covers a horizontal interval of length at least $(m_{j}-2)T$ in the direction of the
displacement from $y_{j}$. After deleting margins of size $T$, fit a deterministic row of columns there
with $J\ge c_{W}m_{j}$.

If $m_{j}\le P$ and the event $\mathcal{F}^{a_{\ast}}_{0}(M)$ fails, take a failing dyadic $r$. Stop at the first hit of
\[
  T=2(r/P)s_j.
\]
This is between $s_{j}$ and $s_{j+1}$. The last ascent from $s_{j}$ before this hit has principal lift. Otherwise
an earlier enclosing excursion would already have reached $T$, by the vertical-ray argument of
Section~\ref{sec:passages}. It stays above $s_{j}$ through the hit and travels more than $(r/P)s_{j}$ vertically. Its
starting point must be at horizontal distance at least $(r-1)s_{j}$ from $y_{j}$, since the grid center in
the definition of $\mathcal{F}^{a_{\ast}}_{0}(M)$ can be chosen within $s_{j}/2$. The projection of the prefix therefore covers
an interval on one side of $y_{j}$ between distances $s_{j}$ and $(r-2)s_{j}$. It contains a deterministic row
with $J\ge c_{W}P$ at height $T$. This argument allows any number of returns before the record.

In either case choose the row by a fixed rule given the rounded itinerary, the direction and,
when needed, $r$. The prefix is bounded in height by $T$ globally. Thus for some depth $k_{j}\ge0$ we
have an event of \eqref{eq:10.2} with probability at most
\begin{equation}\label{eq:10.3}
  C\exp\{-c(P+m_j)2^{k_j}\},\qquad \text{supported in }[s_j/(4KD_0^{k_j}),\,2Bs_j]
\end{equation}
in the vertical coordinate. There are $O(1+\log M)$ choices of direction and radius for a fixed
step. The chosen columns and their descendants are within a fixed multiple of $Y$ of the prescribed
interval, and all heights used are at most a fixed multiple of $Y$.

\par\smallskip
\noindent\textit{Overlaps between bad steps.}
Group the bad indices by their depth $k$. At this depth the observation
band in \eqref{eq:10.3} lies in $[s_{j}B^{-1-k},s_{j}B^{2}]$ for $B$ large compared with $K,D_{0}$. Indices in the same
residue class modulo $k+4$ therefore have bands separated by a factor at least $B$. Apply \eqref{eq:9.3}
within each class, then ordinary H\"older with equal weights across the classes. For the intersection
$E_{k}$ of all requirements at depth $k$ this gives
\[
  \mathbb{P}(E_k)\le\exp\left\{-c\frac{2^k}{k+4}\sum_{j\in\mathcal{B}:\,k_j=k}(P+m_j)\right\},
\]
where $\mathcal{B}$ is the set of bad indices and $P$ is large enough to absorb the constant in \eqref{eq:10.3}. Apply
H\"older once more, now with weights $w_{k}=1/((k+1)(k+2))$ summing to one. Since $2^{k}w_{k}/(k+4)\ge c(1+k)$, we obtain
\begin{equation}\label{eq:10.4}
  \mathbb{P}\Big(\bigcap_k E_k\Big)\le\exp\left\{-c\sum_{j\in\mathcal{B}}(P+m_j+k_j)\right\}.
\end{equation}

\par\smallskip
\noindent\textit{Good steps and summation.}
The good bands $[s_{j}/2,2Ms_{j}]$ are separated by $L/4$. Choose $L$ large
and then $\tau>0$ small so that $\alpha_{\mathrm{eff}}=(1-\tau)\alpha_{\ast}/q(L/4)>1$. By \eqref{eq:localized} and \eqref{eq:9.3}, followed by
H\"older with weights $1-\tau$ for good steps and $\tau$ for \eqref{eq:10.4}, each good step contributes at most
$C(\log M)^{C}M^{-\alpha_{\mathrm{eff}}}$ and each bad step at most $e^{-c\tau(P+m_{j}+k_{j})}$ to the product bound. Good and bad
bands may overlap arbitrarily.

Given $y_{j}$, each $m_{j}$ permits only a bounded number of choices for $y_{j+1}$ on its mesh of size $s_{j+1}$.
On good steps the $O(P+1)$ choices are absorbed into the logarithmic factor. On bad steps the
sum over $m_{j},k_{j}\ge0$ is geometric. Including the direction and radius gives a total weight at most
$C(1+\log M)e^{-c\tau P}$. There are at most $C(1+A/Y)B^{N+1}$ initial locations. Hence
\[
  \mathbb{P}(E(h_n,Y,A))\le CB(1+A/Y)\,\big\{B\,\big[C(\log M)^C M^{-\alpha_{\mathrm{eff}}}+C(1+\log M)e^{-c\tau P}\big]\big\}^N.
\]
Choose $M$ large enough to put the braces below $1/2$. Since $N\ge N_{\ast}$ this proves the result. The
heights in the column recursion stop at a fixed multiple of the bottom by Section~\ref{sec:10.1}, and each
record test has radius at most $Ms_{j}\le Y$ for $j<N$. Thus all collars lie in the claimed range. Only
finitely many ratios were fixed before imposing the small-radius conditions.
\end{proof}

\section{Confinement at a prescribed height}\label{sec:11}

The passage estimates only involve a centered field on a half-plane. We now use them
in the component on one side of a shifted flow line. All comparisons in this section are
made at one reference radius $\varepsilon$. The construction will allow a small error in
the tangent field. Section~\ref{sec:12} determines how much error is allowed near the
real line.

\subsection{The conditional law beside a shifted flow line}\label{sec:11.1}
We now use the field and trajectories of Section~\ref{sec:1.2}.
Take $0<\delta<\pi\chi-|c_\theta|$. Let $\eta^{(\delta)}$ be the angle-zero
flow line of $h+c_\theta+\delta$, with weights $(-d,d)$ at $0^-,0^+$, where
$d=(c_\theta+\delta)/\lambda$. Both are above the boundary-hitting threshold. Let $F:\mathbb{H}\to D$ map onto
the left component of $\mathbb{H}\setminus\eta^{(\delta)}$, taking zero to zero and infinity to infinity, with $F(-1)=-1$. It
extends homeomorphically on the compactified closures and reflects across the negative ray. Fix
$\arg F'=0$ on that ray. Given $\eta^{(\delta)}$, the chart field has law
\begin{equation}\label{eq:11.1}
 (h+c_\theta)\circ F-\chi\arg F'=X+b_\theta,\qquad
 b_\theta(z)=-\lambda+c_\theta-(c_\theta+\delta)\omega(z),\qquad
 \omega(z)=1-\arg z/\pi,
\end{equation}
where $X$ is a zero-boundary GFF on $\mathbb{H}$. The chart data on the old negative ray and the new
positive ray are $-\lambda+c_\theta$ and $-\lambda-\delta$, respectively.

To obtain \eqref{eq:11.1}, apply \cite[Theorem 1.1]{MS} by exhausting the chord. The prefix for $h+c_\theta+\delta$ has
chart value $-\lambda$ on its left bank and $-\lambda+c_\theta+\delta$ on the old negative axis.
Subtract $\delta$ to obtain the heights for $h+c_\theta$. In mapping-out coordinates,
translate the image of $0^{-}$ to zero and dilate so that the image of $-1$ is $-1$. These maps converge
on $D$ to $F^{-1}$, including the derivative lift fixed on the old negative axis.

Indeed reflect the slit domain across the open negative ray, adjoining its
reflection and the ray. The centered and dilated map extends by reflection to
a conformal bijection onto $\mathbb C\setminus[0,\infty)$, taking $-1$ to $-1$
with positive derivative. The kernel of the decreasing doubled domains at
$-1$ is the double of $D$ across that ray. The kernel theorem gives the asserted
convergence with this interior normalization.

In these coordinates the driver tends to positive infinity by the gap estimate
below and $V_t^- -g_t(-1)\le1$. Thus the remaining right-side data vanish in harmonic
measure. Conditional characteristic functions on surviving interior tests and martingale convergence
give \eqref{eq:11.1}. Tests may be localized in countably many deterministic compact sets before the
random coordinate change.

\subsection{Two gaps and the normalized chart}\label{sec:gaps}
We use the same estimate for the two entrance gaps here and under the change of law in Section~\ref{sec:boundary-away}.

\begin{lemma}[Two real points]\label{lem:two-gaps}
Suppose positive gaps $D^\pm$ satisfy
\[
 dD^\pm=\mp\gamma\,dB+(2/D^\pm\mp b)\,dt,\qquad
 2/D^\pm\mp b\ge(\kappa/2+\epsilon)/D^\pm-C/D^\mp
\]
for an adapted drift $b$ and fixed $\epsilon>0$. Start from $D_0^\pm=2\sqrt a$
with $a\ge0$, allowing a positive entrance for $t>0$ if $a=0$.
In time $s=\log(t+a)$ put $X^\pm_s=D_t^\pm/\sqrt{t+a}$ and
$W_s=(X_s^+)^{-2}+(X_s^-)^{-2}$. For some $p,q>0$, uniformly in the starting
time $s$ in this clock, $u\ge0$ and $0<z<1$,
\begin{equation}\label{eq:ray}
 \mathbb P\{\inf_{[s,s+1]}\min(X^+,X^-)\le z\}\le Cz^p,\qquad
 \mathbb E\exp\Big(q\int_s^{s+u} W_v\,dv\Big)\le Ce^{Cu}.
\end{equation}
For $a>0$ the first estimate also holds from the initial time up to a stopping
time in any fixed clock interval, with a constant depending on its length.
\end{lemma}

\begin{proof}
The derivative of $(D^++D^-)^2$ is at least $16$, so $X^++X^-\ge4$.
In the new clock each diffusion coefficient has magnitude $\gamma$, and the
drift has the same lower bound with $D$ replaced by $X$ and $-X^\pm/2$ added.
Fix $0<p<2\epsilon/\kappa$. For $V=1+(X^+)^{-p}+(X^-)^{-p}$ its drift rate $A$
satisfies, for small $c,q>0$,
\[
 A+qWV\le C-cV^{1+2/p}.
\]
Indeed when $x=\min X^\pm<1$ the smaller gap contributes at most
$-p(\epsilon-\kappa p/2)x^{-p-2}+O(x^{-p-1})$ to $A$, the larger
$O(1+x^{-1})$. Elsewhere the upper bound is immediate.

On any unit interval starting at $s$, the drift of $v^{1+p/2}V_{s+v}$,
$0\le v\le1$, is bounded above by a constant, since $C v^{p/2} V-c(v^{p/2}V)^{1+2/p}$ is bounded above.
Localization and Fatou thus bound $\mathbb E V_{s+1}$ independently of the
initial law. For $a>0$ use $A\le C$ from the given start on the first unit.
Stopping $V$ at the first violation gives the first bound, also from the given
start up to any fixed stopped horizon. For the second take expectations of the
nonnegative local supermartingale
$V_{s+u}\exp(q\int_s^{s+u}W_v\,dv-Cu)$.
\end{proof}

\subsubsection*{Control of the old ray}
Include $d=0$, write $G=F^{-1}$, and put $D^-=U-V^-$, $D^+=V^+-U$ and
$D_\ast=D^-+D^+$. Here $D^\pm$ are the unscaled gaps of Lemma~\ref{lem:two-gaps} with
$a=0$ and drift $-d(1/D^-+1/D^+)$, uniformly for $d$ in compact subsets
of $(-(2-\kappa/2),2-\kappa/2)$. Indeed the coefficient of the inverse of
each gap in its own drift is at least $2-|d|>\kappa/2$. By \eqref{eq:ray} on integer clock intervals the
normalized gaps exceed $e^{-|j|/8}$ throughout $[j,j+1]$ for $|j|\ge m$,
except with probability $Ce^{-cm}$. Thus both gaps tend to infinity and
on this event
\begin{equation}\label{eq:raytail}
 \int_{e^m}^\infty (D^-)^{-3}\,dt\le Ce^{-m/8},\qquad
 \int_0^{e^{-m}}(D^-)^{-1}\,dt\le Ce^{-3m/8}.
\end{equation}

Put $Q_t(r)=V_t^--g_t(-r)$ for $0<r\le1$. Real comparison gives
$0<Q_t(r)\le r$, and
\[
 \partial_t\log Q_t(r)=-\frac{2}{D^-(D^-+Q_t(r))},\qquad
 |G(-r)|=\lim_{t\to\infty}\frac{Q_t(r)}{Q_t(1)} .
\]

\par\smallskip
At $t=r^4$, \eqref{eq:raytail} gives $|V_t^-|=2\int_0^t (D_v^-)^{-1}\,dv=O(r^{3/2})$
almost surely, so $Q_t(r)\ge r+V_t^-\ge r/2$ eventually.
Its logarithmic loss up to time one is at most
$2\int_{r^4}^1 (D^-)^{-2}\,dt\le 2\int_{4\log r}^0 W_s\,ds$, bounded by
$C(1+|\log r|)$ eventually on dyadic $r$ by \eqref{eq:ray} and Borel--Cantelli.
After time one the logarithmic loss of the ratio is at most
$2\int_1^\infty (D^-)^{-3}dt<\infty$. Monotonicity between dyadic points gives
\begin{equation}\label{eq:realpower}
 |G(-r)|\ge c_F r^{C},\qquad 0<r\le1 ,
\end{equation}
with deterministic exponent and positive random constant. Only this one-dimensional
bound will be needed for the clearance near a comparison root.

\par\smallskip
\noindent\textit{Exhaustion by small angles.}
Put $d_0=c_\theta/\lambda$. The left components increase to a subdomain
of the left component at $d_0$ as $d\downarrow d_0$ by \cite[Theorem 1.5]{MS}.
After reflection across the negative axis their conformal radii at $-1$
are $4F_d'(-1)$ and are bounded by four. To prove exhaustion it suffices
to prove convergence in law of these radii to the radius at $d_0$.
Indeed, in the ordered coupling equality of the limiting expectations,
kernel convergence and strict domain monotonicity then give exhaustion
along a fixed decreasing sequence. Reflect for the other side.

For this convergence in law alone couple the drivers by the same Brownian
motion. Write $S^{(d)}=V^{+,(d)}-V^{-,(d)}$. The force point equations give
$U^{(d)}=\gamma B-dS^{(d)}/2$. By Section~\ref{sec:4.5} each entrance
image is $1$-Lipschitz in the driver in the supremum norm. Hence
\[
 (1-|d_0|)\|U^{(d)}-U^{(d_0)}\|_{[0,T]}
 \le \tfrac12|d-d_0|\|S^{(d)}\|_{[0,T]} .
\]
Here $|d_0|<a/\lambda<1$. For $d$ sufficiently close to $d_0$ the
driver equation itself is a contraction and the norms on the right
are bounded along the coupling by the same Lipschitz estimate.
The entrance images converge, as do the image and derivative at $-1$
by strict survival. Finally,
\[
 F_d'(-1)=\lim_{t\to\infty}\frac{Q_t(1)}{g_t'(-1)},\qquad
 \partial_t\log\frac{Q_t(1)}{g_t'(-1)}
 =-\frac{2Q_t(1)}{D^-(D^-+Q_t(1))^2}.
\]
The logarithmic tail is uniformly small in probability by \eqref{eq:raytail}
and $Q_t(1)\le1$. This gives the required convergence in law.

\subsubsection*{The part of the chart with a fixed margin}
Write $\Theta_\varepsilon=\theta+h_\varepsilon/\chi$.
At any chart point whose physical smoothing disk lies inside $D$, the chart tangent lift is
$\Theta_\varepsilon(F(z))-\arg F'(z)$, exactly the lift for the pulled-back physical kernel in Section~\ref{sec:tests}. The
derivative term cancels by radial averaging. For $\operatorname{Re}z\ge C_{0}\operatorname{Im}z$ the difference between $b_\theta(z)$ and
$-\lambda-\delta$ is at most $|c_\theta+\delta|/(\pi C_{0})$. We will use the strict-margin estimates only in this region, choosing
$C_{0}$ so large that $|c_\theta+\delta|/(\pi C_{0})<a_{\ast}/4$, with $a_{\ast}$ from Proposition~\ref{prop:records}. On every smoothing support in
this region the actual chart lift satisfies \eqref{eq:9.4} by positivity of the kernel. This lets us use the
estimates of Sections~\ref{sec:9} and \ref{sec:10} even with an additional error
less than $a_\ast/2$ in field units.

\subsection{The tangent lift at an entrance}\label{sec:entrance}
The pocket argument of Section~\ref{sec:passages} still applies to excursions
into $F(\{\operatorname{Im}z>l\})$, even when a candidate has previously
left the chart. Fix a point just after entrance outside all earlier base
intervals. Earlier excursions closed along their bases have index zero about
it. So does any loop outside the upper region, since the point can be joined
to infinity within that region. Thus for the chord-argument calculation we
may replace the past by a reference path from zero below the level in the
chart.

The divided difference $(F(z)-F(w))/(z-w)$ has a continuous logarithm on $\mathbb{H}^{2}$ including the
diagonal. Normalize its argument to vanish on the negative real ray for both variables. At $w=0$
its lift is $\arg F(z)-\arg z$, by first taking $w<0$ and then tending to zero. Along a reference path
in the chart the ordinary chord argument therefore acquires exactly the correction $\arg F'$ on the
diagonal. This proves the assertion with the real normalization of \eqref{eq:11.1}. In particular the last
ascent before the first hit of a higher level is principal, since an earlier surrounding excursion
would already have reached that height.

We also need a version with a ray. In the chart take a simple arc $W$ from $-1$ into $\mathbb{H}$, cut at its
first contact $b_{\ast}+il$ with $\{x+il:x\ge c_{0}\}$, where $b_{\ast}>c_{0}>0$. Append the horizontal ray from the
cut to infinity. Suppose the part at height at most $2l$ before the cut stays either near $-1$ on the
negative side or strictly to the right of $c_{0}$. Assume the approach to the cut is from above, and
the low terminal portion remains strictly to the right of $c_{0}$. Let $E$ be the component above this
crosscut, containing the high half-plane. Then the strip
\[
  \{x>c_0,\ 0<y<l\}
\]
is on the root side provided the initial part is clear of it. In the application the arc before the cut
is disjoint from $\{x\ge0,0<y<l\}$, so the reference path from zero below the ray lies on the root
side.

Suppose the physical candidate avoids $F(W)$ and first enters $F(E)$ through the image of the
ray. It cannot enter through the old real boundary. The closure of $E$ meets the chart real line
only on the old negative side, away from zero. Until a first visit in $E$ to $x=c_{0}$ or to a prescribed
high level above the arc, all its portions in $E$ stay at $x>c_{0},y>l$. Indeed one cannot reach
$y<l$ there, and a contact at $y=l$ to the left of the cut is on the root side. The last entrance
preceding that first visit has principal ascending lift. For the same chord calculation, replace
earlier portions in the complement by paths on the ray and an initial path below it. A loop in the
complement has zero winding about an interior point of $F(E)$. Earlier excursions in $E$ closed on
the ray cannot enclose the new excursion, since their closed pockets have $x>c_{0}$ and lie below the
target height. This proves the assertion. The argument for a subarc stopping on $x=c_{0}$ uses strict
inequalities for the earlier compact excursions. Regular levels will be chosen by averaging over a
short deterministic interval.

\subsection{A comparison arc from the old boundary}\label{sec:comparison}
Use chart coordinates scaled by a factor $s$
about zero. In this subsection the physical coordinates are also translated and positively dilated
so that
\[
  f(z)=\frac{F(sz)-F(-s)}{sF'(-s)},\qquad f(-1)=0,\quad f'(-1)=1.
\]
The physical root of the candidate now lies at $b_{f}=f(0)>0$. The physical smoothing radius in
these coordinates is $e=\varepsilon/(sF'(-s))$. Reflection makes $f$ univalent on $\mathbb{C}\setminus[0,\infty)$, with images of
the upper and lower half-planes in the respective half-planes. This family is compact on interior
compact sets of the slit plane up to taking limits, with univalent limits. The quarter theorem
gives $b_{f}\ge1/4$. The angular branch on the old ray is zero.

A comparison with ordinary heights at its own root would give a difference $-c_\theta$
on the ray to the left of the comparison root. We first cross a small
box at that root using a smaller symmetric jump. A second curve crosses
the box horizontally and continues to the positive ray. We only need
to compare the second curve with the candidate after the curves meet.

\begin{lemma}\label{lem:small-box}
Let $L>0$ and use the auxiliary field $h^0+m_L$ in angle-zero coordinates, with $m_L=(L/\lambda)m$,
keeping $\chi$ and the centered field unchanged. Given $0<p<1$, there
exists $W<\infty$ such that for all sufficiently small radii the
trajectory reaches height one before leaving $(-W,W)\times[0,1]$
through a vertical side, with probability at least $p$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:all-radii} uses the signs of the heights
at infinity and holds with $L/4$ in the column test. Translates of
$m_L$ have the same strict order as translates of $m$. Reflection with
sign reversal interchanges the two families of distant roots in
Section~\ref{sec:3.1}. In its rectangle argument the two limiting
constant means are now $\pm L$, which only changes the countable sets
of possible values of the two Gaussian observations. This proves
Lemma~\ref{thm:8} for these data. The proof of case 2 of
Lemma~\ref{thm:9} then applies unchanged since it uses the visit estimate
and the centered field.

For the first semicircle the order under nonnegative perturbations
still gives \eqref{eq:3.2}. The corrected values on the two banks in
\eqref{eq:bank-winding} remain $-a,a$ by the tangent identity and
the vertical initial direction. On the low right exit of
Section~\ref{sec:3.3}, the mean $m_L$ tends uniformly to $L$ on the
part of the slit in the support of the cutoff. Replacing it there by
its even smoothing costs $O_L(\varepsilon)$ since the support stays
away from zero. The bulk mean minus the corrected boundary value thus
gives $L+a+o(1)$ times the weighted exit mass, which is bounded below
by a positive constant. The remaining estimates concern the centered
projection and the derivative of the mapping-out function. As there,
the probability of either low exit tends to zero on sending first the
radius and then the height cutoff to zero. Choose the cap to make
their combined probability less than $1-p$ and dilate to height one.
\end{proof}

\begin{lemma}[Comparison with a fixed margin]\label{lem:comparison}
In the above coordinates, there are $g,p_0,t_0>0$, $0<c_0<1/8$ and $H>2$ with the
following property. For each fixed $0<t<t_0$ and all sufficiently small
$e$, with probability at least $p_0$ there is a simple piecewise smooth
comparison arc from $-1$ as in Section~\ref{sec:entrance}, below $H/2$,
with cut abscissa greater than $2c_0$ for each $l\in[t,2t]$. A simple regular candidate as in Section~\ref{sec:single-radius}
starting at $b_f$ cannot meet the arc if its
error in field units at every possible contact is less than $g$.
The test uses only $X$ in a fixed chart annulus. The constants and the
threshold for $e$ are uniform in the normalized map $f$, with the
threshold allowed to depend on $t$.
\end{lemma}

\begin{proof}
We use physical coordinates for all convolutions and turns, and chart
coordinates for the shape of the comparison. Thus $f(-1)=0$,
$f'(-1)=1$, $b_f=f(0)\ge1/4$. Write $\Omega=f(\mathbb H)$ and
$Y=X\circ f^{-1}$. By reflection and the quarter theorem $\Omega$
contains a fixed upper half-disk about zero. On a smaller half-disk the
conditional centered input for the candidate is $Y+J$, where
\[
 J=(b_\theta+\chi\arg f')\circ f^{-1}-m(\cdot-b_f)-c_\theta .
\]
The function $J$ has zero real trace there and its odd extension has
uniformly bounded gradient, by reflected distortion and $b_f\ge1/4$.
The deterministic input smoothed evenly is $m(\cdot-b_f)+c_\theta$.

\par\smallskip
\noindent\textit{The short arc.}
Take $L=(\lambda-a)/2$ and start a trajectory $W_1$ at the physical
origin with smoothed field $\mathcal S_eY+(m_L)_e$, using even
smoothing for $m_L$. In the half-disk the difference from the candidate
field is bounded below by
\[
 -L+\lambda-c_\theta-O(y+e)\ \ge\ L-O(y+e).
\]
Indeed the smoothed $m_L$ is at least $-L$, the translated mean differs
from $-\lambda$ by $O(y+e)$ and the smoothed $J$ is $O(y)$.
Fix a small neighborhood where the difference is at least $L/2$.

On a fixed smaller half-disk the restriction law of $Y$ is dominated
by a constant times the restriction law of the zero-boundary field in
$\mathbb H$, uniformly in $f$. This is the proof of \eqref{eq:8.7}
with the common half-disk in place of the half-disk about $d$. Choose
$p$ in Lemma~\ref{lem:small-box} so close to one that the domination
constant times $1-p$ is less than $1/2$. Dilate its box to height $r$,
keeping $r$ fixed and small enough that the box and its smoothing
collar are in the smaller neighborhood. Apply domination to failure.
With probability at least $1/2$, $W_1$ reaches height $r$ inside this
box. Stop it there. By $f^{-1}(w)=-1+w+O(|w|^2)$ uniformly near zero,
we can take $r$ so small that in the chart this arc stays in
$|x+1|<1/8$, reaches height $r/2$ and stays below $2r$.

\par\smallskip
\noindent\textit{A crossing from the left.}
Use the harmonic function $m_*$ with successive boundary values
\[
 -\lambda\quad(x<-2),\qquad \lambda\quad(-2<x<0),\qquad
 -\lambda-\delta/2\quad(x>0).
\]
Let $E$ be the event that the line of $X+m_*$ from $-2$ to its first
real contact follows a narrow corridor with the following properties.
It first approaches the box from the left, crosses
$[-5/4,-3/4]\times[r/8,r/4]$ between its vertical sides, then runs to
the right and lands in $(1,2)$. Choose the corridor so that it meets
$|x+1|\le1/8$ only in the indicated height band and its only low parts
are near $-2$ and the landing interval. The passage across the box is
forced by placing the two ends of the horizontal portion strictly beyond
the vertical sides. All these conditions can be imposed with slack,
with the corridor in a fixed annulus about zero.

This event has positive probability by the corridor construction of
Section~\ref{sec:6.1}. In that construction take $\beta=\delta/(2\chi)$
and put the landing interval strictly inside $(1,2)$. The force weight
is $-2-\delta/(2\lambda)\in(\kappa/2-4,-2)$, and the heights agree
along both real patches. The local transfer up to first contact
therefore applies. By shrinking the landing neighborhood we may
assume $m_*-b_\theta>\delta/3$ there, since the difference on the positive
ray is $\delta/2$. We take the landing interval compactly inside this
neighborhood and allow a small collar in the corridor estimates.

We impose an additional condition on the order of visits before
choosing the shifts. Take closed rectangles $B_0\subset\operatorname{int}B_1$
in $\mathbb H$ about the possible meeting region
$[-9/8,-7/8]\times[r/8,r/4]$, with this region in the interior of $B_0$
and $B_1$ contained in $\{|x+1|<1/4\}$. Write $\Gamma$ for the canonical
line, $\sigma$ for its first visit to $B_1$ and $\tau$ for its landing time.
On $E$ we have $0<\sigma<\tau$. The compact arc $\Gamma[\sigma,\tau]$
meets the real line only at its landing point in $(1,2)$. Hence
\[
 \operatorname{dist}\big(\Gamma[\sigma,\tau],[-5/2,-3/2]\big)>0 .
\]
By countable exhaustion we can fix $h>0$ and restrict $E$ to a
positive-probability subevent on which this distance exceeds $2h$.
Put
\[
 A_0=[-9/4,-7/4]\times[0,h],\qquad
 A_1=[-5/2,-3/2]\times[0,2h].
\]
Thus every visit to $A_1$ precedes every visit to $B_1$, even if the
line doubles back elsewhere in the corridor. Take the root patch
strictly inside $(-9/4,-7/4)$ from the outset. Decreasing $h$ if needed,
every point of the corridor and its collar at height at most $h$ lies in
$A_0$ or in the landing neighborhood. We continue to write $E$ for
the restricted event.

There are finitely many $u_j\in C_c^\infty(\mathbb H)$ such that
\[
 \mathbb P\{\text{for some }j,\ X+u_j\in E\}>7/8 ,
\]
where $E$ is viewed as an event of the centered field. Indeed take
a complete orthonormal sequence of smooth compactly supported functions
in the Dirichlet space, obtained by Gram--Schmidt, and the group of
finite rational combinations. The union of the translates of $E$ by
this countable group is invariant under rational translations of the
first $n$ Gaussian coordinates for every $n$. By Fubini and continuity
of translations in local $L^1$, its sections in these coordinates are
null or conull. It is a tail event modulo null sets and has positive
probability, hence probability one. Take a finite subunion.

For each $j$ draw the second smooth curve $W_{2,j}$ from $f(-2)$
using the physical field
\[
 (X+u_j+m_*+\chi\arg f')\circ f^{-1}.
\]
At $q=f(-2)$ subtract $m(\cdot-q)$, smooth the difference
oddly and add $m_e(\cdot-q)$. The difference of the means is harmonic
across this patch by odd reflection, since the real heights agree.
Local determination in Section~\ref{sec:6.1} identifies the stopped
canonical line with the image of the chart line. Choose
$0<t_0<h/5$ small enough that the middle of the corridor is above
$5t_0$ and the low part
near landing lies in $x>3c_0$ for some $0<c_0<1/8$. For fixed
$t<t_0$, on $X+u_j\in E$ retain a canonical prefix ending below $t/2$
in the landing neighborhood, strictly before landing. With probability
loss $o(1)$ as $e\downarrow0$, the smooth curve follows the corridor
through the box and down below $t$ there. It can be cut at first
contact with the prescribed ray for each $l\in[t,2t]$.

We give the uniformity details. Given normalized maps $f_n$ and
radii $e_n\downarrow0$, extract a locally converging subsequence of
the maps on the reflected slit plane. In the limiting physical domain
cover the retained prefixes by pairs of nested bounded Jordan neighborhoods
meeting the real axis only on the common straight patch near the second root.
Take the closure of the inner neighborhood relative to $\overline{\mathbb H}$
inside the larger one.
They can be chosen from a countable family, with a positive clearance
from the artificial edges and with the required passages stable under
uniform perturbations. For any prescribed probability loss retain a
finite subfamily, with a common finite bound on capacity times. The
clearances persist along the subsequence by convergence of the maps and
inverses, translating the second root to zero. Choose a fixed intermediate domain containing the larger neighborhood
with a collar and contained in all sufficiently late physical domains,
with the same straight boundary patch. Its Green kernel gives the uniform
variance bound for the harmonic difference in the proof of \eqref{eq:8.7}. The deterministic difference of means after subtracting
$m(\cdot-q)$ has uniformly bounded cutoff energy by reflection at
$q$ and convergence of the inverse maps away from the root.
The additional deterministic
term $u_j\circ f^{-1}$ has Dirichlet norm $\|u_j\|_\nabla$ on $\Omega$
and vanishes near the real patch. Thus the same bound $C\sqrt p$ for
an ordinary failure probability $p$ holds on the finite family.
Apply \eqref{eq:prefix} to ordinary completions on the larger
neighborhoods, using local determination on the smaller ones.
This forces passage across the rectangle and entry into the terminal
neighborhood. To transfer the order of visits, write
$\widetilde f_n=f_n-f_n(-2)$. By convergence of the maps and their
inverses, including reflection at the root patch, there are fixed
disjoint compact sets $A,B$ in the closed physical half-plane with
\[
 \widetilde f_n(A_0)\subset A\subset\widetilde f_n(A_1),\qquad
 \widetilde f_n(B_0)\subset B\subset\widetilde f_n(B_1)
\]
for all large $n$. Indeed, take the images under the limiting map of
intermediate rectangles, using relative interiors at the real line.
The canonical prefix visits $A$ at its start and $B$ during the
crossing, with all visits to $A$ preceding those to $B$ by the
restriction on $E$. Apply \eqref{eq:order-aux} to these fixed sets
at rational capacity times strictly before landing at which the
canonical tip has chart height below $t/2$ in the landing neighborhood.
These strict conditions persist for nearby maps by kernel convergence
of the compact prefixes and continuity of capacity along a simple arc.
As above, a finite list of times suffices up to arbitrarily small
probability loss. By \eqref{eq:prefix} the smooth curve has reached
height $3t/4$ in the landing neighborhood by the selected time.
Thus, except for a probability loss tending to zero, it avoids $A_0$
after its first visit to $B_0$ through this first descent to $3t/4$.
Every possible meeting with $W_1$ lies in $B_0$ by the corridor bounds.
After any such meeting the second arc therefore stays above height $h$
or in the landing neighborhood until the cut for every $l\in[t,2t]$.
Let the prescribed loss tend to zero. There are
only finitely many $j$, and the subsequence argument proves uniformity
in $f$. Only the radius threshold in this argument depends on $t$.

\par\smallskip
\noindent\textit{A common comparison field.}
The short crossing and at least one successful second crossing thus
occur together with probability at least $1/4$ for all small $e$.
In the chart these two arcs must meet by the vertical and horizontal
crossings of the rectangle. We arrange the field comparison without
changing either of the arcs. Choose $0<g<\min(L/4,\delta/12)$.
There exists a single nonnegative $V\in C_c^\infty(\mathbb H)$ such
that, on the part of the corridor at height at least $h/2$ and
throughout the landing neighborhood, including small interior collars,
\[
             m_*+u_j-b_\theta+V\ge 2g\qquad\text{for every }j .
\]
Indeed all $u_j$ vanish in a common strip along the real line. In the
landing neighborhood within that strip the inequality already holds.
The remainder to cover is compact in $\mathbb H$, independently of $t$.

Use $X-V$ for the centered chart field of the candidate. On $W_1$
this can only increase the difference for small $e$. In fact the
physical image of the support of $V$ stays a uniformly positive distance
from the real line by compactness of the normalized maps. Thus its
odd smoothing is zero near the real patch and is nonnegative elsewhere
in the box. On the retained second arc after contact all smoothing disks
lie in the interior for sufficiently small $e$ at fixed $t$, since we
stop at the first hit of the ray at height $l$. The difference of the two physical smoothed fields
is the convolution of $(m_*+u_j-b_\theta+V)\circ f^{-1}$, so it is at least
$2g$. Here both fields use the same physical centers and radii.

The test can be made on a fixed chart annulus. Given its input $Z$,
run the short and the finitely many second trajectories with $X=Z+V$,
stopping on leaving the specified boxes or corridor with their collars.
Check the two passages and the field inequalities there. More precisely, require the short trajectory to reach the top of
its box before the vertical sides and the second trajectory to pass
through the horizontal corridor and reach height $3t/4$ in the landing
neighborhood. Require the second trajectory to avoid $A_0$ after its
first visit to $B_0$ up to this stop. Test the second field inequality
on the part of the corridor at height at least $h$ and in the landing
neighborhood down to height $3t/4$.
These tests suffice for every $l\in[t,2t]$. First hits of closed sets
by the stopped continuous paths are measurable. The inequalities on
compact sets can be tested on countable dense subsets. The relevant
smoothing supports stay in the enlarged annulus by reflected distortion
near the roots and interior distortion above height $3t/4$. Neither
canonical completions nor observations outside the annulus are needed
in the test. If $B$ denotes its success event, we have shown
$\mathbb P(X-V\in B)\ge1/4$. Cameron--Martin and Cauchy--Schwarz give
\[
       \mathbb P(X\in B)\ge 2^{-4}\exp(-\|V\|_\nabla^2).
\]
In particular this lower bound is independent of $t$ and $f$.

\par\smallskip
\noindent\textit{The turn at the junction.}
Use the first point along $W_1$ which lies on the second arc up to the
cut. Keep $W_1$ up to this point and follow the second arc from there
to the cut. The resulting arc is simple. Write $\vartheta_1,\vartheta_2$
for the physical tangent lifts at the junction, continued from the two
roots. The two prefixes to the junction and the real base form a Jordan
curve. Traversing the base to the right and going up $W_1$, its total
turn apart from the meeting corner is $\pi+\vartheta_1-\vartheta_2$.
Thus $0\le\vartheta_1-\vartheta_2\le2\pi$. If $\alpha\in[-\pi,\pi]$
is the turn from $W_1$ onto the forward second arc, then
$\vartheta_1+\alpha-\vartheta_2$ is a multiple of $2\pi$ and is
strictly greater than $-2\pi$. It is therefore nonnegative. The
continued lift on the second portion is at least its original lift.
The same inequalities hold at tangencies by inscribed polygonal
approximation, with either possible turn at a cusp.

A first contact by the candidate on the first portion, including the
junction, is excluded by the turning argument of Lemma~\ref{thm:8}.
For a first contact on the second portion, the turn of the loop apart
from this contact is again $\pi$ plus the candidate lift minus the
continued comparison lift. It is strictly less than $\pi$, which is
impossible. The two retained portions have the low-point restrictions
of Section~\ref{sec:entrance}. A fixed $H$ larger than twice their
height bound completes the proof.
\end{proof}

\subsection{Excluding an escape past the comparison arc}\label{sec:single-radius}
Fix a physical disk of radius $J$ and
consider only the candidate through first exit. Given $F$, its visits to $D$ in this disk have chart
coordinates bounded by a finite constant $A$ by boundary continuity, enlarged to an integer. All
tests below take place under the conditional law \eqref{eq:11.1}. We first work with
the exact trajectory at a single radius.

\begin{proposition}[Single-radius estimate]\label{prop:single-radius}
There are $H>1$, $\sigma>0$ and $K>0$ such that for every fixed chart and disk,
for all sufficiently small $v$ and $\varepsilon\le v^K$, except on a conditional event
of probability at most $Cv^\sigma$, the candidate stays below chart height $Hv$
in $D$ up to first exit. The exceptional event is tested on the chart field alone.
One exceptional event suffices for all simple regular $C^2$ arcs $\xi$ from zero
otherwise in $\mathbb H$, with initial angle in $(0,\pi)$ and absolute
error $\chi|\vartheta_\xi-\Theta_\varepsilon|<\min(g,a_\ast/2)$ in the
comparison and positive-ray tests, with $g$ from Lemma~\ref{lem:comparison}.
\end{proposition}

\begin{proof}
Put $\nu=\log 2/\log B$ with $B$ from Proposition~\ref{prop:records}, choose
$k>2+4/\nu$ and $K>2k+1$. Use
\[
 v^2\le s\le v,\qquad h_{\rm b}\in[v^k,2v^k].
\]
Here $h_{\rm b}$ is the bottom height denoted by $h_n$ in
Proposition~\ref{prop:records}. The levels will be averaged at the end.
We record the scale conversion. At a chart point $z=x+iy$ the
normalized physical radius is
\[
  e_F(z)=\frac{\varepsilon}{y|F'(z)|}.
\]
For $0<\tau<1$, the quarter theorem on $B(z,\tau y)$ puts the whole physical smoothing disk inside
$F(B(z,\tau y))$ whenever $e_{F}(z)<\tau/4$. In particular this controls clearance from the slit as well
as the support of the pulled-back kernel. With $w=(z-i)/(z+i)$, disk distortion applied to
$w\mapsto F(i(1+w)/(1-w))$ gives
\begin{equation}\label{eq:11.3}
  |F'(z)|\ge\frac{16|F'(i)|\,y}{|z+i|^4(1+|w|)^4}\ge\frac{|F'(i)|\,y}{|z+i|^4}.
\end{equation}
For $y\ge cv^k$ on bounded chart boxes the normalized radii are at most
$C_{F,A,c}v^{K-2k}$. At the comparison roots reflected distortion on $B(-s,s)$
compares $F'(-s)$ with $|F'(-s+is/2)|$, so $sF'(-s)\ge c_Fs^2$ and the
radius there is at most $C_Fv^{K-4}$. These estimates suffice for any fixed finite
list of local ratios.

Within each annulus divide chart coordinates by $s$. Choose $C_{1}$ large compared with $H$ and $C_{0}H$,
and then choose $t$ small compared with $c_{0},H$, keeping both fixed. We describe two local events of
small probability and one exceptional event for the whole disk. The local events will be subtracted from
the probability in Lemma~\ref{lem:comparison}.

\par\smallskip
\noindent\textit{A launch on the bounded part of the ray.}
Use $l\in[t,2t]$. Choose a fixed small $r_{\ast}>0$ so that the
doubled boxes about $[2c_{0},4C_{1}]$ of radius $r_{\ast}$ are contained in the strict-margin region of Section~\ref{sec:gaps}.
Also take $r_{\ast}<c_{0}/4$ and $r_{\ast}<H/4$. Cover this ray segment at height $l$ by $O(C_{1}/t)$ starting intervals
of radius $l$. By \eqref{eq:9.6} the probability that a principal ascent there stays above $l$ until leaving the
disk of radius $r_{\ast}$ about its real grid center is at most
\begin{equation}\label{eq:11.4}
  C_{C_1,r_*}t^{p-1}(1+|\log t|)^C.
\end{equation}
This test is local to an annulus away from zero. The
probability estimate is uniform for $l$ in this interval, by rescaling with $t$ or using monotonicity of
the exit radius for the event at a fixed start level. The wall event works simultaneously for these
levels.

\par\smallskip
\noindent\textit{A wide passage in the positive bank.}
Test the interval $[2C_{1},3C_{1}]$ for wide travel below $H$, using
the column construction of Section~\ref{sec:10.1} with bottom $h_{\rm b}/s$. Specifically the test is necessary if
a simple arc with principal initial ascent at that bottom stays above it, has height at most $H$,
and its horizontal projection covers the interval. The strip data in every test column with its
collar satisfy the strict-margin condition by increasing $C_{1}$. With $W$ the fixed width parameter
there, one can place $J_{1}\ge cC_{1}/(WH)$ columns. At the first generation $k$ at which half the active
columns are marked the bound is $C\exp(-cJ_{1}2^{k})$. The union over $k$ has probability at most
$C\exp(-c'C_{1}/(WH))$. The test uses only the field at abscissae between $C_{1}$ and $4C_{1}$ and heights
at most $4H$, including collars, irrespective of its depth. Its proof requires regular levels, which can
be ensured by using a top bound chosen in $[H,2H]$ for the column test and increasing the collars
accordingly. Choose $C_1$ first and then $t$ so that the sum of the two local costs
is below $p_0/4$.

\par\smallskip
\noindent\textit{A launch far along the bank.}
In original chart units exclude a principal ascent from height
$h_{\rm b}$ staying above this height in $2C_1s\le x\le A$ until first reaching $ts$.
All observations for this test lie within a fixed multiple of $ts$ of this horizontal
range, at heights from $cv^k$ to $Cts$. By taking $t$ small they lie in the required
region with a fixed margin. By Proposition~\ref{prop:records} the probability is at most
\[
 C(1+A/(ts))(h_{\rm b}/(ts))^\nu
 \le C_t v^{\nu(k-2)-3},
\]
using $A\le v^{-1}$ eventually. The exponent exceeds one.

\par\smallskip
\noindent\textit{Repeating the comparisons.}
In each scaled annulus require the comparison of Lemma~\ref{lem:comparison}
and exclude the first two events. The conditional success probability is
at least $p_0/2$. All tests use only $X$ in a common scaled annulus
$a'<|z|<A'$, since even the deepest columns have abscissae bounded away
from zero. Use a geometric sequence with ratio
greater than $4A'/a'$ in the indicated range. There are order $\log(1/v)$ trials.
The annulus form of \eqref{eq:9.2} bounds the probability that all fail by a power
of $v$. Adding the distant-launch errors gives $Cv^\sigma$ for some fixed $\sigma>0$.
The probability estimate is uniform in deterministic choices of the auxiliary levels.

On success choose one successful scale.
Suppose the candidate reaches chart height $H$ in the scaled coordinates. Stop at its first such
visit, defining height to be zero outside $D$. This extension is continuous in the bounded physical
disk. Use the exterior $E$ of the cut from Section~\ref{sec:entrance}. Before or at the stop there is a first exterior
visit to $x=c_{0}$ or $y=H$. Indeed entrance is only through the horizontal ray, and the high line
belongs to $E$. On the way to this first visit take the last entrance. Its abscissa $x$ exceeds $2c_{0}$, its
lift is principal, and it stays above $l$ until traveling at least $r_{\ast}$ from the real grid center. If $x\le4C_{1}$
this contradicts the first local exclusion.

If $x>4C_{1}$, use the full horizontal level $h_{\rm b}/s$ and look at the point of this entrance. Its excursion
above that level, or an earlier outermost excursion enclosing it, has principal lift and reaches at
least $l$ at the same abscissa, by Section~\ref{sec:entrance}. Use the portion from the principal ascent to that
point on the vertical line. The whole portion has height at most $H$ by the first-hit stop. If it ever
visits $x\le2C_{1}$, its projection covers $[2C_{1},3C_{1}]$ and the second local exclusion applies. Otherwise
it is a far launch, also excluded.

For precision, integrate over independent uniform choices of the bottom in
$[v^k,2v^k]$, the ray levels in $[t,2t]$ and the column ceilings in $[H,2H]$.
The tests are measurable as in Proposition~\ref{prop:records}. The conditional probability
that the set of successful choices has measure zero is at most $Cv^\sigma$ by
Fubini. Whenever this set has positive measure, fix \emph{any} offending candidate.
Almost every choice is regular for this arc by Sard's theorem on a countable
exhaustion of the open chart and by the countability of the subdivision levels.
Choose one regular success and apply the preceding contradiction. This order of
quantifiers works for all candidates on the same event.
\end{proof}

\section{Uniform confinement and convergence}\label{sec:12}

\subsection{A whole interval of radii}\label{sec:radii}

\begin{proof}[Proof of Theorem~\ref{thm:confinement}]
Fix $\beta>0$, $K_0\Subset\mathbb H$, a physical disk of radius $J$ and a shift. For $r=2^{-n}$ use
\[
 v=r^\alpha,\qquad 0<\alpha<1/K,\qquad 0<d<\min(\alpha\sigma,\beta).
\]
Here $d$ is a mesh exponent and $b$ denotes the error allowance in
\eqref{eq:admissible}. Cover $[r/2,r]$ by at most $Cr^{-d}$ cells of
logarithmic length $r^d$, with one reference radius $\varepsilon'$ in each cell.
On every fixed physical compact set, almost surely eventually,
\begin{equation}\label{eq:12.6}
 \sup_{\varepsilon,\varepsilon'\ {\rm in\ one\ cell}}
 \|h_\varepsilon-h_{\varepsilon'}\|_\infty\le C n r^d .
\end{equation}

For the centered term cover the set by $O(4^{n})$ squares of side $2^{-n}$ and differentiate
in $\log$ radius. Each rescaled derivative process, including the radius variable in the fixed unit
band, has a uniform Gaussian supremum tail. For detail, the derivative kernels have integral zero.
In rescaled units at height greater than three their variances and those of a fixed finite number of
spatial and $\log$-radius derivatives are bounded by the Green formula, subtracting the constant
logarithm of twice the center height from the reflected term. Near the axis use the odd kernel
difference and local integrability of the logarithms. Sobolev embedding on a fixed three-dimensional
box with two derivatives and Jensen's inequality for the integral of squared Gaussian variables
give a uniform exponential moment of a small multiple of the squared supremum. The union
bound and Borel--Cantelli give the estimate. The bounded even mean has uniformly bounded
$\log$-radius derivative by the kernel $L^{1}$ bound.

Thus a candidate satisfying \eqref{eq:admissible} differs in field units from the
reference direction by at most $r^\beta+Cnr^d+b\mathbf1_{K_0}$.
Since the comparison of Lemma~\ref{lem:comparison} has a fixed margin,
this is less than $\min(g,a_\ast/2)$ for all sufficiently small $r,b$.
The derivative argument cancels when taking the difference in chart
coordinates. Thus Proposition~\ref{prop:single-radius} applies to all
candidates in the cell.

Conditionally on the chart, the probability of failure of the geometric tests at
some reference radius is at most
\[
 C r^{-d} v^\sigma = C r^{\alpha\sigma-d}
\]
for all sufficiently large $n$. This is summable. Conditional Borel--Cantelli,
disintegration and the eventual modulus \eqref{eq:12.6} prove the chart bound
simultaneously over the band. The proof by regular levels in Proposition~\ref{prop:single-radius}
applies to each proposed arc on the same event. Decrease the exponent $\alpha$
slightly to absorb $H$ and the ratio $r/\varepsilon\le2$.

\par\smallskip
\noindent\textit{The old real line.}
On any compact negative interval away from zero the reflected map $G$ is regular
with positive derivative. In some fixed rectangle there, confinement bounds the
physical height of visits by $C_F v$ using the original $v=r^\alpha$.
Set $b_n=v^{1/2}$. For large $n$ no candidate can enter through the top of the
rectangle, or traverse a flank below $b_n$ if one of the translated vertical
crossings of Section~\ref{sec:3.3} is present there with the required margin.

Use the translated crossings of Lemma~\ref{lem:small-box} at the
reference radius with height $2b_n$ and $L=(\lambda-a)/2$. On a negative
flank the candidate mean in field units is $-\lambda+c_\theta+o(1)$
uniformly in the boxes, whereas the comparison mean is at least $-L$.
The centered terms agree at the reference radius. The difference is at
least $L/2$ for large $n$, even allowing for \eqref{eq:12.6} and the
error in \eqref{eq:admissible}, since the boxes miss $K_0$. Thus the
first-contact argument excludes a meeting. On a positive flank the
comparison from the right has mean at most $L$ and the candidate mean
is $\lambda+c_\theta+o(1)$, giving the reverse strict inequality.
The column estimate \eqref{eq:9.2} bounds the failure probability on a
fixed flank over the band by $Cr^{-d}\exp(-c_1/b_n)$ for some $c_1>0$.
This is summable. Exhaust by countably many rectangles.

Apply these arguments to countably many shifts decreasing to zero and their
reflections. A subsequential limit of offending points a positive distance from
$\eta$ would be either a nonzero old real point or an interior point in one of the
shifted components by the exhaustion in Section~\ref{sec:gaps}. Both are excluded. Exhaust by integer disks and an increasing sequence of
compact subsets of $\mathbb H$, and take positive rational exponents decreasing to
zero. For each fixed shift the allowed threshold on $b$ is positive, which suffices
along every sequence with $b\to0$.
\end{proof}

\subsection{Convergence of the traces and drivers}\label{sec:convergence}

We give one argument for both modes of convergence. Its pathwise form will also
be useful when we change the field in Section~\ref{sec:boundary-continuity}.

\begin{proof}[Proof of Theorem~\ref{thm:ordinary}]
Lemma~\ref{lem:all-radii} gives proper simple chords of infinite capacity
simultaneously for all positive radii. Indeed the lift starts at $\theta$
and its real-axis inequalities follow from the monotonicity of $m_\varepsilon$.
\subsubsection*{Prefix sets}
Fix a realization of Theorem~\ref{thm:confinement}. Consider any sequence of proper
simple smooth chords of infinite capacity, parametrized by half-plane capacity $2t$,
with $\varepsilon\to0$ and $b\to0$. Suppose that in each fixed disk, up to first exit,
they eventually satisfy \eqref{eq:admissible} for fixed $\beta>0$ and $K_0\Subset\mathbb H$.
The exact trajectories are the case $b=0$ with zero angular error.

Straighten the proper simple limiting chord by a homeomorphism of the compactified closed
half-plane fixing zero and infinity and taking $\eta(t)$ to $it$. On a compact rectangle of height $T+1$
about the vertical axis in these coordinates, the candidate must leave through the top, since its
sides are excluded and the candidate is proper with no real return. Its transverse displacement
tends uniformly to zero up to that exit. Each prefix up to the exit therefore has Hausdorff distance
tending uniformly to zero from $\eta[0,H]$, where $H$ is the maximum straightened height of the prefix.
Its capacity time is $H+o(1)$ uniformly, by kernel convergence of bounded hulls to a simple slit
(otherwise take a subsequence along which $H$ converges). In particular the exit is after time $T$
eventually. This proves convergence of all prefix sets on $[0,T]$ and supplies forward passages along
every fixed interior subarc.

\subsubsection*{Backtracking}
Apply Lemma~\ref{lem:crossing} to the field $h+c_\theta$. Its countably
many testers have marginals absolutely continuous with respect to translated
ordinary fields. Apply the already proved Theorem~\ref{thm:confinement}
and the prefix-set argument to these fields with vertical initial
direction. This uses only the confinement estimate, which has been proved
for each fixed angle. The test field on the matching disk is
$h+c_\theta-\beta_0\chi$ for a fixed $0<\beta_0<\pi$. Suppose a tip at times $t_n\to t$ tends to
$\eta(u)$ with $u<t$. Choose a signed crossing witness strictly between
$u$ and $t$. The candidate has passed it and returned, while the tester
has a forward passage. The homotopy of Section~\ref{sec:6.3} preserves
the degree on these subarcs, which is $-1$ since the first is reversed.
But on the matching disk the tester uses the actual smoothing radius,
so the angle difference lies within $(\varepsilon^\beta+b)/\chi$ of
$\beta_0$. Every contact contributes $+1$ for small
radii. There are finitely many by transversality, compactness and endpoint
separation. This contradiction leaves only $u=t$, including at zero.
By disintegration the auxiliary randomness may be removed, since one
successful family works for all sequences.

\subsubsection*{The two modes of convergence}
Thus traces converge locally uniformly, and so do drivers by
\cite[Theorem 1.8]{Yuan}. Along any deterministic sequence of radii tending
to zero, bounded convergence of the indicators of $d_T>\zeta$ for the exact
trajectories gives convergence in probability. The same probability-one
event also excludes every bad sequence chosen after seeing the field,
giving almost sure convergence over all radii.
\end{proof}

\subsection{Returns to a neighborhood of the starting point}\label{sec:clearance}
The following consequence will be used for the behavior at infinity in
Section~\ref{sec:boundary-continuity}.

\begin{lemma}\label{lem:clearance}
For the smooth chord $\xi^\varepsilon$ of \eqref{eq:1.1} and every $\nu>0$,
with probability tending to one, throughout each fixed disk
\begin{equation}\label{eq:12.5}
 \frac{y+\varepsilon}{|x|+y+\varepsilon}\ge\varepsilon^\nu ,
 \qquad x+iy\in\xi^\varepsilon .
\end{equation}
There are constants
$C,c>0$ such that for large $L$ and $\varepsilon\le cr$,
\begin{equation}\label{eq:return}
 \mathbb P\{\xi^\varepsilon\text{ visits } B(0,r)
     \text{ after leaving } B(0,Lr)\}\le CL^{-c}.
\end{equation}
\end{lemma}

\begin{proof}
We prove \eqref{eq:return} by constructing a crosscut from $-u$ to
$u$ that the trajectory can only cross outwards. In
unit coordinates take the two translated smooth chords at the fixed angle with these roots and the same
centered field, at the same radius as the candidate. They are disjoint from one another and from
the candidate by the turning argument. Use initial portions as the sides of the crosscut. Join
the sides by a smooth arc inside an interior disk, oriented from the left chord to the right chord.
Require the arc to cross both sides from their left to their right, and along its length require
\[
  \det(T_{\mathrm{cand}},T_{\mathrm{arc}})<0.
\]
Here the first entry is the smooth vector field of \eqref{eq:1.1} from zero. The crosscut, oriented from $-u$
to $u$, has its bounded side on its right. At any contact on the connecting arc the candidate moves
from that side to the unbounded side. It can never enter the bounded side from outside.

We verify a uniform positive probability for this configuration. Take a signed crossing witness
from Lemma~\ref{lem:crossing} applied to $h+c_\theta$ on a matching disk, with tester tangent rotated by $-\beta$ relative to the
candidate at every smooth contact in the disk, $0<\beta<\pi$. By countability fix a disk, tester and
two finite witnessing time intervals with positive probability, with compact clearance inside the
disk and positive endpoint separations. Canonical chords at this angle with the translated means and
the same centered field converge in probability to the canonical chord from zero as $u\downarrow0$. This
follows by horizontal translation of the centered field, stationarity and Lusin approximation of its
measurable curve map, since translating the centered distribution tends almost surely to the identity
and preserves its law. Apply Lusin on a common compact set of large probability,
then translate the curve back. Fix $u$ small enough that the two canonical
sides both have the same degree witness with positive probability, and that their mean changes on
the compact testing region are smaller than $\chi\min(\beta,\pi-\beta)/2$.

For fixed $u$ apply Theorem~\ref{thm:ordinary} to the translated sides
at angle $\theta$ and the ordinary tester with vertical direction, using
absolute continuity for the tester. This preserves both degrees with a
positive lower bound on the probability for small radii.
Indeed use the same testing interval for both degrees and take the two side intervals
from the common witness before translation, with slightly extended prefixes.
The whole testing subarc stays in a compact subset of the matching disk. Its tangent has the stipulated
determinant sign everywhere relative to the candidate field, and also relative to the two translated
fields, by the exact match and harmonic averaging.

Each intersection with either complete side is therefore a crossing from left to right. A proper
simple chord separates, so there is at most one such crossing with each side along this subarc.
Both occur by degree, in left-to-right order by nesting. Truncate the tester between them and
truncate the sides there.

For locality, retain the two side prefixes and the connecting arc in a deterministic annulus
$a_{0}<|z|<A_{0}$, with $0<a_{0}<u<A_{0}$. This costs at most half the lower probability by compactness
of the canonical prefixes away from zero, enlarging the annulus before passing to the smooth
limit. The event can be tested by running the two sides locally and asking for the existence
of a transverse connector with the stated strict signs and no other contacts with the stopped
sides. One may use countably many smooth approximating arcs with rational data, extending
slightly past the two transverse contacts and cutting there. Strict signs, transverse intersections
and positive clearance away from small endpoint neighborhoods are open conditions. Thus the
auxiliary completion used to prove the lower bound is not part of the local event. Enlarge the
annulus slightly for all smoothing supports. The bounded side contains the small half-disk of
radius $a_{0}$ and lies in the large one of radius $A_{0}$.

Scale to separated annuli between $r$ and $Lr$. At least $c\log L$ trials
have a common positive lower bound on success for $\varepsilon/r$ small.
The annulus version of \eqref{eq:9.2} proves \eqref{eq:return}.

\par\smallskip
\noindent\textit{Clearance on finitely many scales.}
Fix a shift $\delta\in(0,\pi\chi-|c_\theta|)$ and decrease $\nu$ if necessary so that $0<\nu<1$.
We will choose deterministic $0<b<c<\nu$ for which the entire trajectory
misses the rectangle below with probability tending to one.
\begin{equation}\label{eq:bandrectangle}
 [-1,-\varepsilon^b]+i[0,\varepsilon^c].
\end{equation}
Stop at first exit from the disk of fixed radius $J>4$. Take $v=\varepsilon^{\mu}$ with
$0<\mu<\min(1/K,\nu)$ in Proposition~\ref{prop:single-radius}. For almost every chart its hypotheses
hold eventually. Thus the failure probability for confinement before exit tends to
zero by bounded convergence.

Here is the conversion to physical coordinates. On $[-2,-w/2]$ for $0<w<1/2$,
\eqref{eq:realpower} places the image under $G$ in $[-C_F,-c_F w^{C}]$.
Distortion along the negative ray, using overlapping disks of radius half the
distance to zero, bounds $F'$ at these images above and below by $C_F w^{-C'}$
and $c_F w^{C'}$. There are at most $C_F'+C'\log(1/w)$ disks with deterministic
coefficient of the logarithm. The quarter theorem applied to $F$ on a reflected
disk about each image and distortion of its inverse now put the whole rectangle
over $[-2,-w/2]$ of height $c_F w^P$ in the component (including its old base),
with
\[
 \operatorname{Im}G(x+iy)\ge c_F w^P y
\]
there for a deterministic $P\ge1$. Indeed on a sufficiently small fixed fraction
of each inverse disk $\operatorname{Re}G'$ is at least half its positive central
value, so vertical integration suffices.

Choose $b>0$ with $bP<\mu/4$, set $w=\varepsilon^b$ and $c=\mu/2$. The rectangle contains
height $\varepsilon^c$ eventually, and confinement puts every visit inside it below that
height. A visit in \eqref{eq:bandrectangle} must therefore traverse one of the two
flanks, of lengths at least $w/2$, below $\varepsilon^c$. The translated crossings of Lemma~\ref{lem:small-box}
with $L=(\lambda-a)/2$ exclude this as in Section~\ref{sec:radii},
with probability tending to one since $w/\varepsilon^c\to\infty$ and $\varepsilon/\varepsilon^c\to0$.
These last estimates are unconditional. Equation~\eqref{eq:return} bounds the probability
of a later return to this rectangle by $CJ^{-c'}$. Let $J$ tend to infinity.

By scaling it suffices to treat the unit disk, decreasing the exponent to absorb
a fixed rescaling in \eqref{eq:12.5}. Use the scales
\[
 r_j=\varepsilon^{1-(1-b)^j},\qquad 0\le j\le m,\qquad (1-b)^m<\nu/2.
\]
At scale $r_j$ the relative radius is $\varepsilon/r_j=\varepsilon^{(1-b)^j}\to0$.
Apply \eqref{eq:bandrectangle} and its reflection at each $j<m$.
For $r_{j+1}\le |x|\le r_j$ this gives $y/r_j>(\varepsilon/r_j)^c$.
Since $c<\nu$, the ratio on these intervals is at least $\varepsilon^c/2\ge \varepsilon^\nu$ eventually.
For $|x|\le r_m$ the numerator $\varepsilon$ alone gives the lower bound
$\varepsilon^{(1-b)^m}/2$. For a fixed shift the number of scales is independent of $\varepsilon$.

\end{proof}

\section{Boundary data and continuity under interior perturbations}\label{sec:boundary-continuity}

We construct the line $\eta_{P\varphi}$ for Theorem~\ref{thm:boundary} by a local change of law and
control its lifetime by estimates on two real points. Theorem~\ref{thm:confinement}
then treats the smoothing error at the boundary and the perturbations in
Corollary~\ref{thm:continuity}. A step-function example explains the restriction at zero.

\subsection{Changing the boundary data away from zero}\label{sec:boundary-away}

\begin{proof}[Proof of Theorem~\ref{thm:boundary}]
Choose an increasing sequence of bounded relatively open sets $O_j$ in $\overline{\mathbb H}$
exhausting $\mathbb H$ together with an interval about zero and with closures meeting the real line only
in $(-d,d)$. Take $\overline O_j\subset O_{j+1}$ in the relative topology. Use smooth compact cutoffs on the closed
half-plane giving $p_j\in\dot H^1_0(\mathbb H)$ equal to $P\varphi$ on a neighborhood of $\overline O_j$. This is possible since $P\varphi$ is
smooth with zero boundary values near every compact subinterval of $(-d,d)$. Use $h^0+m+p_j$
in the field-to-curve map at the prescribed angle, defined almost surely by Cameron--Martin equivalence. The
curves agree through exit from the smaller region by local determination, as in Section~\ref{sec:6.1}. We
check that this construction has no loss of lifetime.

\par\smallskip
\noindent\textit{A uniform change of measure.}
Use the law $\mathbb P$ of the pair $(\eta,U)$ in Section~\ref{sec:1.2}, with Brownian
motion $M$ and entrance gaps $D^\pm$. Write
\[
 b_t^0=-\frac{c_\theta}{\lambda}\left(\frac1{D_t^-}+\frac1{D_t^+}\right),
 \qquad dU_t=\gamma\,dM_t+b_t^0\,dt,\qquad
 R_t^\pm=\pm(g_t(\pm d)-U_t)\ge D_t^\pm.
\]
Up to exit from $O_j$, the density of the curve law under the shift $p_j$
is the stochastic exponential against $M$ with integrand
\begin{equation}\label{eq:boundary-drift}
 l_t=-\frac1\pi\int_{\mathbb R\setminus[g_t(-d),g_t(d)]}
 \frac{\varphi(f_t(x))}{(x-U_t)^2}\,dx.
\end{equation}

We give the verification since the boundary function need not have bounded variation. Let
$\phi_j=-\Delta p_j/(2\pi)$, supported off a neighborhood of $\overline O_j$. Until the stop the conditional mean of
$W(p_j)$ in this coupling is a stochastic integral against $M$ with integrand
\[
 \int K_t(z)\phi_j(z)\,dA(z).
\]
For an interior source away from the stopped slit, put $Z_t(z)=g_t(z)-U_t$.
In \eqref{eq:1.2} the terms other than the harmonic measure have differential
$K_t(z)(dM_t+b_t^0\,dt/\gamma)$ by Section~\ref{sec:jump}, where
$K_t(z)=2\operatorname{Im}(1/Z_t(z))$. For the harmonic measure use
\[
 \pi\omega_t(g_t(z))=\arg(g_t(z)-V_t^+)-\arg(g_t(z)-V_t^-),\qquad
 \partial_t\log(g_t(z)-V_t^\pm)=
 \frac{-2}{Z_t(z)(V_t^\pm-U_t)} .
\]
Thus $c_\theta\,d\omega_t(g_t(z))=K_t(z)b_t^0\,dt/\gamma$, which cancels
the drift. These identities extend to time zero by integrability of the
reciprocal gaps. Stochastic Fubini gives the assertion. For a source reaching the axis, multiply
the source by cutoffs vanishing in a decreasing strip. The Green potentials converge in Dirichlet
norm to $p_j$ by Green integrability and uniqueness of the Dirichlet solution. Thus the conditional
means converge in $L^2$ and the integrands converge by the It\^o isometry. To identify the pointwise
integral, the source has positive clearance from the stopped slit. On real intervals of the source
the kernel extends by reflection. One can first localize to bounds on it and then remove these
bounds by compactness on each stopped realization.

Put $u_t=G_{D_t}\phi_j$. In the chart its inward derivative at $U_t$ is the negative of the displayed
integrand, by differentiation of the half-plane Green kernel. In physical coordinates $u_t$ equals $p_j$
minus the bounded harmonic extension of the boundary values of $p_j$ on the slit and zero on the
axis. This follows from the Green representation, or from the Dirichlet principle. Near the tip
$p_j=P\varphi$. Consequently in a neighborhood of $U_t$, $u_t\circ f_t$ agrees with the Poisson extension of the
data $\varphi(f_t(x))$ on the old real intervals and zero on the banks. Indeed the difference between $P\varphi$
and the preceding harmonic extension is bounded harmonic in the slit domain and has exactly
those boundary values. On the old real intervals the conformal map is analytic with nonzero
derivative, so almost everywhere boundary limits suffice. The data vanish between $g_t(-d)$ and
$g_t(d)$. The derivative of their Poisson integral now gives \eqref{eq:boundary-drift}.

The conditional variance of $W(p_j)$ is its original variance minus $\int_0^t l_s^2\,ds$ up to this stop, by
integration of the Green derivative, first for the truncated sources and then by the same norm
approximation. Conditioning the Cameron--Martin density $\exp(W(p_j)-\|p_j\|^2_\nabla/2)$ therefore gives
\[
 \exp\left(\int_0^t l_s\,dM_s-\tfrac12\int_0^t l_s^2\,ds\right)
\]
at stopped times. This proves the change of measure.

Write $Z$ for this exponential without stopping at exit. Stop at
$\tau_b$ when either $R^\pm$ reaches $b\in(0,d/2)$. Up to that time
$|l_t|\le C(1/R_t^-+1/R_t^+)$ is bounded. Under the stopped tilt the
driver drift is $b_t=b_t^0+\gamma l_t\mathbf1_{\{t<\tau_b\}}$.
We may decrease $\zeta$ so that $\pi\chi-\zeta>|c_\theta|$. Since
$\gamma/\pi=1/\lambda$, the one-sided bounds give
\[
 \begin{split}
 \gamma l_t&\ge-\frac{\pi\chi-\zeta-c_\theta}{\lambda R_t^-}
                  -\frac{C}{R_t^+},\\
 \gamma l_t&\le \frac{\pi\chi-\zeta+c_\theta}{\lambda R_t^+}
                  +\frac{C}{R_t^-}.
 \end{split}
\]
Use $R^\pm\ge D^\pm$ and $\pi\chi/\lambda=2-\kappa/2$. Both before
and after stopping,
\[
 2/D_t^\pm\mp b_t\ \ge\
       (\kappa/2+\zeta/\lambda)/D_t^\pm-C/D_t^\mp .
\]
Thus Lemma~\ref{lem:two-gaps} applies to the entrance gaps with its
parameter $a=0$, uniformly in $b$. Positivity at positive times under
each stopped tilt follows from equivalence on finite horizons.

For $0<s<T$ the tilted probability of $\tau_b\in[s,T]$ tends to zero
as $b\downarrow0$, by \eqref{eq:ray} on finitely many log-time intervals,
since at the stop some $D^\pm\le b$. To control earlier stops, the
density through $\tau_{d/2}\wedge s$ has second moment at most
$\exp(C s/d^2)$, uniformly in $b$. The probability under $\mathbb P$
of $\tau_{d/2}\le s$ tends to zero by continuity at zero.
Cauchy--Schwarz followed by $s\downarrow0$ gives vanishing tilted
probability of $\tau_b\le T$. On $\{\tau_b>T\}$ the stopped density is
$Z_T$. Since $R^\pm$ stay positive under $\mathbb P$, monotone
convergence gives $\mathbb E Z_T=1$. Also $Z_T>0$ almost surely, so
$\mathbb Q=Z_T\mathbb P$ and $\mathbb P$ are equivalent on every finite
horizon.

By optional stopping the curve law through exit from $O_j$ or time $T$
under the field shift $p_j$ is the corresponding stopped law under
$\mathbb Q$. The probability of exit before $T$ therefore tends to zero
by exhaustion, since the base chord avoids the real line after its start.
The consistent curves give $\eta_{P\varphi}$ on all finite horizons, with driving function $U_{P\varphi}$.
Local transfer identifies it with the imaginary geometry construction
whenever the latter is given for piecewise constant data.

\par\smallskip
\noindent\textit{Escape to infinity.}
We compare the future over $[T,4T]$ with an ordinary chord started at
the current tip. Under $\mathbb Q$ the coordinate pair has the law of
$(\eta_{P\varphi},U_{P\varphi})$. We use this notation for the coordinate pair
throughout this argument, retaining $g_t$ for its Loewner map.
Under $\mathbb Q$ put $k_t=b_t^0/\gamma+l_t$ and
write $dU_{P\varphi}(t)=\gamma(dB_t+k_t\,dt)$. By the same gap inequalities and
\eqref{eq:ray}, since $k_t^2dt\le C W_s\,ds$ in logarithmic time,
\[
 A_T=\int_T^{4T}k_t^2\,dt,\qquad
 \sup_{T\ge1}\mathbb E_{\mathbb Q}e^{q A_T}<\infty
\]
for some $q>0$. Let $\mathbb P_T$ keep the past under $\mathbb Q$
through $T$ and continue with independent ordinary Brownian driving
increments of variance rate $\kappa$. Stop on $[T,4T]$ when either
entrance gap drops to $1/n$ or below, or at $4T$ if earlier, and
denote this stop by $\sigma_n$. Up to the stop, Girsanov gives the
density $L_n$ of $\mathbb Q$ relative to $\mathbb P_T$ with
\[
 \log L_n=\int_T^{\sigma_n} k_t\,dB_t+
                  \tfrac12\int_T^{\sigma_n} k_t^2\,dt
 \quad\text{under }\mathbb Q .
\]
Indeed the reverse tilt has bounded integrand and removes the whole
drift up to the stop. For $r+2r^2\le q$, $r>0$, Cauchy--Schwarz and
the exponential martingale with integrand $2rk_t$ give
\[
 \mathbb E_{\mathbb P_T}L_n^{1+r}=\mathbb E_{\mathbb Q}L_n^r
 \le(\mathbb E_{\mathbb Q}e^{(r+2r^2)A_T})^{1/2}\le C .
\]
Apply H\"older on the event that both gaps stay above $1/n$, then
let $n\to\infty$ using their positivity under $\mathbb Q$. Thus
$\mathbb Q(E)\le C\mathbb P_T(E)^{r/(1+r)}$ on this horizon.

Under $\mathbb P_T$ the future
$\xi(v)=(g_T(\eta_{P\varphi}(T+Tv))-U_{P\varphi}(T))/\sqrt T$ is ordinary chordal SLE. A visit to $B(0,R)$ during $[2T,4T]$ forces
$\operatorname{Im}\xi(v)\le h=R/\sqrt T$ for some $v\in[1,3]$.
We bound this probability by a positive power of $h$. Within horizontal
distance $\sqrt h$ this requires a return to $B(0,2\sqrt h)$ after leaving
$B(0,1/2)$, since the latter exit precedes time one by capacity.
Lemma~\ref{lem:clearance} and Theorem~\ref{thm:ordinary} for the vertical initial direction bound its probability by
$Ch^{c}$, using open visits with slack in both radii.
Over each $[b,2b]$, $b=2^j\sqrt h$, $j\ge0$, cover the strip by $O(b/h)$
disks of radius $2h$ centered on the interval. By \eqref{eq:ordinary-hit}
the cost is $C(h/b)^{\beta-1}$. Sum the geometric series and reflect.
The resulting power bound remains summable under $\mathbb Q$ for $T=2^n$.
Borel--Cantelli and exhaustion in $R$ give $|\eta_{P\varphi}(t)|\to\infty$.

\par\smallskip
\noindent\textit{An error of order the radius.}
Fix $j$ and let $g_j=h^0+m+p_j$. By Cameron--Martin equivalence the conclusion
of Section~\ref{sec:convergence} for approximate chords holds at $g_j$ almost surely,
simultaneously for all $j$. Choose a smooth compact cutoff $\zeta_j$ equal to one
on $\overline O_j$ and supported within the collar where $p_j=P\varphi$ on the
closed upper half-plane. Shrink the support so that its real points have a
neighborhood inside $(-d,d)$. On the plane put
\[
 E_{j,\varepsilon}=\zeta_j
 \big(\rho_\varepsilon*(P\varphi)^{\mathrm{even}}-\mathcal S_\varepsilon p_j\big).
\]
On $\overline{\mathbb H}$ this is $O_j(\varepsilon)$ uniformly. Indeed above
height $\varepsilon$ the two averages agree on the support for small radii.
In the remaining strip $P\varphi$ vanishes on the adjacent real interval and
has bounded gradient on the collar, by harmonic reflection.

Add $E_{j,\varepsilon}$ to the smoothed field of $g_j$.
In Lemma~\ref{lem:all-radii} take $q=0$ and
$F=\mathcal S_\varepsilon p_j+E_{j,\varepsilon}$. The first summand
vanishes on the real line, so
$\sup_{\mathbb R}|F|=O_j(\varepsilon)<a-|c_\theta|$ for all sufficiently small radii.
In particular the initial angle lies in $(0,\pi)$, the lift is positive
on the positive ray and it is less than $\pi$ on the negative ray.
These inequalities allow the initial angle to differ slightly from $\theta$. The corrected trajectories are therefore proper simple chords
of infinite capacity. They satisfy \eqref{eq:admissible} at $g_j$ with
$\beta=1/2$ and $b=0$.
Section~\ref{sec:convergence} therefore gives almost sure convergence of the curves and
drivers on every finite time interval. On $O_j$ their defining vector fields
are exactly the ones in Theorem~\ref{thm:boundary}. Almost surely for each integer $T$
there is a $j$ for which the target prefix $\eta_{P\varphi}[0,T+1]$ stays with positive
relative clearance inside $O_j$, by compactness and exhaustion. This prefix
agrees with the prescribed line of $g_j$ by construction. Eventually the corrected
smooth curves also stay inside $O_j$ through $T$. ODE uniqueness and the common
capacity parametrization identify these curves and their drivers with $(\eta_{P\varphi}^\varepsilon,U_{P\varphi}^\varepsilon)$ up to that time.
This proves the assertion simultaneously on all finite intervals.
\end{proof}

\subsection{An obstruction at the starting point}\label{sec:obstruction}
The initial direction determines the angle only
modulo $2\pi$. Even for a single jump, this ambiguity can change the law of the limiting chord.

\begin{proposition}\label{prop:obstruction}
For every $0<\kappa<4$ and fixed $\theta\in(0,\pi)$ there are piecewise constant boundary data for which the
canonical chord stays in $\mathbb H$ after its start and the smooth trajectories start vertically, yet their laws
do not converge to the canonical law.
\end{proposition}

\begin{proof}
Use the following heights for the field after adding $c_\theta$.
Equivalently the input to \eqref{eq:1.1} has boundary data $F-c_\theta$.
\[
 F(x)=-\lambda\quad(x<0),\qquad F(x)=\lambda+4\pi\chi\quad(x>0).
\]
The mean after adding $c_\theta$ is $(\lambda+2\pi\chi)(1-2\arg z/\pi)+2\pi\chi$. Subtracting $2\pi\chi$ leaves the vector field exactly
unchanged for every realization and every scale. The proof of Lemma~\ref{lem:all-radii} applies to the resulting vertical initial direction with
$\lambda$ replaced in the mean by $\lambda+2\pi\chi$. The initial vector
is still $i$, and the signs on the distant columns are preserved since
the limiting absolute height has increased. Reflection $z\mapsto-\bar z$ with sign reversal of the centered GFF gives a
reflection-invariant law for each capacity-parametrized trajectory.

By the boundary convention in \cite[Theorem~1.1]{MS}, the target for $F$ has left weight zero and
right weight $\rho_R=4\pi\chi/\lambda>0$ at $0^+$. It does not hit the boundary after the start. In its Loewner
equation
\[
 U_t=\gamma B_t-\rho_R\int_0^t\frac{ds}{V_s^+-U_s}
\]
the subtracted term is strictly positive for $t>0$. Indeed $(V^+-U)/\gamma$ is a Bessel process of
dimension $1+2(\rho_R+2)/\kappa>2$. For any bounded strictly increasing odd function, for instance
$\arctan$, the expectation of that function of $U_t$ is strictly negative by comparison with $\gamma B_t$. Thus
the target law cannot be reflection invariant. The map from a simple capacity-parametrized chord
to its driver is measurable and commutes with reflection up to sign. Invariance passes to weak
limits in either curve or driving topology, giving the contradiction.
\end{proof}

\subsection{Pathwise continuity under interior perturbations}\label{sec:pathwise-continuity}
For a fixed deterministic $f$,
Cameron--Martin equivalence identifies $Z(h+f)$ almost surely with the usual flow line of that
field. There is a reason to specify the version in \eqref{eq:1.3}. For example, one could redefine the map to
be the vertical slit whenever $\langle g,\phi\rangle$ is rational, for a fixed nonzero real test $\phi$. This changes the
map on a null set. Taking $f$ to be an arbitrarily small multiple of $\phi$ can send any field into this
set. We first prove \eqref{eq:1.4}, which only uses smooth trajectories at perturbed inputs. We then give a
single version on all inputs.

\begin{proof}[Proof of Corollary~\ref{thm:continuity}]
It suffices to use a countable compact exhaustion of $\mathbb H$ and integer horizons.
Fix one such $K$. Since $\mathcal S_\varepsilon f$ has compact support and vanishes on the
axis, Lemma~\ref{lem:all-radii} applies simultaneously to every perturbation.

\par\smallskip
\noindent\textit{Uniform approximation.}
Choose $K\subset\operatorname{int} K_0\subset K_0\Subset\mathbb H$.
For all sufficiently small radii and all $f$ supported in $K$, the function
$\mathcal S_\varepsilon f$ on $\mathbb H$ is supported in $K_0$ and is bounded
by $\|f\|_\infty$. Thus every perturbed chord satisfies \eqref{eq:admissible}
with $b=\|f\|_\infty$. Section~\ref{sec:convergence} gives \eqref{eq:1.4} directly:
any counterexample would supply a sequence of admissible chords with both
parameters tending to zero on that same realization.

\par\smallskip
\noindent\textit{Control at infinity.}
We explain why the preceding convergence also holds on compactified time.
In the construction of Lemma~\ref{lem:clearance}, keep the fixed translated roots, the tester and the two degree
witnesses with strict clearances. The canonical event used there has positive probability. Apply
Theorem~\ref{thm:ordinary} to both sides at angle $\theta$ and to the ordinary tester
with vertical initial direction. On this event the crosscut then exists for \emph{every sufficiently small}
smoothing radius. In particular there are deterministic $0<a_0<A_0$ and a positive-probability
event of the centered field alone on which the crosscuts lie in $a_0<|z|<A_0$ and can only be
crossed outwards. Indeed choose the annulus with slack as in Lemma~\ref{lem:clearance} and take the event that
the conditional probability of successful witnesses and convergence given the centered field is
positive. For each such field a single choice of witnesses suffices.

Dyadic dilation is mixing for $h^0$. For two fixed compactly supported interior probes the
cross-covariance tends to zero by the Green formula $G(z,2^jw)\to0$ uniformly on their supports.
Gaussian cylinder approximation gives mixing. Thus almost surely the preceding event occurs at
arbitrarily large dyadic scales $R$. For any fixed $M$ take one with $a_0R>M$ and with $K$ strictly
inside $B(0,a_0R)$. At small radii the perturbations vanish after smoothing on the whole crosscut.
The translated sides up to the connector are disjoint from the candidate by the
first-meeting argument of Lemma~\ref{thm:8}, since the entire comparison prefixes
are in the annulus and the field there is unchanged. The connector still permits only outward
crossings. Once the candidate leaves $B(0,A_0R)$ it therefore never returns to $B(0,M)$. Since $\eta_h$
tends to infinity, local uniform convergence forces such an exit by a common finite time along the
sequence. Exhausting $M$ proves the spherical assertion.

\par\smallskip
\noindent\textit{A version for the uncountable supremum.}
Let $\mathcal X$ be the space of simple proper chords from $0$
to $\infty$ otherwise in $\mathbb H$, parametrized by capacity $2t$, paired with their drivers. Give it uniform
spherical convergence on $[0,\infty]$ for traces and locally uniform convergence for drivers. It admits a
bounded complete compatible metric $d$. Indeed in the space of continuous spherical paths with
the prescribed endpoints, injectivity and avoidance of the boundary at intermediate times are $G_\delta$
conditions. Use positive minimum separation on compact sets of distinct time pairs bounded away
from the diagonal, and positive boundary distance on compact interior time intervals. Within this
subspace the capacity conditions at rational times are closed by kernel convergence of uniformly
bounded finite prefixes. They imply the condition at all times by continuity. The driver is a
continuous function on this space by \cite[Theorem~1.8]{Yuan}. This proves the assertion by complete
metrizability of $G_\delta$ subspaces. At a fixed limiting chord, convergence in this topology includes
ordinary Euclidean uniform convergence on every finite time interval.

Write $Z_n(g)=Z^{2^{-n}}(g)$, using the vertical slit pair as default if the smooth construction fails
to give an element of $\mathcal X$. These are Borel maps. For example, define odd smoothing by a fixed
sequence of cutoffs at the axis converging locally smoothly after convolution, with a default on
failure. Such a sequence can be chosen simultaneously for the countably many radii by the Green
kernel estimate and a diagonal subsequence on compact sets, and adding a compactly supported
smooth function preserves convergence. The ODE is measurable by continuous dependence on
compact intervals. Simplicity, escape from compact sets and unbounded capacity can be tested on
countably many compact intervals, using continuity of capacity along simple prefixes.

Set
\[
 D_N(g)=\sup_{k,l\ge N}d(Z_k(g),Z_l(g)),\qquad
 D(g)=\lim_{N\to\infty}D_N(g).
\]
If $D(g)=0$ use the limit of $Z_n(g)$. Otherwise use $Z_N(g)$ at the first $N$ with $D_N(g)<2D(g)$.
This defines a Borel map $Z$, which agrees almost surely with the canonical pair by the joint
approximation at $f=0$. For every $z\in\mathcal X$, writing $e=\limsup_n d(Z_n(g),z)$, we have
\[
 D(g)\le2e,\qquad d(Z(g),z)\le5e.
\]
Indeed in the second case compare $Z_N(g)$ with arbitrarily late terms of the sequence. Take $z=Z(h)$
and $g=h+f$. The joint approximation including control at infinity makes $e$ tend uniformly to
zero over $\mathcal B_K(r)$ as $r\downarrow0$. This proves \eqref{eq:1.3} and the spherical assertion. No simultaneous existence
of the mollification limit at every fixed nonzero perturbation was used.
\end{proof}

\appendix
\section{Smooth trajectories and conditional laws on slits}\label{app:slits}
\newtheorem{auxlemma}{Lemma}[section]

\subsection{Smooth chords at all radii}\label{app:chords}
We give the argument for a translated root and allow a smooth correction.
In Section~\ref{sec:boundary-away} the correction can change the initial
direction. We therefore keep track of the range of angles needed to rule
out a return to the real line.

\begin{auxlemma}\label{lem:all-radii}
Almost surely the following holds simultaneously for all $\varepsilon>0$,
$q\in\mathbb R$, $\theta\in(0,\pi)$ and real $F\in C_c^\infty(\mathbb C)$. Put
\[
 A(z)=\theta
    +\frac{\mathcal S_\varepsilon h^0(z)+m_\varepsilon(z-q)+F(z)}{\chi}.
\]
Suppose that
\[
 0<A(q)<\pi,\qquad A(x)>0\quad(x>q),\qquad A(x)<\pi\quad(x<q).
\]
Then the trajectory $\dot\xi=\exp(iA(\xi))$ from $q$ is a proper simple
chord in $\mathbb H$ of infinite half-plane capacity. In particular the
angle conditions hold whenever $\sup_{x\in\mathbb R}|F(x)|<a-|c_\theta|$.
\end{auxlemma}

\begin{proof}
The centered smoothing vanishes on the real line. At each fixed height
$m^{\mathrm{even}}$ is odd and nondecreasing in the horizontal variable,
and convolution with the nonnegative radial kernel preserves these
properties. This proves the last assertion since $a-|c_\theta|=\chi\min(\theta,\pi-\theta)$.

We work with a common smooth version of the centered averages for
positive radii. To obtain it, pair $h^0$ with
$w\mapsto\rho_\varepsilon(z-w)-\rho_\varepsilon(z-\bar w)$ on $\mathbb H$.
Cutting off a strip along the axis defines these pairings in Gaussian
$L^2$ by local integrability of the Green kernel. On compact parameter
sets with radii bounded away from zero, the same argument applies to all
derivatives in $(\operatorname{Re}z,\operatorname{Im}z,\varepsilon)$.
The kernels and their derivatives are bounded with common compact support
in $\overline{\mathbb H}$ there. Integrating their second moments gives
local Sobolev regularity of every order in the parameters, hence a smooth
version by Sobolev embedding.

\par\smallskip
\noindent\textit{Simplicity and escape.}
The smooth unit vector field on the plane has a global flow. A repeated
point would give a periodic orbit by uniqueness. A simple period would
have total turn $\pm2\pi$, whereas the real lift $A$ has zero increment
on any loop. Thus the trajectory is simple.

If it accumulated at a finite point as the arclength tends to infinity,
a short transverse segment through that point would be crossed infinitely
often, by the local flow box theorem. Rotate so that the segment is
horizontal and the field points upwards on it. After subtracting a common
multiple of $2\pi$ the rotated lift on the segment lies in $(0,\pi)$.
Close the arc between two consecutive crossings by the joining subsegment.
If the endpoint angles are $\alpha_1,\alpha_2$ and the closing direction
is $\varphi\in\{0,\pi\}$, the total turn of this Jordan curve is
\[
 (\alpha_2-\alpha_1)+(\varphi-\alpha_2)+(\alpha_1-\varphi)=0.
\]
Both corner turns are in $(-\pi,\pi)$. This contradiction proves
$|\xi(s)|\to\infty$.

\par\smallskip
\noindent\textit{First contacts.}
For any $t>0$ the nonvanishing divided difference
\[
 (s,u)\longmapsto\frac{\xi(u)-\xi(s)}{u-s},\qquad 0\le s\le u\le t,
\]
extended by $\dot\xi(s)$ on the diagonal, has a continuous argument
on the closed triangle. Choose it to equal $A(\xi(s))$ on the diagonal.
We read its value at $(t,t)$ along the two edges $s=0$ and $u=t$.
This also covers tangential contacts.

The initial direction points into $\mathbb H$. Suppose the first return
is at $\xi(t)=x>q$. Along the first edge the argument lies in $(0,\pi)$
until it ends at $0$. Along the second edge the secants point into the
lower half-plane for $0<s<t$, so $A(x)\in[-\pi,0]$. If $x<q$, the first
edge ends at $\pi$ and the second gives $A(x)\in[\pi,2\pi]$. Both contradict
the hypotheses. Simplicity excludes $x=q$.

At a first visit to a vertical line to the right of $q$, the first edge
ends at an angle in $(0,\pi/2)$ and the second has positive real part
before its endpoint. Thus the terminal angle belongs to $[-\pi/2,\pi/2]$.
For a line to the left the corresponding interval is $[\pi/2,3\pi/2]$.
Consequently a first visit requires the corrected field $\chi(A-\pi/2)$
to be nonpositive on the right and nonnegative on the left at the
contact point.

\par\smallskip
\noindent\textit{Unbounded height simultaneously in the radius.}
For positive integers $Y,N$ consider the random functions
\[
 X_n(y,e)=\mathcal S_e h^0(n+iy),\qquad
 (y,e)\in[0,Y]\times[1/N,N],\quad n\in\mathbb Z .
\]
They form a stationary mixing sequence in the space of continuous
functions on this rectangle. Indeed, the Green formula gives vanishing
cross-covariances between evaluations in two columns as their separation
tends to infinity. Joint Gaussianity gives mixing for finite cylinders,
and approximation by cylinders on a countable dense set gives mixing
for the sequence.

For each rational $b>0$ the event $\|X_0\|_\infty<b$ has positive probability.
By separability some ball of radius $b/2$ has positive probability.
Two independent copies fall in this ball together with positive
probability, and their difference has the law of $\sqrt{2}X_0$.
Ergodicity gives arbitrarily distant columns in both directions
satisfying the bound. Intersect these events over $Y,N,b$.

On this one event choose $\varepsilon,q,\theta,F$ as in the statement, $b<(\lambda-|c_\theta|)/2$ and
$N$ with $\varepsilon\in[1/N,N]$. For each $Y$, the translated means
$m_\varepsilon(n+iy-q)$ tend uniformly on $[0,Y]$ to $\pm\lambda$ as
$n\to\pm\infty$. Choose good columns on either side of $q$ far enough
that $F$ vanishes there and the corrected field, including the constant $c_\theta$, is strictly positive
on the right and strictly negative on the left. A trajectory staying
below $Y$ cannot meet either column. This would confine it to a compact
rectangle, contradicting escape. The height is therefore unbounded.
The height bound $2\sqrt t$ for a hull of capacity $2t$ proves infinite
capacity. The choice of the columns was made after fixing the parameters,
so the same event works for every allowed correction and root.
\end{proof}

\newpage
\subsection{Tests meeting the SLE slit}\label{app:tests}
The conditional law in \eqref{eq:1.2} is initially specified on the
complement of the trace. We explain why this suffices even when a test
function meets the trace. The conditional mean on such tests will be
defined by a limit, which avoids any assumption on its boundary values.

\begin{auxlemma}\label{lem:cut}
Let $\eta$ have the law of the chord of Section~\ref{sec:1.2} in $\mathbb H$ from $0$ to
$\infty$, with $0<\kappa<4$. Fix $t<\infty$ and write
$K=\eta[0,t]$ and $D=\mathbb H\setminus K$. Let $h$ be coupled with $\eta$
so that its marginal law is that of a zero-boundary GFF in $\mathbb H$
plus a deterministic function smooth in $\mathbb H$.

Suppose that, given $K$, the restriction of $h$ to $D$ has the law
of a zero-boundary GFF in $D$ plus a known harmonic function $u_K$.
Then this information uniquely determines the conditional law of
$h$ on all of $\mathbb H$. In particular, for any finite family of real
test functions in $C_c^\infty(\mathbb H)$, their pairings with $h$ are
jointly Gaussian given $K$, even if their supports meet $K$. For
two such functions $\phi$ and $\psi$ the conditional covariance is
\[
 \operatorname{Cov}\big(\langle h,\phi\rangle,\langle h,\psi\rangle
                 \mid K\big)
 =\int_D\!\int_D \phi(z)G_D(z,w)\psi(w)\,dA(w)\,dA(z).
\]
The same conclusion holds if we condition on additional random
variables together with $K$, provided the stated conditional law
in $D$ holds given all this information.
\end{auxlemma}

\begin{proof}
The cutoff near $K$ depends on the curve and hence may depend on $h$.
We use a pathwise Sobolev bound to control the resulting error.

Choose $1+\kappa/8<d<2$ and a bounded open set $A\Subset\mathbb H$ containing
the support of $\phi$. Almost surely, for dyadic $r\downarrow0$,
\[
 \operatorname{area}\{z\in A:\operatorname{dist}(z,K)<3r\}
 =O(r^{2-d}).
\]
Indeed, apply the covering estimate of \cite[Theorem 8.1]{RS} to
the trace in a slightly larger relatively compact open subset of $\mathbb H$, with an
exponent strictly between $1+\kappa/8$ and $d$. Markov's inequality
and Borel--Cantelli give a cover by $O(r^{-d})$ squares of side $r$.
Enlarging each square by a fixed factor gives the area estimate for
ordinary SLE. For the two force points, choose a rational $s\in(0,t)$
such that the initial prefix misses a neighborhood of $\overline A$.
Here one can take the union over deterministic $s$, since the trace
is continuous at zero. Conditional on this prefix, map out the slit
and stop the future when either entrance gap drops below $1/n$.
The drift is bounded up to this stop, so Girsanov transfers the ordinary
estimate in the chart. Use a countable exhaustion by compact chart
disks and pull the covers back by the inverse map, which is locally
Lipschitz there. Both gaps have positive minima on $[s,t]$ almost surely.
Take the union over $n$. The case $t=0$ is immediate.

Set
\[
 \zeta_r=\mathbf 1_{\{\operatorname{dist}(\cdot,K)<2r\}}*\rho_r,
 \qquad \phi_r=\phi(1-\zeta_r).
\]
Then $\phi_r$ vanishes within distance $r$ of $K$. The error
$\phi\zeta_r$ is supported within distance $3r$ of $K$, and
$|\nabla\zeta_r|\le C/r$. The area estimate gives
\[
 \|\phi\zeta_r\|_{L^2}=O(r^{(2-d)/2}),\qquad
 \|\phi\zeta_r\|_{H^1}=O(r^{(2-d)/2-1}).
\]
By interpolation, $\phi_r\to\phi$ in $H^s$ for $0<s<(2-d)/2$.
A planar GFF belongs locally to $H^{-s}$ almost surely for every
$s>0$. Indeed, on a larger smooth bounded domain decompose it into
a zero-boundary GFF and a harmonic function. For the former, the
Dirichlet eigenfunction expansion gives a finite expected squared
$H^{-s}$ norm since the eigenvalues grow linearly in their index.
The smooth mean does not affect this regularity.

Now condition on $K$. For almost every $K$ the field still has this
regularity with conditional probability one, and the functions
$\phi_r$ are deterministic. Hence
$\langle h,\phi_r\rangle\to\langle h,\phi\rangle$ almost surely.
The conditional laws on the left are known because
$\phi_r\in C_c^\infty(D)$. Their covariances converge to the
displayed integral by dominated convergence, using $0\le G_D\le G$.
The means converge as well, since a weakly converging sequence of
Gaussian variables with convergent variances has convergent means.
Thus the limiting law is Gaussian with mean
\[
 \mathbb E[\langle h,\phi\rangle\mid K]
 =\lim_{r\downarrow0}\int_D u_K(z)\phi_r(z)\,dA(z)
\]
along the dyadic sequence. Applying the same argument to linear
combinations of test functions gives the joint law. Nothing changes
if the conditioning includes additional variables.
\end{proof}

\renewcommand{\bibliofont}{\small}


\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}
\newcommand{\FlowArxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}

\bibitem{ALS}
J. Aru, T. Lupu and A. Sep\'ulveda,
\emph{The first passage sets of the 2D Gaussian free field: convergence and isomorphisms},
Comm. Math. Phys. \textbf{375} (2020), 1885--1929. \FlowArxiv{1805.09204}.

\bibitem{BLR}
N. Berestycki, B. Laslier and G. Ray,
\emph{Dimers and imaginary geometry},
Ann. Probab. \textbf{48} (2020), 1--52. \FlowArxiv{1603.09740}.

\bibitem{CDP}
W.-K. Chen, N. Dafnis and G. Paouris,
\emph{Improved H\"older and reverse H\"older inequalities for correlated Gaussian random vectors},
Adv. Math. \textbf{280} (2015), 643--689. \FlowArxiv{1306.2410}.

\bibitem{DKM}
C. Doherty, K. Kavvadias and J. Miller,
\emph{Connectivity of the adjacency graph of complementary components of the SLE fan},
preprint (2024). \FlowArxiv{2411.13133}.

\bibitem{Dual}
J. Dub\'edat,
\emph{Duality of Schramm--Loewner evolutions},
Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{42} (2009), 697--724. \FlowArxiv{0711.1884}.

\bibitem{Dub}
J. Dub\'edat,
\emph{SLE and the free field: Partition functions and couplings},
J. Amer. Math. Soc. \textbf{22} (2009), 995--1054. \FlowArxiv{0712.3018}.

\bibitem{DMS}
B. Duplantier, J. Miller and S. Sheffield,
\emph{Liouville quantum gravity as a mating of trees},
Ast\'erisque \textbf{427} (2021). \FlowArxiv{1409.7055}.

\bibitem{IK}
K. Izyurov and K. Kyt\"ol\"a,
\emph{Hadamard's formula and couplings of SLEs with free field},
Probab. Theory Related Fields \textbf{155} (2013), 35--69. \FlowArxiv{1006.1853}.

\bibitem{KS}
A. Kemppainen and S. Smirnov,
\emph{Random curves, scaling limits and Loewner evolutions},
Ann. Probab. \textbf{45} (2017), 698--779. \FlowArxiv{1212.6215}.

\bibitem{Ken}
R. Kenyon,
\emph{Dominos and the Gaussian free field},
Ann. Probab. \textbf{29} (2001), 1128--1137. \FlowArxiv{math-ph/0002027}.

\bibitem{KPW}
R. W. Kenyon, J. G. Propp and D. B. Wilson,
\emph{Trees and matchings},
Electron. J. Combin. \textbf{7} (2000), R25. \FlowArxiv{math/9903025}.

\bibitem{Law}
G. F. Lawler,
\emph{Conformally Invariant Processes in the Plane},
American Mathematical Society, 2005.

\bibitem{LSW}
G. F. Lawler, O. Schramm and W. Werner,
\emph{Conformal invariance of planar loop-erased random walks and uniform spanning trees},
Ann. Probab. \textbf{32} (2004), 939--995. \FlowArxiv{math/0112234}.

\bibitem{LW}
T. Lupu and H. Wu,
\emph{A level line of the Gaussian free field with measure-valued boundary conditions},
Sci. China Math. \textbf{67} (2024), 367--404. \FlowArxiv{2106.15169}.

\bibitem{Mdim}
J. Miller,
\emph{Dimension of the SLE light cone, the SLE fan, and $\mathrm{SLE}_\kappa(\rho)$ for $\kappa\in(0,4)$ and $\rho\in[\kappa/2-4,-2)$},
Comm. Math. Phys. \textbf{360} (2018), 1083--1119. \FlowArxiv{1606.07055}.

\bibitem{MS}
J. Miller and S. Sheffield,
\emph{Imaginary geometry I. Interacting SLEs},
Probab. Theory Related Fields \textbf{164} (2016), 553--705. \FlowArxiv{1201.1496}.

\bibitem{MS2}
J. Miller and S. Sheffield,
\emph{Imaginary geometry II. Reversibility of $\mathrm{SLE}_\kappa(\rho_1;\rho_2)$ for $\kappa\in(0,4)$},
Ann. Probab. \textbf{44} (2016), 1647--1722. \FlowArxiv{1201.1497}.

\bibitem{MS3}
J. Miller and S. Sheffield,
\emph{Imaginary geometry III. Reversibility of $\mathrm{SLE}_\kappa$ for $\kappa\in(4,8)$},
Ann. of Math. (2) \textbf{184} (2016), 455--486. \FlowArxiv{1201.1498}.

\bibitem{MS4}
J. Miller and S. Sheffield,
\emph{Imaginary geometry IV. Interior rays, whole-plane reversibility, and \mbox{space-filling} trees},
Probab. Theory Related Fields \textbf{169} (2017), 729--869. \FlowArxiv{1302.4738}.

\bibitem{MScone}
J. Miller and S. Sheffield,
\emph{Gaussian free field light cones and $\mathrm{SLE}_\kappa(\rho)$},
Ann. Probab. \textbf{47} (2019), 3606--3648. \FlowArxiv{1606.02260}.

\bibitem{MW}
J. Miller and H. Wu,
\emph{Intersections of SLE paths: the double and cut point dimension of SLE},
Probab. Theory Related Fields \textbf{167} (2017), 45--105. \FlowArxiv{1303.4725}.

\bibitem{PW}
E. Powell and H. Wu,
\emph{Level lines of the Gaussian free field with general boundary data},
Ann. Inst. Henri Poincar\'e Probab. Stat. \textbf{53} (2017), 2229--2259. \FlowArxiv{1509.02462}.

\bibitem{QW}
W. Qian and W. Werner,
\emph{Coupling the Gaussian free fields with free and with zero boundary conditions via common level lines},
Comm. Math. Phys. \textbf{361} (2018), 53--80. \FlowArxiv{1703.04350}.

\bibitem{RS}
S. Rohde and O. Schramm,
\emph{Basic properties of SLE},
Ann. of Math. (2) \textbf{161} (2005), 883--924. \FlowArxiv{math/0106036}.

\bibitem{Sch}
O. Schramm,
\emph{Scaling limits of loop-erased random walks and uniform spanning trees},
Israel J. Math. \textbf{118} (2000), 221--288. \FlowArxiv{math/9904022}.

\bibitem{HE}
O. Schramm and S. Sheffield,
\emph{The harmonic explorer and its convergence to $\mathrm{SLE}_4$},
Ann. Probab. \textbf{33} (2005), 2127--2148. \FlowArxiv{math/0310210}.

\bibitem{SSdiscrete}
O. Schramm and S. Sheffield,
\emph{Contour lines of the two-dimensional discrete Gaussian free field},
Acta Math. \textbf{202} (2009), 21--137. \FlowArxiv{math/0605337}.

\bibitem{SScontinuum}
O. Schramm and S. Sheffield,
\emph{A contour line of the continuum Gaussian free field},
Probab. Theory Related Fields \textbf{157} (2013), 47--80. \FlowArxiv{1008.2447}.

\bibitem{Fields}
S. Sheffield,
\emph{Local sets of the Gaussian free field},
lectures at \href{https://www.fields.utoronto.ca/activities/05-06/holodynamics-SLE}{Percolation, SLE, and Related Topics},
Fields Institute, Toronto, September 2005.

\bibitem{Zip}
S. Sheffield,
\emph{Conformal weldings of random surfaces: SLE and the quantum gravity zipper},
Ann. Probab. \textbf{44} (2016), 3474--3545. \FlowArxiv{1012.4797}.

\bibitem{SS}
S. Sheffield and N. Sun,
\emph{Strong path convergence from Loewner driving function convergence},
Ann. Probab. \textbf{40} (2012), 578--610. \FlowArxiv{1003.4675}.

\bibitem{TranYuan}
H. Tran and Y. Yuan,
\emph{A support theorem for SLE curves},
Electron. J. Probab. \textbf{25} (2020), no. 18, 1--18. \FlowArxiv{1810.10843}.

\bibitem{WW}
M. Wang and H. Wu,
\emph{Level lines of Gaussian free field I. Zero-boundary GFF},
Stochastic Process. Appl. \textbf{127} (2017), 1045--1124. \FlowArxiv{1412.3839}.

\bibitem{Yuan}
Y. Yuan,
\emph{Topological characterisations of Loewner traces},
Indiana Univ. Math. J. \textbf{71} (2022), 1027--1046. \FlowArxiv{2003.05535}.

\bibitem{Zdual}
D. Zhan,
\emph{Duality of chordal SLE},
Invent. Math. \textbf{174} (2008), 309--353. \FlowArxiv{0712.0332}.

\bibitem{Zrev}
D. Zhan,
\emph{Reversibility of chordal SLE},
Ann. Probab. \textbf{36} (2008), 1472--1494. \FlowArxiv{0808.3649}.

\bibitem{Z}
D. Zhan,
\emph{Boundary Green's functions and Minkowski content measure of multi-force-point $\mathrm{SLE}_\kappa(\underline{\rho})$},
Stochastic Process. Appl. \textbf{151} (2022), 265--306. \FlowArxiv{2106.12670}.

\end{thebibliography}
\end{document}